\documentclass[11pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[paperwidth=192mm,paperheight=267mm,textwidth=5.8in,textheight=8.55in,centering,headheight=15pt,headsep=5mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumerate,enumitem,fancyhdr}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{19,46,69}
\definecolor{lake}{RGB}{0,97,99}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=lake,urlcolor=lake,pdftitle={High-corank slices, Poisson isolation and comparison of random three-tensors},pdfauthor={David Ganz},pdfsubject={Finite-field tensor geometry and probability},pdfcreator={LaTeX}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Open problem}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\F}{\mathbb F_q}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Var}{Var}

\newcommand{\trans}{\mathsf T}
\newcommand{\rc}{\mathcal T}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}High-corank slices, Poisson isolation\\[4pt]
and comparison of random three-tensors\par}
\medskip
{\large David Ganz\par}
\end{center}
\begin{abstract}
For a uniform three-tensor of side $n$ over a finite field of order $q$, we construct a basis-invariant set of projective labels at corank $r=\lfloor\sqrt n\rfloor-12$. With high probability its size is of order $q^{n-2-r^2}$. Membership and an invariant binary record are computable in polynomial time given the label. The construction uses the two kernel lines of a blockwise transpose of products arising from the tangent space of a determinantal locus.

A single random affine map on the records isolates a mark with probability bounded below uniformly in $q$. We obtain a quantitative Poisson law on individual typical orbits, including a chart condition and additional coordinates of the surviving labels. We also give an exact sampler of marked incidences. Sampling a label on a prescribed tensor remains a separate question.

For typical sources a supplied corresponding pair of marks suffices for polynomial-time reconstruction of a comparison with constant success probability. Without supplied marks we obtain an always-correct algorithm for ordinary and special-linear comparison, including all possible determinant classes. Its mean bit cost is $n^{O(n)}\mathrm{poly}(\log q)$, with the target and source presentation chosen adversarially before taking the source average.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $X,Z,Y$ have dimension $n$ over $F=\F$. View a tensor as a linear pencil
\[
           M:X\longrightarrow \Hom_F(Z,Y).
\]
A change of bases identifies $M$ with another pencil $M'$ when there are invertible maps $f,P,Q$ on the three spaces such that
\begin{equation}\label{eq:comparison}
                    M'(fv)Q=P M(v)\qquad(v\in X).
\end{equation}
The factors are ordered. The label of a slice $M(x)$ will be its line $[x]$ in the projective space of $X$. We study uniform pencils, meaning that the $n^3$ entries in any fixed bases are independent uniform field elements.

A label of prescribed corank is an intrinsic object attached to a pencil. For a fixed label the probability of corank $r$ is of order $q^{-r^2}$. Thus the expected number of such labels has order $q^{n-1-r^2}$. The scale of the largest corank is about $\sqrt n$, and the number of labels changes very quickly there. Even moving a bounded distance down from this scale can give exponentially many labels in $\sqrt n$. To distinguish one we need information in addition to rank.

The first issue is geometric. At a transverse label the first derivative of the normal block has maximal rank. Its kernel is a space $W$ of dimension $w=n-1-r^2$. On $W$ the pencil gives a family of ordered products of matrices. The block matrix obtained by assembling these products has a large forced kernel in our range of parameters. A different assembly, by transposing each product individually, has a chance of having just a line as its kernel. The two kernel lines, one on either side, then give small arrays of tangent vectors. They define a pair of endomorphisms on the original kernel of the slice. Simultaneous conjugacy with a common weighted scaling is the relevant symmetry of this pair.

The second issue is probabilistic. The linear equations used to isolate a label will be shared among all labels. Distinct records suffice for pairwise independence. A quantitative Poisson law when an increasing number of hash values are retained needs more. We prove simultaneous geometric independence for short tuples and then binary affine independence of records after a small deletion. This gives the law for the actual common linear map on an individual orbit. The discarded set is used only in the proof.

The third issue is how much of a comparison is specified by a pair of corresponding labels. There are three unknown changes of bases in \eqref{eq:comparison}. A matched label with the additional structure described above determines a projective map on a space of tangent directions. Eight directions suffice to reduce reconstruction to the solution of equations in nine parameters. Without a mark, a fixed number of unknown vectors still suffices on a large set of inputs. The dimensions of those vectors grow with $n$. The resulting bound on the average running time is exponential in the side length, with polynomial dependence on the bit length of the field.

\subsection{Statements and scales}

For the marking and distribution results take
\begin{equation}\label{eq:scales}
 r=\lfloor\sqrt n\rfloor-12,\qquad m=n-r,\qquad
 w=n-1-r^2,\qquad T=q^w .
\end{equation}
All asymptotic estimates are for $n$ sufficiently large. They are uniform in prime powers $q$. In a bound $q^{-\Omega(r)}$ the positive constant implicit in the exponent is absolute, or depends only on a specified bounded range of hash lengths. Writing $n=(r+12)^2+j$ gives $0\le j\le 2r+24$, so that
\begin{equation}\label{eq:ranges}
 24r+143\le w\le 26r+167,\qquad m-r^2=w+1-r .
\end{equation}
In particular, $m$ exceeds $r^2$ by a growing linear function of $r$. We use this surplus after exposing $r^2$ vectors in a space of dimension $m$.

\begin{theorem}[Intrinsic marks]\label{thm:overview}
There is a basis-invariant set of marks among the projective labels of corank $r$, together with a binary record of polynomial length invariant under \eqref{eq:comparison}. Given the pencil and a candidate label, testing membership and computing the record take polynomial bit time in $n,\log q$. Write $N$ for the number of marks and $\bar N=\E N$. Then
\[
 \bar N=\Theta(T/q),\qquad
 \frac{\Var(N)}{\bar N^2}\le q^{-\Omega(r)}.
\]
Outside a set of pencils of probability $q^{-\Omega(r)}$, all but a fraction $q^{-\Omega(r)}$ of the marks have records unique among the marks of their pencil.
\end{theorem}

The construction and its invariance are given in Sections~\ref{sec:geometry} and~\ref{sec:record}. The counting statement is Theorem~\ref{thm:markcount}. The small endomorphisms also permit recovery of a projective identification on the original kernel from a true comparison, up to a polynomial list. We give the details in Section~\ref{sec:matched}.

For the probabilistic statements choose an orbit with probability proportional to its number of pencils, and within the orbit take a uniform presentation. This is equivalent to sampling a uniform pencil and then making independent uniform changes of the three bases. Write $s_x$ for the mark record at $[x]$. Independently of the pencil choose a uniform binary affine map $s\mapsto A s+a$ to $b$ bits, where
\[
                 b=\left\lceil\log_2(q^{w-1})\right\rceil+O(1).
\]
Only records mapped to zero pass. We distinguish two counts. The first counts all passing marks and is unchanged by changes of bases for a fixed map. The second counts those passing marks which are also in a specified chart. The latter count depends on the presentation.

\begin{theorem}[Isolation and conditional laws]\label{thm:overviewlaw}
On every orbit outside a set of orbit mass $q^{-\Omega(r)}$, the probability of exactly one passing mark is bounded below by a positive constant. This remains true with the chart test of Theorem~\ref{la:chart} imposed and with the probability taken over the presentation and the affine map.

The chart count is asymptotically Poisson of mean
\[
    \eta=2^{-b}\bar N(1-q^{-1})^2
                 \left(\prod_{i=1}^{r}(1-q^{-i})\right)^2.
\]
The approximation holds jointly with independent uniform tags giving both kernel graph matrices in the chart. There is also an exact sampler for the uniform distribution of incident pairs consisting of a pencil and a mark. Its pencil marginal has total variation distance $q^{-\Omega(r)}$ or less from the uniform law.
\end{theorem}

The higher independence assertion underlying this statement is Theorem~\ref{la:independence}. The joint approximation in Theorem~\ref{la:array} permits keeping the last several rows of the affine map unread. Even conditional on a singleton after all the rows, the earlier population can miss prescribed fresh patterns with explicitly controlled probability. The exact incidence sampler is given in Theorem~\ref{la:incidence}. Its input is the format and field. It generates the pencil along with the mark.

\begin{theorem}[Comparison]\label{thm:overviewcomparison}
For a $1-o(1)$ fraction of sources, on input a pair of marks related by an isomorphism to any target, a comparison as in \eqref{eq:comparison} taking one mark to the other can be found in polynomial bit time with probability at least $2/3$. Every output is verified.

For unmarked pencils of side $n\ge32$ there is an always-correct algorithm for \eqref{eq:comparison} and its determinant-one version. It describes the full set of determinant triples of comparisons. Its bit cost $C$ satisfies
\begin{equation}\label{eq:meanbound}
    \E_M\left[\max_{\widetilde M\simeq M,\ M'}
                       \E_{\mathrm{alg}} C(\widetilde M,M')\right]
    \le n^{O(n)}\mathrm{poly}(\log q).
\end{equation}
Here $\simeq$ uses the three full linear groups. The algorithm can be deterministic in characteristic two and is Las Vegas in general.
\end{theorem}

Sections~\ref{sec:frames}--\ref{sec:unmarked} prove the comparison statements. The maximum in \eqref{eq:meanbound} includes arbitrary targets even on the exceptional sources. The unmarked algorithm does not require the incidence sampler. The methods share a linear system on the two matrix factors and use scalar stabilizers to justify an elimination step.

\subsection{Relation to earlier work}

The rank profile of the slices is related to the rank distance of linear codes of matrices. For example, on the injective locus for the map $M$ the least rank of a nonzero element of its image is the minimum rank distance of that image. Loidreau studies the minimum distance of random rank-metric codes \cite{Loidreau}. Byrne and Ravagnani treat asymptotic enumeration in several metrics, including the rank metric \cite{Byrne}. Our use of rank is to locate a range of projective labels. We then study an additional tensor on the tangent space at each label.

Li and Qiao introduced a random alternating matrix space model and studied average-case isometry in that setting \cite{LQ}. Grochow, Qiao and Tang studied average-case algorithms for polynomial, algebra and multilinear-form isomorphism \cite{GQT}. For the general isomorphism framework and reductions among the different actions see Grochow and Qiao \cite{GQ}. The distinction between the group actions matters for averages. Li, Li, Qiao, Tao and Wang obtain results for several actions over finite fields, including orthogonal three-tensor isomorphism and ordinary four-tensor isomorphism \cite{LLQTW}. They also pose an average-case subexponential-time question for ordinary three-tensors. The earlier paper \cite{orthogonal} treats orthogonal and unitary actions. Here the three general linear groups act independently. Even at fixed $q$, our polynomial bound requires a supplied corresponding pair of marks. The mean bound \eqref{eq:meanbound} is useful when the field varies. It gives no $q^{o(n)}$ conclusion for fixed $q$.

The determinant-one restriction also occurs in \cite{products}, which studies reductions between decision problems in fixed characteristic. Prior work on moving slices \cite{moving} uses bounded-dimensional images of endomorphism algebras along filtrations to reduce joint determinant tests to ordinary tensor isomorphism. Here the frame required in the marked algorithm is obtained from a particular pair of transverse points. On the unmarked branch we can afford linearly many parameters, which we solve for directly by elimination. Exact signed counting for decision problems with determinant constraints is studied in \cite{signed}. In the present paper we compute determinant data of the transporter in a mean-cost model without calling a decision oracle. The calculation covers deficient flattenings as well.

Several ingredients in the proofs have a separate history. Random generation of associative algebras has been studied in detail by Sercombe and Shalev \cite{SS}. We need generation subject to two trace constraints after conditioning on a pair of kernel lines. The small rank-loss estimates used below permit a direct proof. The linear compression for elimination uses a folded evaluation matrix of the type used in rank condensers \cite{FG}. The deformation for isolated roots is related to the generalized characteristic polynomial method of Canny \cite{Canny}. We include the reduction at a valuation, the treatment of multiplicities in positive characteristic and the finite-field cost bounds.

\subsection{Conventions}

Vectors are columns. The dual space of $Y$ is denoted $Y^*$ and the annihilator of a subspace $I\subset Y$ is $I^\perp\subset Y^*$. Transpose, denoted by a superscript $\trans$, is used in coordinates for duality over $F$, without any field involution. For a finite nonzero space $E$, its number of projective points is $(q^{\dim E}-1)/(q-1)$. Unless otherwise specified, all probabilities on a finite space use the uniform measure. A binary record is a vector over $\mathbb F_2$ even when the defining pencil has odd characteristic.

For bit bounds take a field given by prime-field coordinates and an explicit polynomial representation. The cost of field operations, including Frobenius powers with the exponent given in binary, is polynomial in the encoding lengths. Coordinates can be sampled uniformly in expected polynomial time. We use a fixed injective binary encoding of a field element and pad structured records to a length determined by the format and field.

\section{Two products at a transverse slice}\label{sec:geometry}

\subsection{Rank and the tangent kernel}

For later counts put
\[
                  c_a(q)=\prod_{i=1}^a(1-q^{-i}),\qquad c_0(q)=1.
\]
The bounds $1/4<c_a(q)\le1$ follow by taking the first two factors at $q=2$ and using $\prod(1-b_i)\ge1-\sum b_i$ on the rest. In particular,
\begin{equation}\label{eq:fullprob}
 \Pr[\rk R=b]=\prod_{i=0}^{b-1}(1-q^{i-a}),\quad
 \Pr[\rk R<b]\le \sum_{i=0}^{b-1}q^{i-a}\le q^{b-a}
\end{equation}
for a uniform $a$ by $b$ matrix $R$ with $a\ge b$. Counting a kernel and an injection from its quotient gives the probability for a uniform square matrix of side $n$,
\begin{equation}\label{eq:raw}
       \pi_r=\Pr[\text{corank }r]
       =q^{-r^2}\frac{c_n(q)^2}{c_r(q)^2c_{n-r}(q)} .
\end{equation}
Indeed a fixed $r$-space has $\lvert\GL_r(F)\rvert$ ordered bases and the number of full column rank matrices of size $n$ by $r$ is $q^{nr}c_n(q)/c_{n-r}(q)$. The second factor counts injections from a space of dimension $n-r$. All ratios in \eqref{eq:raw} are between absolute positive constants.

Two different projective labels are represented by independent vectors. Extending them to a basis of $X$ shows that the corresponding slices are independent uniform matrices. Thus the count of labels of exact corank $r$ has variance at most its mean, which is $\Theta(T)$. For comparison, if $a=\lfloor\sqrt n\rfloor$, the expected number with corank at least $a+2$ is $O(q^{n-1-(a+2)^2})=o(1)$, by summing \eqref{eq:raw}. At corank $a-1$ the mean tends to infinity and pairwise independence proves existence with probability tending to one. The marks will lie within a bounded number of rank steps of the most singular slices.

Take $x\ne0$ with $M(x)$ of rank $m$. Write
\[
       K=\ker M(x),\quad I=\im M(x),\quad L=I^\perp,\quad
       D:I\longrightarrow Z/K
\]
where $D$ inverts the isomorphism induced by $M(x)$. Hence $\dim K=\dim L=r$. The map
\begin{equation}\label{eq:normal}
 \mathcal N:X/Fx\longrightarrow\Hom(K,Y/I),\qquad
 [v]\longmapsto (y\longmapsto M(v)y\bmod I)
\end{equation}
has a well-defined value on a coset, denoted here by $[v]$ when the quotient is specified. Call the label transverse if $\mathcal N$ is onto. Write $W=\ker\mathcal N$. For a transverse label $\dim W=w$.

To see the geometric meaning, choose coordinates giving
$M(x)=\left(\begin{smallmatrix}I_m&0\\0&0\end{smallmatrix}\right)$ and write
\[
               M(v)=\begin{pmatrix}A(v)&C(v)\\ R(v)&S(v)\end{pmatrix}.
\]
Near this point the rank-at-most-$m$ condition on $M(x+v)$ is the vanishing of the Schur complement
\[
                    S(v)-R(v)(I_m+A(v))^{-1}C(v).
\]
Its linear part is $S(v)$, the coordinate matrix of $\mathcal N$. On $W$, the first possible nonzero term in the expansion is $-R(v)C(v)$. Keeping the arguments of this ordered product separate is useful even in characteristic two.

\subsection{Ordered products and their distribution}

Choose bases $y_1,\dots,y_r$ of $K$ and $\ell_1,\dots,\ell_r$ of $L$. For $v,t\in W$ use arbitrary lifts in $X$ to define
\begin{equation}\label{eq:product}
                 B_{ij}(v,t)=\ell_i M(v) D M(t)y_j .
\end{equation}
Since $t\in W$, the argument of $D$ lies in $I$. Since $v\in W$, the left functional $\ell_iM(v)$ annihilates $K$, so it acts on $Z/K$. Adding a multiple of $x$ to either argument has no effect. Scaling $x$ by $a$ multiplies every product by $a^{-1}$. The transversality test does not depend on this choice.

\begin{lemma}[Conditional product law]\label{lem:products}
For a fixed label, conditional on its slice of corank $r$, the normal map has the uniform law on linear maps in \eqref{eq:normal}. Conditional further on its normal blocks with $\mathcal N$ onto, and in bases fixed by this information, the matrices of \eqref{eq:product} have the law
\begin{equation}\label{eq:products}
                    B_{ij}=U_i V_j,
       \qquad U_i\in F^{w\times m},\quad V_j\in F^{m\times w},
\end{equation}
where these $2r$ matrices are independent and uniform.
\end{lemma}
\begin{proof}
Use a basis of $X$ starting at $x$, and adapted matrix coordinates as above. Off $x$ all blocks are independently uniform across this basis. The $S$ blocks give the whole normal map and determine $W$. Restricting each remaining uniform linear map to a basis of $W$ again gives independent uniform entries. In these coordinates $D$ identifies the first $m$ output coordinates with the first $m$ input coordinates modulo $K$. The $i$th row of $R(v)$ is $v^\trans U_i$ and the $j$th column of $C(t)$ is $V_j t$. This gives \eqref{eq:products}. Coordinate changes chosen using only the fixed information preserve the resulting law, using inverse bases on the two copies of the intermediate space.
\end{proof}

The ordinary block matrix with blocks $B_{ij}$ factors as the vertical stack of the $U_i$ times the horizontal stack of the $V_j$. Its rank is at most $m$, much smaller than $rw$ by \eqref{eq:ranges}. Instead use the matrix
\begin{equation}\label{eq:partial}
                  \rc=(B_{ij}^{\trans})_{1\le i,j\le r}.
\end{equation}
The block positions stay fixed. This operation exchanges just the two $W$ arguments. For a right kernel vector $E=(E_j)_{j=1}^r$ and a left kernel vector $J=(J_i)_{i=1}^r$, written as columns, we have
\begin{equation}\label{eq:kernels}
           \sum_j B_{ij}^{\trans} E_j=0\quad(1\le i\le r),
        \qquad \sum_i B_{ij} J_i=0\quad(1\le j\le r).
\end{equation}
Both sets of blocks are vectors of $W$. We also view $E$ and $J$ individually as $w$ by $r$ column arrays. A simple kernel means nullity one, without any assertion about the algebraic multiplicity of an eigenvalue.

\subsection{The test and its equivariance}

\begin{definition}[Mark]\label{def:mark}
Require exact corank $r$, transversality, and nullity one in \eqref{eq:partial}. Choose nonzero representatives $E,J$ of the two kernel lines and require all $2r$ columns together to be independent in $W$. Put
\begin{align}
 H_{di}&=\sum_j J_d^\trans B_{ij}E_j,
       &G_{\ell j}&=\sum_i J_i^\trans B_{ij} E_\ell ,
        \label{eq:HG}\\
 (G_2)_{\ell j}&=\sum_{i,d}H_{id}J_d^\trans B_{ij} E_\ell .
       &&\label{eq:G2}
\end{align}
The label is a mark, also called eligible, if all these requirements hold and $G,G_2$ generate the full unital algebra $\Mat_r(F)$.
\end{definition}

The products in \eqref{eq:HG} evaluate $B_{ij}$ on the two frames in a different order from the equations in \eqref{eq:kernels}. Reversing that order in the definition of a mark could force the new matrices to vanish.

\begin{proposition}\label{prop:equiv}
The test of Definition~\ref{def:mark} is invariant under \eqref{eq:comparison} and the auxiliary choices of bases and representatives. More precisely, take representatives with $fx=x'$. Let $A:W\to W'$ be induced by $f$, $Y_0:K\to K'$ by $Q$ and $Z_0:Y/I\to Y'/I'$ by $P$. In coordinates there are $e,b_0\in F^\times$ such that
\begin{align}
 E'_j&=e\sum_{\ell}(Y_0)_{j\ell} A E_\ell,\qquad
 J'_i=b_0\sum_d (Z_0^{-\trans})_{id} A J_d .\label{eq:Echange}
\end{align}
With $\xi=e b_0$ the endomorphisms change by
\begin{equation}\label{eq:Gchange}
 \begin{split}
 H'&=\xi Z_0^{-\trans}H Z_0^\trans,\\
 G'&=\xi Y_0 GY_0^{-1},\qquad
 G'_2=\xi^2 Y_0 G_2Y_0^{-1}.
 \end{split}
\end{equation}
\end{proposition}
\begin{proof}
The maps induced by the comparison intertwine the normal maps, so $A$ exists and is invertible. On the two quotient spaces $D'P=QD$, with restrictions and quotient maps understood. Consequently
\[
 B'_{ij}(Av,At)=
 \sum_{a,c}(Z_0)_{ia}B_{ac}(v,t)(Y_0^{-1})_{cj}.
\]
For the first relation in \eqref{eq:kernels} substitute the proposed $E'$ into the first argument of each $B'_{ij}$ and an arbitrary $At$ into the second. Summation over $j$ cancels $Y_0^{-1}$ against $Y_0$. For the second relation insert the proposed $J'$ in the second argument instead and cancel the $Z_0$ factors. Both substitutions are invertible changes of the kernel equations. The two kernel lines therefore transform as asserted. Changing bases within either frame and applying $A$ preserve the independence of their union.

In $H'_{di}$ the summation on $j$ cancels the same two $Y_0$ factors. The two free indices transform by $Z_0^{-\trans}$ and $Z_0^\trans$. In $G'_{\ell j}$ the summation on $i$ cancels the two $Z_0$ factors and leaves the $Y_0$ conjugation. Finally the column array of vectors with entries $\sum_d H_{id}J_d$, indexed by $i$, transforms just like $J$ with an extra factor $\xi$. This proves \eqref{eq:Gchange}. Both generation and the resulting conjugacy information are independent of the kernel-line scalings.

For arbitrary choices of $x,x'$ with $fx$ proportional to $x'$, rescale $f$ and $P$ together so that $fx=x'$. In particular the identity comparison with this change handles a new representative of a single projective label.
\end{proof}

\section{Kernel probabilities for the blockwise transpose}\label{sec:simple}

In this section and the next two, probabilities refer to the product model of Lemma~\ref{lem:products} unless otherwise qualified. Its parameters are $r,m,w$. We will estimate the mass of a \emph{simple} kernel and also the distribution of the small endomorphisms on a larger incidence space. A distinction between these two laws is important. Conditioning on simplicity of a kernel can change the law of the endomorphisms.

\subsection{An injectivity and separation event}

For $y\in F^r$ put $V(y)=\sum_j y_j V_j$. For $u\in F^w$ set $C(u)=\langle V_1 u,\ldots,V_r u\rangle\subset F^m$.
Call a family $V_1,\ldots,V_r$ good for this section if the following hold.
\begin{enumerate}[label=(\roman*)]
\item $V(y)$ is injective for each $y\ne0$.
\item If $u,v$ are independent, $C(u)$ is not contained in $C(v)$.
\end{enumerate}
For any fixed nonzero $y,u$, the vector $V(y)u$ is uniform in $F^m$. Thus failure in (i) has probability at most $q^{r+w-m}$. For (ii), take independent $u,v$ and reveal all $V_j v$. The $V_j u$ remain independent uniform vectors. Each has probability at most $q^{r-m}$ of lying in $C(v)$. A union bound over $u,v$ gives
\begin{equation}\label{eq:badV}
        \Pr[\text{bad family}]\le q^{r+w-m}+q^{2w+r^2-rm}
        =q^{-\Omega(n)}
        \quad\text{as an upper bound}.
\end{equation}
These bounds use the independence of different $V_j$ before imposing a kernel condition.

\begin{lemma}\label{lem:surject}
Fix a good family. For $E\ne0$ and a single $w$ by $m$ matrix $U$, the linear map
\[
                  U\longmapsto\sum_j V_j^\trans U^\trans E_j
\]
is onto $F^w$. If the columns $E_j$ are independent and $E'$ is any array outside $FE$, then the two maps for $E,E'$ together are onto $F^w\oplus F^w$.
\end{lemma}
\begin{proof}
A dual obstruction to the first assertion gives $u\ne0$ with
$\sum_j (V_j u) E_j^\trans=0$. Apply this matrix to a vector $z$ for which $(E_j^\trans z)_j\ne0$. This contradicts (i).

For the joint map an obstruction would give $(u,v)\ne(0,0)$ with
\[
            \sum_j (V_j u) E_j^\trans
                 +\sum_j(V_j v)(E'_j)^\trans=0.
\]
If $u,v$ are dependent, this contradicts the first assertion applied to a nonzero combination of $E,E'$. Otherwise $z\mapsto(E_j^\trans z)_j$ is surjective by the rank of $E$. Varying $z$ shows $C(u)\subseteq C(v)$, contradicting (ii).
\end{proof}

\subsection{A two-moment estimate with the correct projective factor}

\begin{proposition}\label{prop:simple}
The probability of nullity one in \eqref{eq:partial} with both $E$ and $J$ of column rank $r$ is $\Theta(q^{-1})$. The upper bound also holds for the probability of positive nullity without restrictions.
\end{proposition}
\begin{proof}
Fix a good family and let $A_1$ count projective points of the right kernel whose column arrays have rank $r$. Let $A_2$ count ordered pairs of distinct kernel points, with the first of column rank $r$ and no rank restriction on the second. Lemma~\ref{lem:surject} applies to the $r$ independent choices of $U_i$. The probability for a prescribed first point is $q^{-rw}$ and for a prescribed pair it is $q^{-2rw}$. Therefore
\[
       \E A_1=\frac{\prod_{i=0}^{r-1}(1-q^{i-w})}{q-1},
          \qquad \E A_2\le\frac1{(q-1)^2}.
\]
If the right kernel has dimension at least two, every first point has at least $q$ partners. In that event $A_2\ge q A_1$. If the dimension is one, $A_1$ is the indicator of a full column rank point. Thus the probability of a simple full column rank right kernel is at least
\begin{equation}\label{eq:simpleprob}
       \frac{1-q^{r-w}-1/(q(q-1))}{q-1}.
\end{equation}
This bound stays positive even for $q=2$. Counting all kernel points instead gives the upper bound $1/(q-1)$ for singularity.

For the left kernel apply the one-point estimate after transposing the entire matrix \eqref{eq:partial}. The new model has factors $V_j^\trans,U_i^\trans$ in place of $U_i,V_j$. By \eqref{eq:fullprob}, the expected number of left kernel points with deficient column rank conditional on a good family on that side is at most $q^{r-w}/(q-1)$. Dropping the conditioning, its existence costs at most this bound plus \eqref{eq:badV}. Subtract this from the unconditional lower bound obtained by multiplying \eqref{eq:simpleprob} by the probability of a good family. This proves both assertions.
\end{proof}

\subsection{First exposures on a prescribed pair of lines}

Write $E,J$ for fixed full-column-rank representatives of two projective kernel candidates. Each representative can be chosen once for its line. Put
\begin{equation}\label{eq:XY}
               X_{ij}=U_i^\trans E_j,\qquad
               Y_{ij}=V_j J_i .
\end{equation}
In these formulas $X_{ij}$ belongs to the dual of the intermediate space of dimension $m$ and $Y_{ij}$ to that space. We write their pairing as $X_{ij}^\trans Y_{ab}$. For a fixed pair the two arrays are independent. The entries of each array are independent uniform vectors. This assertion is before the kernel conditions. The following bound permits requiring independence within both arrays on the kernel event.

\begin{lemma}\label{lem:individual}
The probability that some full-column-rank right kernel point has dependent $X_{ij}$ is at most
\[
       q^{rw+r-rm}+q^{r^2-m}.
\]
The same bound holds for dependent $Y_{ij}$ on the left.
\end{lemma}
\begin{proof}
For a fixed $E$ the $r$ vectors $(X_{ij})_{j=1}^r$ obtained by stacking each row are uniform independent vectors of length $rm$. A linear dependence among them costs at most $q^{r-rm}$. Sum this bound over at most $q^{rw}$ choices of $E$.

If the stacked rows are independent, each argument direction of the $V_j$ contributes $r$ independent constraints to
\[
                      \sum_j V_j^\trans X_{ij}=0\quad(1\le i\le r).
\]
The probability of these equations given the $X_{ij}$ is $q^{-rw}$. Without imposing them, dependence among the $r^2$ individual vectors costs at most $q^{r^2-m}$. Multiply by $q^{-rw}$ for the independent stacked rows and sum over $E$. This proves the stated bound. Interchanging the factors by transposition proves the other estimate.
\end{proof}

The second term is $q^{-\Omega(r)}$ by \eqref{eq:ranges}. In particular the total loss is bounded by $q^{-1-\Omega(r)}$. The stacked row argument is needed because the elementary estimate on dependence of $r^2$ vectors alone cannot be summed over all projective kernel candidates.

\begin{lemma}[Two-sided incidence]\label{lem:paircost}
For a specified pair of full-column-rank projective candidates, the probability that both kernel equations hold with each array in \eqref{eq:XY} independent is at most $q^{-2rw+1}$. The sum of these bounds over pairs is at most $q/(q-1)^2$. The part of the sum with intersecting column spans of $E,J$ is $O(q^{2r-w}/q)$.
\end{lemma}
\begin{proof}
Evaluate the first equation of \eqref{eq:kernels} on the columns $J_d$ and the second on the columns $E_\ell$. The equations on the exposed entries are exactly
\begin{align}
       \sum_j X_{ij}^\trans Y_{dj}&=0 &&(1\le i,d\le r), \label{eq:cross1}\\
       \sum_i X_{i\ell}^\trans Y_{ij}&=0 &&(1\le \ell,j\le r). \label{eq:cross2}
\end{align}
For independent $X_{ij}$ this system has rank $2r^2-1$ in the $Y$ variables. In fact a dependence with coefficient arrays $\lambda_{id},\mu_{\ell j}$ gives, at $Y_{dj}$,
\[
         \sum_i\lambda_{id} X_{ij}+\sum_\ell\mu_{\ell j}X_{d\ell}=0 .
\]
By independence, all off-diagonal entries vanish and $\lambda_{dd}+\mu_{jj}=0$ for every $d,j$. This is the single common trace relation. Requiring independence of the $Y_{ij}$ can only reduce the incidence mass.

For the remaining conditions, complete $J$ to a basis of the arguments of the $V_j$ and complete $E$ to a basis of the arguments of the $U_i^\trans$. Each of the $w-r$ additional arguments on the first side imposes $r$ independent constraints by independence of the $X_{ij}$. Each of the $w-r$ on the other side imposes $r$ by independence of the $Y_{ij}$. These conditions use disjoint fresh variables. Multiplying the three costs gives
\[
              q^{-(2r^2-1)}q^{-2r(w-r)}=q^{-2rw+1}.
\]
There are at most $q^{2rw}/(q-1)^2$ ordered pairs. For fixed full-rank $E$, a random full-rank $J$ meets its span nontrivially with probability $O(q^{2r-w})$. This follows by taking a union bound over nonzero linear combinations of the columns of $J$ before conditioning on full rank. Both counts are unaffected by dividing out the two projective scalings.
\end{proof}

In particular, with probability $\Theta(1/q)$ the two lines are simple and the two frames together are independent. The remaining condition for a mark is generation of the small matrix algebra. Use the incidence sum of Lemma~\ref{lem:paircost} for the upper bound on its failure. This allows higher-dimensional kernels in that sum.

\section{Generation from two constrained matrices}\label{sec:traces}

\subsection{A uniform pair with specified traces}

We first give a generation bound in a model independent of the pencil. Let $R_1,R_2$ be independent uniform $r$ by $r$ matrices.

\begin{lemma}\label{lem:generation}
The probability that $R_1,R_2$ fail to generate the full matrix algebra as a unital algebra is bounded above by
\begin{equation}\label{eq:genfail}
       4\sum_{a=1}^{r-1} q^{-a(r-a)}
                  +4\sum_{\substack{d\mid r\\d\ge2}}q^{-r^2+r^2/d}.
\end{equation}
For every pair of prescribed traces, the conditional failure probability is at most $q^2$ times this bound, in particular at most $q^{-\Omega(r)}$ uniformly in the traces.
\end{lemma}
\begin{proof}
For a prescribed $a$-space, invariance under both matrices imposes $2a(r-a)$ entry conditions. There are at most $4q^{a(r-a)}$ such spaces by counting ordered bases. Thus reducibility over $F$ contributes at most the first sum.

For an irreducible pair, any nonzero endomorphism commuting with both matrices has trivial kernel and is invertible. If the commutant contains a nonscalar element $B$, the same assertion applies to every nonzero polynomial in $B$ viewed as an operator. Thus $F[B]$ is a finite integral domain, hence a field of size $q^d$ for some $d\ge2$ dividing $r$. Every such field action is conjugate to the standard one by choosing a basis over the larger field. Its centralizer in $\GL_r(F)$ has order
\[
                    \lvert\GL_{r/d}(\mathbb F_{q^d})\rvert
                    \ \ge\ \tfrac14 q^{r^2/d}.
\]
The number of conjugate subfields is at most $4q^{r^2-r^2/d}$. For each, each matrix commutes with the field precisely when it belongs to an $F$-space of dimension $r^2/d$. The union bound gives the second sum.

For completeness, let $\mathcal A$ be the unital algebra of an irreducible pair with scalar commutant. We show by induction that $\mathcal A$ can prescribe arbitrary images of an independent list $v_1,\ldots,v_s$. For $s=1$ this follows from irreducibility. Suppose the assertion holds for $s-1$. The set
\[
     \{D v_s:D\in\mathcal A,\ D v_i=0\ (1\le i<s)\}
\]
is invariant and is either zero or all of $F^r$. In the second case we can correct the last image independently. In the first case $D v_s$ is a linear function of $(D v_1,\ldots,D v_{s-1})$, defined on the whole product by induction. This function intertwines left multiplication by every element of $\mathcal A$. Its components therefore commute with $\mathcal A$ and are scalar. Applying it to the identity expresses $v_s$ in the span of its predecessors, a contradiction. The induction applied to a basis proves generation.

Each trace is a surjective linear functional, including when the characteristic divides $r$. The two traces have joint atom size $q^{-2}$, giving the stated conditional bound. The first sum is at most $4r q^{-(r-1)}$ and the second at most $4r q^{-r^2/2}$.
\end{proof}

\subsection{The remaining arrays}

Fix a pair of candidate lines with disjoint column spans as in Lemma~\ref{lem:paircost}. Condition on the exposed $X,Y$ satisfying \eqref{eq:cross1}--\eqref{eq:cross2}, with each array independent, and impose the two full kernel equations. We do not yet impose simplicity. Since the columns of $E$ and $J$ together are independent, the completions in the proof of Lemma~\ref{lem:paircost} may use $J$ in the first $r$ new positions for $U_i^\trans$ and $E$ in those positions for $V_j$. Put
\begin{equation}\label{eq:AD}
         A_{id}=U_i^\trans J_d,\quad D_{\ell j}=V_j E_\ell,
         \qquad p=\sum_i A_{ii},\quad z=\sum_j D_{jj}.
\end{equation}
The indexed $D_{\ell j}$ are vectors, distinct from the inverse map $D$ of Section~\ref{sec:geometry}. The arrays $A,D_{\ell j}$ are independent, and each is uniform subject to the indicated linear conditions
\begin{align}
             \sum_i A_{id}^\trans Y_{ij}&=0 &&(d,j),\label{eq:constraintA}\\
             \sum_j X_{ij}^\trans D_{\ell j}&=0 &&(i,\ell).\label{eq:constraintD}
\end{align}
Indeed the constraints on remaining basis positions are separate and impose a constant number of independent equations in their own variables.

Let $S$ denote the span of the $r^2$ covectors $X_{ij}$. Thus $\dim S=r^2$ and $S^\perp$ is a subspace of the intermediate vector space $F^m$. The identities
\[
             H_{di}=A_{id}^\trans z,\qquad
             G_{\ell j}=p^\trans D_{\ell j}
\]
make $S$ useful in two different ways. Varying $A_{id}$ inside $S$ can change $H$ without changing the cosets of the $A_{id}$. Varying $D_{\ell j}$ inside $S^\perp$ will change $G,G_2$ without changing $H$ if their diagonal sum is kept fixed.

\begin{lemma}\label{lem:arraylaws}
Apart from an exceptional part of the two-sided incidence sum of size at most $q^{-1-\Omega(r)}$, the following successive exposures are possible.
\begin{enumerate}[label=(\alph*)]
\item The images of the $A_{id}$ modulo $S$ are independent uniform vectors. The vector $z$ is uniform and independent of the $A$ array before any rejection involving $z$.
\item Given $z$ outside the exceptional set described below and given all the cosets of the $A_{id}$, the matrix $H$ is uniform in $\Mat_r(F)$.
\item For
\[
                    p_2=\sum_{i,d} H_{id} A_{id},
\]
the two cosets of $p,p_2$ modulo $S$ are independent in the linear algebra sense after discarding the exceptional choices. Given $X,Y,A,z$ at that point, $G,G_2$ are jointly uniform with traces $p^\trans z,p_2^\trans z$.
\end{enumerate}
Here the incidence sum counts every pair of prescribed kernel points with its probability. Each conditional uniformity holds before imposing tests at later stages.
\end{lemma}

\begin{proof}
For each column $d$ of $A$ we want to adjust its $r$ entries inside $S$ to solve \eqref{eq:constraintA}. The correction map $S^r\to F^r$ is onto unless some $v\ne0$ in $F^r$ has
\begin{equation}\label{eq:obstruction}
                 \sum_jY_{ij}v_j\in S^\perp\qquad(1\le i\le r).
\end{equation}
For fixed independent $X$ and before imposing the cross equations, these $r$ sums are independent uniform vectors for prescribed $v\ne0$. The union bound costs at most $q^{r-r^3}$. Relative to the mass $q^{-2r^2+1}$ of the cross equations this costs at most $q^{r-r^3+2r^2-1}$. For this upper bound we omitted the requirement of independence of $Y$. On the independent $Y$ part, where we use the full incidence calculation, the remaining constraints cost the same $q^{-2r(w-r)}$ as in Lemma~\ref{lem:paircost}. Thus our bound multiplies the unrestricted upper bound in that lemma. When \eqref{eq:obstruction} is absent, each prescribed tuple of cosets has equally many completions to a solution of \eqref{eq:constraintA}. This proves the coset assertion.

For each row $\ell$ of the $D_{\ell j}$ array, prescribe $D_{\ell\ell}$ arbitrarily and correct at another column $j\ne\ell$. The covectors $X_{ij}$ with that $j$ and varying $i$ are independent. Hence the correction solves \eqref{eq:constraintD}, and $D_{\ell\ell}$ is uniform by the equal sizes of the linear fibers. Different rows have independent constraints, so their diagonal sum $z$ is uniform. Reject $z$ in the union
\begin{equation}\label{eq:zexception}
       \bigcup_{i=1}^r \big(S^\perp+\langle Y_{ij}:1\le j\le r\rangle\big).
\end{equation}
This costs at most $r q^{-r^2+r}$. It does not affect the $A$ array. For any $i$ and retained $z$ there is a covector in $S$ vanishing on every $Y_{ij}$ in row $i$ and pairing to one with $z$. This follows by taking the annihilator of the corresponding sum in \eqref{eq:zexception}. We can therefore vary each $A_{id}$ along this covector, preserving its coset and \eqref{eq:constraintA}, to change $H_{di}$ independently. The map onto $H$ has uniform fibers, proving (b).

A uniform $H$ is scalar with probability $q^{1-r^2}$. Exclude this event. The two lists of coefficients $\delta_{id}$ and $H_{id}$ are then independent as vectors in $F^{r^2}$. By (a) and (b), given $H,z$ the cosets of $A_{id}$ are still independent uniform vectors. Consequently the cosets of $p,p_2$ are two independent uniform samples from a space of dimension $m-r^2$. They are linearly dependent with probability at most $(1+q)q^{-(m-r^2)}$. Exclude that event as well.

It remains to determine the conditional law after revealing $A$ itself, as well as $z$. By \eqref{eq:G2} and \eqref{eq:AD},
\[
             (G_{\ell j},(G_2)_{\ell j})=
                       (p^\trans D_{\ell j},p_2^\trans D_{\ell j}).
\]
Their traces are forced. The map on $S^\perp$ given by pairing with $p,p_2$ is onto $F^2$ by the independence of the two cosets. Choose a linear section. Apply it entry by entry to any prescribed pair of trace-zero matrices. The resulting increments of $D_{\ell j}$ respect \eqref{eq:constraintD}, and their diagonal sum is zero by linearity of the section. Every allowed change of $G,G_2$ thus occurs by a translation of the same conditional sample space. This proves the final uniformity.

To total the losses, the sum of the four relative bounds is
\[
 q^{r-r^3+2r^2-1}+r q^{-r^2+r}
             +q^{1-r^2}+(1+q)q^{-(m-r^2)}
             \le q^{-\Omega(r)}
\]
by \eqref{eq:ranges}. Multiply by $q/(q-1)^2$ from Lemma~\ref{lem:paircost}. This bounds the exceptional mass as asserted.
\end{proof}

\begin{corollary}\label{cor:markprob}
Conditional on a fixed slice of rank $m$ and any surjective normal data, the probability of a mark is $\Theta(q^{-1})$.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:simple} gives the mass $\Theta(1/q)$ with simple full-rank representatives. Lemmas~\ref{lem:individual} and~\ref{lem:paircost} remove dependent arrays and intersecting frames at cost at most $q^{-1-\Omega(r)}$. Lemma~\ref{lem:arraylaws} makes its exclusions at the same cost. The probability of failing generation subsequently is at most the two-sided incidence bound times the uniform bound of Lemma~\ref{lem:generation} with the two traces fixed. This is again at most $q^{-1-\Omega(r)}$. On a simple kernel there is only one projective pair of representatives, so the bound on this larger incidence mass is an upper bound on the lost probability. For the upper estimate on all marks use singularity alone.
\end{proof}

\section{A record for the small endomorphisms}\label{sec:record}

We pass from the pair $G,G_2$ to an invariant string. A complete invariant would have to distinguish every orbit of such pairs. A weaker property suffices here. A string should allow only a controlled number of raw pairs of matrices. This formulation lets us avoid extracting a root of a scaling parameter.

\subsection{A weighted basis of words}

Order the two letters $g,h$ and give them weights $1,2$ respectively. The weight $d(w)$ of a word is additive under concatenation, with the empty word of weight zero. Evaluate $g,h$ at $G,G_2$. Start an ordered list with the empty word, then process the retained words in list order. For each processed word $w$, append $wg$ and then $wh$ whenever the evaluation of the new word is independent of the evaluations already in the list. The final span contains the identity and is closed under multiplication on the right by both generators. By the marking test this gives a basis $B_i$ indexed by words $w_i$, $1\le i\le r^2$. Each has length less than $r^2$.

Under \eqref{eq:Gchange} a word $w$ has its evaluation conjugated by $Y_0$ and multiplied by $\xi^{d(w)}$. Every decision to append a word is therefore invariant. Record the word list and form the array of field elements consisting of
\begin{itemize}
\item the coefficients of each $B_i B_j$ in the ordered basis,
\item the coefficients of $G$ and $G_2$ in the same basis.
\end{itemize}
These are the raw table entries. Attach integer weights to them. A coefficient at $B_\ell$ in the first case has weight $d(w_i)+d(w_j)-d(w_\ell)$. For the generators use $1-d(w_\ell)$ and $2-d(w_\ell)$. The entry $c_i$ of weight $a_i$, now using a single index for the array, changes into $\xi^{a_i}c_i$. Negative weights are allowed.

\begin{proposition}\label{prop:record}
There is an invariant binary record $s_x$ of polynomial length, computable in polynomial bit time from a mark. A prescribed record can arise from at most $q^{1+r^2}$ ordered generating pairs of matrices.
\end{proposition}
\begin{proof}
Keep the word list and the support $I$ of the array. If $a_i=0$ throughout $I$, keep the entire array. Otherwise choose integers $b_i$ by a fixed Euclidean algorithm in index order such that
\[
        d=\gcd_{i\in I}|a_i|>0,\qquad
        \sum_{i\in I} b_i a_i=d,\qquad
        u=\prod_{i\in I}c_i^{b_i}.
\]
Replace each entry on the support by
\[
                         \widetilde c_i=c_i u^{-a_i/d}.
\]
The new value of $u$ under transport is $\xi^d u$, so the replacements are invariant. For the same pencil with different representatives of the marked label, one can use a scalar comparison taking the first representative to the second. Proposition~\ref{prop:equiv} therefore applies in this case too.

All weights have absolute value at most $4r^2$. The number of entries is at most $r^6+2r^2$. In successive two-integer Euclidean algorithms the bit lengths of existing coefficients increase by $O(\log(r+1))$ per step of adjoining a weight. This follows by multiplying the already constructed relation by a two-input coefficient bounded by the larger absolute input plus one. Thus the required powers have polynomial bit length and repeated squaring suffices. We use fixed field coordinates and a fixed-length binary encoding, padding the word list with length information, so equality of records means equality of all retained data.

A record permits fewer than $q$ raw tables, since the one element $u\in F^\times$ recovers all raw entries. Some such recoveries may be inconsistent, which only decreases the count. For any two realizations of one raw table, the map identifying the word bases is a unital algebra automorphism of $\Mat_r(F)$ sending both generators to their respective partners. It is inner. To see this directly, let $D_{ij}$ be the images of the standard matrix units. The $D_{ii}$ are nonzero mutually orthogonal idempotents summing to one, hence split $F^r$ into $r$ lines. For $v$ nonzero on the first line the vectors $D_{i1}v$ are nonzero by application of $D_{1i}$, and belong to the respective lines. In this basis $D_{ij}$ act as standard units. Conjugation by the corresponding change of basis realizes the automorphism. There are at most $|\GL_r(F)|\le q^{r^2}$ choices for its matrix, proving the bound.
\end{proof}

The field is held fixed when comparing records. The construction allows characteristic dividing $r$, and nothing about the binary representation needs to respect addition in the field. Binary linear relations will be estimated by counting the probability of one required value after all other records involved in a relation are exposed.

\subsection{The probability of one record}

For the one-label experiment, choose the auxiliary bases as in Lemma~\ref{lem:products}. For each possible pair of projective kernel points fix representatives in advance. We call a marked outcome \emph{regular for these choices} if the arrays $X_{ij}$ and $Y_{ij}$ in \eqref{eq:XY} are each linearly independent and all the exclusions in Lemma~\ref{lem:arraylaws} are avoided. The invariant test for a mark does not require regularity.

\begin{lemma}\label{lem:regular}
Given any rank-$m$ slice and surjective normal data, the probability of a marked but irregular outcome is at most $q^{-1-\Omega(r)}$. For a prescribed record $s$,
\begin{equation}\label{eq:atom}
 \Pr[\text{regular mark with }s_x=s\mid M(x),\mathcal N]
                  \ \le\ O(q^{2-r^2}).
\end{equation}
These bounds are uniform in the permitted choices of representatives.
\end{lemma}
\begin{proof}
A mark already requires simple kernels and disjoint full-rank frames. Thus Lemmas~\ref{lem:individual} and~\ref{lem:arraylaws} bound the irregular mass as claimed. The two trace constraints of Lemma~\ref{lem:arraylaws} leave $q^{2r^2-2}$ equally likely pairs. The proportion generating and giving any specified record is at most
\[
                      \frac{q^{1+r^2}}{q^{2r^2-2}}
                              =q^{3-r^2}.
\]
Apply this upper bound in each summand of Lemma~\ref{lem:paircost}, dropping the simplicity requirement in the larger incidence space. This is legitimate because any simple outcome counted on the left uses exactly the prescribed representatives in one summand. Multiplying by $q/(q-1)^2=O(1/q)$ proves \eqref{eq:atom}.
\end{proof}

The distinction between total marked mass and the regular part of an atom is important. An exponentially small exceptional probability on the scale $r$ can exceed the upper bound in \eqref{eq:atom} by many orders of magnitude. We will first use the two estimates separately for a second moment calculation, then use a truncation by the invariant record itself for longer lists.

\section{How many marks does a uniform pencil have?}\label{sec:counts}

Let $\mathcal P$ be the projective space of $X$ and put $L_n=(q^n-1)/(q-1)$. We require a concentration bound for the count $N$ of marks, with no conditioning on the existence of even a single one. In particular, the fact that the event at one label depends on the whole pencil must be taken into account.

\subsection{Two rank conditions}

Let $[x_1]$ and $[x_2]$ be distinct labels and fix a linear complement $C$ of their span in $X$. Condition on both corresponding matrices $M_i=M(x_i)$ having rank $m$. They are independent uniform matrices of this rank. Write $K_i,I_i,L_i$ for the kernel, image and left kernel at the $i$th point.

\begin{lemma}\label{lem:twonormal}
Except on a set of conditional probability $q^{-\Omega(n)}$, both pairs $K_1,K_2$ and $L_1,L_2$ have zero intersection and
\[
     M_j(K_i)\not\subset I_i\qquad(i\ne j).
\]
For fixed slices satisfying these conditions expose both normal maps on $C$. Except with conditional probability $O(q^{-w})$, both maps on the respective full quotients are onto. Given this success, the spaces $W_1,W_2$ project to independent uniform $w$-spaces of $C$. On disjoint projections, conditional on the normal data, the two product arrays have independent copies of the law of Lemma~\ref{lem:products}.
\end{lemma}
\begin{proof}
The expected number of nonzero vectors in the intersection of two independent uniform $r$-spaces is $(q^r-1)^2/(q^n-1)=O(q^{2r-n})$. This applies on both sides. For fixed $M_i$, given that $K_j$ is disjoint from $K_i$, the image $M_j(K_i)$ is a uniform $r$-space by left invariance. Its probability of lying in $I_i$ is at most $q^{-r^2}$, by choosing an ordered basis vector at a time. Each vector costs at most $q^{-r}$. Here $r^2=n-O(\sqrt n)$.

Choose bases of $Z$ and $Y^*$ containing the two respective frames of right and left kernel vectors. The normal entries on $C$ occupy disjoint rectangles $L_i\times K_i$ in the uniform matrices. Write $s_i$ for the nonzero normal vector of $M_j$ at the $i$th label, and $B_i$ for the normal map on $C$. The full normal map on the quotient is onto precisely when
\[
                  C\xrightarrow{\,B_i\,}\Hom(K_i,Y/I_i)
                      \longrightarrow\Hom(K_i,Y/I_i)/F s_i
\]
is onto. The composite is a uniform $(r^2-1)$ by $(n-2)$ matrix. The two composites are independent. Formula \eqref{eq:fullprob} bounds the failure probability by $q^{-w}$ for each. Conditional on success each kernel is uniform by symmetry. It has dimension $w$ and is the image in $C$ of $W_i$ because $B_i v$ is a multiple of $s_i$ precisely when adding a suitable multiple of $x_j$ to $v$ kills its normal image. The multiple is unique.

Suppose these two projected spaces are disjoint. Choose a basis of $C$ extending their two bases. After conditioning on the two normal rectangles on all of $C$, each remaining entry on the new basis is independent and uniform. The product law at a point uses the row strip with rows in $L_i$ and the column strip with columns in $K_i$, excluding the normal rectangle itself. Neither strip includes entries in the other normal rectangle. Coordinates on these strips may be changed invertibly to account for the isomorphism $M_i:Z/K_i\to I_i$. Adding the multiples of $M_j$ in the chosen lifts gives fixed translations in these coordinates. The restrictions for the two points are still independent because they use distinct basis vectors of $C$, even in the portions where the strips overlap. This proves the assertion.
\end{proof}

The probability that the two projections meet nontrivially is at most $(q^w-1)^2/(q^{n-2}-1)=q^{-\Omega(n)}$. A feature of the proof is that the event of failure of either surjectivity test can be omitted entirely when bounding the probability of a simultaneous pass from above.

\subsection{Concentration and unique records}

\begin{theorem}\label{thm:markcount}
For the marks of Definition~\ref{def:mark} and the records of Proposition~\ref{prop:record},
\[
      \bar N=\Theta(q^{w-1}),\qquad
      \frac{\Var N}{\bar N^2}\le q^{-\Omega(r)}.
\]
With probability at least $1-q^{-\Omega(r)}$ the number of marks is $\bar N(1+O(q^{-\Omega(r)}))$, and the proportion of marks sharing their record with any other mark is at most $q^{-\Omega(r)}$.
\end{theorem}
\begin{proof}
Let $\theta$ be the probability of surjectivity conditional on the raw rank at one point. Then $1-\theta\le q^{-w}$. Write $\rho$ for the success probability of the marking test in the product experiment. This probability depends only on the dimensions and field, and is $\Theta(q^{-1})$ by Corollary~\ref{cor:markprob}. Therefore
\begin{equation}\label{eq:Nmean}
               \bar N=L_n\pi_r\theta\rho
                           =\Theta(T/q).
\end{equation}
The joint probability for two points, conditional on the two ranks, differs from $\rho^2$ by at most $O(q^{-w})+q^{-\Omega(n)}$. Indeed, outside the exceptional slice and projection events of Lemma~\ref{lem:twonormal}, and given the normal data are onto, the probability is exactly $\rho^2$. The same error bound applies to the difference from $(\theta\rho)^2$. Summing covariances, including the diagonal separately, gives
\[
        \frac{\Var N}{\bar N^2}
        \ \le\ \frac1{\bar N}
               +O(q^2)\big(O(q^{-w})+q^{-\Omega(n)}\big)
        \ \le\ q^{-\Omega(r)}.
\]
Taking the relative tolerance to be the fourth root of an exponential upper bound proves the concentration claim by Chebyshev's inequality.

We explain the collision estimate so that the bases used to define regularity need never be chosen simultaneously at different points. In the one-point product experiment split the mass $\mu_s$ of each marked record into regular and exceptional parts $u_s,v_s$. Lemma~\ref{lem:regular} gives
\[
        \sup_s u_s=O(q^{2-r^2}),\qquad
        \sum_s v_s\le q^{-1-\Omega(r)}.
\]
These numbers can be fixed in one abstract experiment, since the total law $\mu$ is intrinsic. Call a string exceptional here if $v_s>u_s$. The marked mass of such strings is at most $2\sum_s v_s$. The expected number of marks with these records is thus at most $\bar N q^{-\Omega(r)}$. By Markov's inequality the same form of bound, with a smaller constant in the exponent, holds except on a set of probability $q^{-\Omega(r)}$.

For all other strings $\mu_s\le2\sup_s u_s$. The probability of equality at such a string in two independent product experiments is bounded by
\[
                    \sum_{s:v_s\le u_s}\mu_s^2
                       \ \le\ 2\rho\sup_s u_s.
\]
We may use this bound in Lemma~\ref{lem:twonormal}. The failure of transversality gives zero simultaneous passes. The expected number of ordered distinct coincident pairs of this kind is at most
\[
          (L_n\pi_r)^2
            \big(O(q^{1-r^2})+q^{-\Omega(n)}\big)
                      \le q^{-\Omega(n)}
\]
since $w=O(\sqrt n)$. With this error probability there are none. Combining the two estimates with concentration proves the claim.
\end{proof}

This completes Theorem~\ref{thm:overview}. The small set of exceptional strings in this proof served only to control coincidences. For the distribution of a random affine thinning we will need a different truncation which also controls the probability that one record is the binary sum of a prescribed list of others.

\section{Simultaneous geometry on short lists of lines}
\label{la:lists}

A single cube can contain many more marks than its dimension. We will need
independence on \emph{every} sufficiently short list, even when the list
is selected after inspecting the cube. There are two different issues
here. The geometry of several slices has to be controlled inside the
same tensor. The invariant records must also avoid short affine
dependences over the binary field. Neither assertion follows from
distinctness of the records.

Call a projective point raw if its slice has corank exactly $r$.
For a raw point represented by $x_i$, attach a subscript $i$ to the
subspaces $K,L,W$ of Section~\ref{sec:geometry}. In assertions concerning
$W_i$ we require the normal map at $x_i$ to be onto. Put
\[
 K_*=\left\lfloor\frac{r}{100000}\right\rfloor .
\]
All statements involving $K_*$ concern sufficiently large $n$. The
constant in this definition is chosen to leave room in several
simultaneous counts. In particular
\begin{equation}\label{la:smallproduct}
  w\le 27r,\qquad K_*w\le 27n/100000,\qquad
  K_*r\le n/100000,\qquad r^2=n-O(\sqrt n).
\end{equation}
The qualification that a statement holds outside probability $q^{-\Omega(r)}$ means
that there are constants $c>0$ and $n_0$ independent of $q$ such
that the exceptional probability is at most $q^{-cr}$ for $n\ge n_0$.
All the error terms below are uniform in this sense.

Keep the fixed injective binary encoding of the invariant records,
padded to a common length. A second encoding will be applied to the normalized coordinates of the
label itself, and will not be assumed compatible with the field operations.

\begin{theorem}[Simultaneous independence]\label{la:independence}
With probability $1-q^{-\Omega(n)}$ a uniform cube satisfies the following
assertions for every list of $j\le K_*$ distinct raw points.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Their representative vectors are independent, and each of
the families $(K_i)_i$ and $(L_i)_i$ is in direct sum.
\item If all $j$ points are transverse, each $W_i$ maps injectively to
$X/\langle x_1,\ldots,x_j\rangle$ and the resulting subspaces are in
direct sum there.
\end{enumerate}
Outside a further exception of probability $q^{-\Omega(r)}$, there exists
a subset $\mathcal R$ of the marks containing a fraction
$1-q^{-\Omega(r)}$ of them with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},start=3]
\item The records on any at most $K_*$ distinct members of $\mathcal R$
are affinely independent over $\mathbb F_2$.
\item For each member the $r^2$ vectors $V_jJ_i$ in $Z/K$ from the
product model are linearly independent.
\end{enumerate}
The existence assertion is invariant under all three changes of basis.
\end{theorem}

In the last part of the theorem the subset may be chosen in one
representative and transported along any chosen change of basis. We do
not require a canonical choice or a procedure that recognizes the subset.

\subsection{Dependence among the labels}

Abbreviate $c_a(q)$ to $c_a$. Since $1/4<c_a\le1$, the number of $b$-dimensional subspaces
of an $a$-space lies between $q^{b(a-b)}$ and $4q^{b(a-b)}$ by the
ordered basis count. For a prescribed $b$-space the probability that
a uniform $a$ by $a$ matrix has exactly this kernel is
\[
 q^{-ab}\prod_{i=b+1}^a(1-q^{-i}).
\]
In particular the raw probability $\pi_r$ of a fixed line satisfies
\begin{equation}\label{la:raw}
          \tfrac14 q^{-r^2}\le\pi_r\le 4q^{-r^2}.
\end{equation}
An independent list of labels evaluates the pencil at independent uniform
matrices. A dependent list must therefore be dealt with before conditioning
on any normal spaces.

\begin{lemma}\label{la:combination}
Let $B_1,\ldots,B_j$ be independent uniform $n$ by $n$ matrices of rank
$m=n-r$. If at least two coefficients of a fixed linear combination
are nonzero, its probability of corank at least $r$ is at most $q^{-n/4}$
for all sufficiently large $n$.
\end{lemma}

\begin{proof}
Absorb the nonzero scalar coefficients in the laws and freeze all but
two participating matrices. Call the sum of the frozen part and the
first of the two random matrices $C$. Before conditioning the first
matrix on its rank, $C$ is uniform. Counting subspaces of dimension
$\lceil 2n/3\rceil$ in its kernel, then dividing by $\pi_r$, gives
\[
 \Prob[\rk C<n/3]\le 16q^{r^2-\lceil 2n/3\rceil^2}.
\]
Fix $C$ of rank at least $n/3$, and denote the remaining uniform
rank-$m$ matrix by $B$. A witness for the event in the lemma is an
$r$-space $D_0$ with $B|_{D_0}=-C|_{D_0}$. Write
$a=\rk(C|_{D_0})$ and $D_1=D_0\cap\ker C$.

Generate $B$ by a uniform $r$-dimensional kernel and a uniform
injection of its quotient into the codomain. The kernel must contain
$D_1$ and have no larger intersection with $D_0$. The first requirement
alone costs at most $4q^{-m(r-a)}$ in probability by counting
$r$-spaces containing the prescribed $(r-a)$-space. When the
intersection is correct the injection has $a$ prescribed independent
images, costing at most $4q^{-na}$. Thus the probability for a fixed
$D_0$ is at most
\[
                       16q^{-mr-ra}.
\]
Summing over all $D_0$ with $a\ge r/2$ contributes at most
$64q^{-r^2/2}$.

For the other spaces put $b=\lceil r/2\rceil$. A uniform $D_0$ among
all $r$-spaces has $a<r/2$ only if it contains a $b$-space of $\ker C$.
There are at most $4q^{b(2n/3-b)}$ candidates and the containment
probability for each is at most $4q^{-bm}$. The resulting fraction
is at most $16q^{-b(n/3-r+b)}$. Applying the preceding fixed-space
bound with $a$ replaced by zero and summing over this fraction gives
a contribution $q^{-\Omega(nr)}$. Adding all three bounds proves
the claim by~\eqref{la:smallproduct}.
\end{proof}

For each $j$ the expected number of ordered independent raw $j$-tuples
does not exceed
\begin{equation}\label{la:tuplecount}
 \left(\frac{q^n-1}{q-1}\pi_r\right)^j
                 \le (8q^w)^j .
\end{equation}
If a set of distinct raw points is dependent, an independent subset
spans another point of the set. For a fixed ordered tuple of that
subset choose representatives in advance. There are fewer than $q^j$
additional lines in its span, each relevant line involving at least
two nonzero coefficients. The conditional estimate of
Lemma~\ref{la:combination} and a union bound give failure probability
at most
\[
                 \sum_{j=2}^{K_*} (8q^w)^j q^j q^{-n/4}
                       =q^{-\Omega(n)} .
\]
This proves the independence of the labels in
Theorem~\ref{la:independence}.

\subsection{The simultaneous conditional law}

Fix now $j\le K_*$ independent representative vectors
$x_1,\ldots,x_j$ and condition on all their raw ranks.
The following argument identifies which entries may be used more than
once without causing a dependence. Write
\[
             X=\langle x_1,\ldots,x_j\rangle\oplus X_0 .
\]
The $j$ raw matrices and the remaining values on a basis of $X_0$
are independent, the latter being unrestricted.

\begin{lemma}\label{la:normaljoint}
Under this conditioning the probability of any one of the following
failures is at most $q^{-n/3}$ for sufficiently large $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The right kernels or the left kernels fail to be in direct sum.
\item At some $i$ the normal evaluations of the $j-1$ other raw
slices are dependent in the normal space at $x_i$.
\item All the points are transverse but a projected tangent kernel
fails to inject or the projected tangent kernels fail to be in
direct sum.
\end{enumerate}
Given the raw matrices and all the normal blocks on $X_0$, whenever
these failures are absent and all the points are transverse, the
product arrays at the $j$ points have independent copies of the law
of Lemma~\ref{lem:products}.
\end{lemma}

\begin{proof}
A uniform $b$-space in an $a$-space meets a fixed $c$-space
nontrivially with probability at most $4q^{b+c-a}$. To see this,
sum over nonzero vectors in the fixed space and use the inclusion
probability $(q^b-1)/(q^a-1)$. Expose each kernel family in order.
By independence of the raw matrices the total error from (a) is
$O(jq^{jr-n})$.

For (b), fix one raw matrix $M(x_i)$ and bases of $K_i,L_i$.
Each other matrix can be written as the product of independent
uniform full-rank factors of sizes $n$ by $m$ and $m$ by $n$.
This follows from the transitivity of the changes of basis on
rank-$m$ matrices. The second factor restricts injectively to $K_i$
except with probability at most $4q^{r-m}$, by a union bound over
nonzero vectors before conditioning on full rank. Given such an
injection, applying the first factor and then projecting by $L_i$
gives a uniform $r$ by $r$ matrix before conditioning the first
factor on full rank. Thus the probability of membership in any fixed
subspace of dimension at most $j-2$ is bounded by
\[
                    4q^{r-m}+4q^{j-2-r^2}.
\]
Use this bound successively for the spans of previously exposed normal
evaluations and then sum over $i$. This estimate is taken before any
extra conditioning on (a).

Assume now that the raw matrices satisfy (a) and (b) in the sense of
having no such failure. Choose bases in the input and output spaces
adapted simultaneously to the direct sums of $K_i$ and $L_i$.
The blocks $L_iM(v)K_i$ on the complementary labels $v\in X_0$
use disjoint positions for different $i$. Here the block notation
means evaluation on the chosen bases of covectors and vectors.
The maps on $X_0$ are consequently independent uniform linear maps
to the corresponding normal spaces.
Quotient the $i$th normal space by the span of the other raw
evaluations. The resulting map is uniform from dimension $n-j$
to dimension $r^2-j+1$. Its surjectivity is exactly transversality
at $x_i$. Its kernel on this event is a uniform $w$-space of $X_0$.
A vector of this kernel has a unique correction by the other $x_h$,
$h\ne i$, to put it in the original normal kernel modulo $x_i$.
This is the required injective projection of $W_i$.

Conditional on all these surjectivities, the $j$ projected kernels
are independent uniform $w$-spaces. The same incidence count as in
(a) bounds the probability of a direct sum failure by
$O(jq^{jw-n+j})$. This bounds the probability in (c) without any
lower bound on the probability of transversality. By
\eqref{la:smallproduct} the sum of our bounds for (a)--(c) is
at most $q^{-n/3}$ for all sufficiently large $n$.

It remains to identify the conditional law after these exposures.
Fix all the normal blocks on $X_0$, choose bases of the projected
kernels and lift them using the unique corrections just described.
The product factors for the $i$th mark in Section~\ref{sec:geometry}
read the rows in $L_i$ outside the columns of $K_i$, and the columns
of $K_i$ outside the rows in $L_i$. Coordinates for the remaining
$m$ rows and columns may be changed by invertible maps using the fixed
raw matrix. In particular no further normal block is involved.
Positions in a row of $L_i$ and a column of $K_h$ for $h\ne i$
can occur in two different product arrays. Each such position on
$X_0$ is an unexposed uniform linear form. Its restrictions to the
different projected kernels are independent, since those kernels
are in direct sum. Distinct positions use independent linear forms.
Corrections by the frozen raw matrices only translate these values.
This proves the last assertion.
\end{proof}

\subsection{Rare records and binary relations}

We now pass from the geometry to the binary encoding. A technical point
is that the auxiliary regularity tests in a counting argument may have
used special bases. In order to compare all tuples with one and the
same retained set of marks, we trim by a condition on the record itself.

Fix a representative of a projective label in the abstract
one-slice experiment, conditional on raw rank and transversality.
For each record $\xi$ put
\[
      \mu_\xi=\Prob[\text{the label is a mark with }s_x=\xi
                       \mid\text{raw, transverse}].
\]
The product law and invariance of the record make these probabilities
independent of the chosen label, raw matrix and successful normal data.
The total mass is $O(q^{-1})$.
Call a record heavy when $\mu_\xi>q^{-n/2}$. There are at most
$q^{n/2}$ heavy records, even if the binary output length is large.

By Lemma~\ref{lem:regular}, the regular part of each mass is
$O(q^{2-r^2})$ and the total marked mass outside the regular part
is $q^{-1-\Omega(r)}$. Thus
\begin{equation}\label{la:heavy}
         \sum_{\xi\ \mathrm{heavy}} \mu_\xi
         \le O(q^{n/2+2-r^2})+q^{-1-\Omega(r)}
         =q^{-1-\Omega(r)} .
\end{equation}
The use of the regular part ends here except for the independence
of the $V_jJ_i$. This latter property is intrinsic. Indeed, the
vectors are the values of the induced bilinear map
\[
        W\times K\longrightarrow Z/K,\qquad
           (v,y)\longmapsto D M(v)y
\]
on the frame $(J_i)_i$ and a basis of $K$. Rescaling the marked
representative changes this map by a common scalar. The transformation
laws of Section~\ref{sec:geometry} preserve the span of the frame
under transport. Hence linear independence of these $r^2$ values
does not depend on the coordinates. Its failure among marked
outcomes costs at most $q^{-1-\Omega(r)}$ in the same one-slice law.

\begin{proof}[Proof of Theorem~\ref{la:independence}]
Sum the failure bound of Lemma~\ref{la:normaljoint} against
\eqref{la:tuplecount} through $K_*$, and add the dependent label
exception. This proves (i) and (ii) with the stated probability.

Discard marks with a heavy record and marks failing (iv). Conditional
on a raw transverse label, the discarded mass is
$q^{-1-\Omega(r)}$, whereas the entire marked mass is
$\Theta(q^{-1})$. Thus the expected discarded count is at most
$\bar N q^{-\Omega(r)}$. By Markov's inequality and
Theorem~\ref{thm:markcount}, with probability $1-q^{-\Omega(r)}$
the discarded count is at most $Nq^{-\Omega(r)}$.

A binary affine dependence has an even, nonempty support on which
the records sum to zero. It suffices to rule out lists consisting
of exactly such a support. For a list of $j$ independent raw labels
with the favorable normal data of Lemma~\ref{la:normaljoint},
expose the first $j-1$ product arrays. If all these labels are
marks, the required last record is now determined. The probability
that the last label has that record and is a retained mark is at most
$q^{-n/2}$. Indeed a heavy record is already disallowed, and a light
one obeys this bound in the independent last experiment. This
argument is made under conditioning on raw matrices and normal blocks
only. In particular no global count estimate is imposed on the last point.
Lists which are not transverse need no consideration. The probability
of some offending list outside the simultaneous geometry exception
is bounded by
\[
        \sum_{j=2}^{K_*}(8q^w)^j q^{-n/2}
                              =q^{-\Omega(n)} .
\]
Together with the preceding estimates this proves (iii) and (iv).
All the conditions defining the retained set are invariant, so it
can be transported to any other presentation of the same cube.
\end{proof}

\begin{remark}
The bound $q^{-n/2}$ was chosen between two scales. There are few
enough heavier records to discard their regular mass by a union
bound, and the reciprocal of this cutoff dominates the expected
number of tuples under examination. This permits an encoding fixed
in advance even if it does not respect vector addition.
\end{remark}

\subsection{A second independence statement for presented labels}

Fix a polynomial-length injective binary encoding $\iota(x)$
of labels with first coordinate one. Here $x$ itself is an element
of the affine chart in $X$. The map may be chosen independently of
the invariant record encoding.

\begin{lemma}\label{la:binarylabels}
For each such fixed encoding, outside probability $q^{-\Omega(n)}$
over a uniform cube, all groups of at most $K_*$ distinct normalized
raw labels have binary affinely independent encodings.
\end{lemma}

\begin{proof}
Theorem~\ref{la:independence}(i) permits us to restrict to
field-independent tuples at the stated cost. For a support of size
$j$ the first $j-1$ normalized labels have $q^{(j-1)(n-1)}$
possible ordered choices. A relation prescribing the binary sum
of the $j$ labels to be zero then determines the last string,
hence at most one last label. For each field-independent list
obtained this way, the probability of raw ranks is $\pi_r^j$.
Every binary affine dependence has a support of this form.
By~\eqref{la:raw}, the remaining exception is at most
\[
 \sum_{j=2}^{K_*} q^{(j-1)(n-1)}(4q^{-r^2})^j
       =q^{1-n}\sum_{j=2}^{K_*}(4q^w)^j
       =q^{-\Omega(n)}.\qedhere
\]
\end{proof}

This assertion concerns the actual coordinate encoding in a random
presentation. It need not hold in every presentation. For later
use, assign mass to each orbit of cubes in proportion to its
cardinality. Conditional on the orbit, draw a uniform presentation.
This is the law obtained by applying independent uniform changes of
basis to one fixed representative, since the number of changes
yielding each member equals the order of its stabilizer. By Markov's
inequality, after removing orbit mass $q^{-\Omega(n)}$, the probability
of failure of Lemma~\ref{la:binarylabels} within each remaining orbit
is at most $q^{-\Omega(n)}$. This order of quantifiers allows each
fixed choice of $\iota$. It gives no simultaneous assertion over
encodings chosen as a function of the observed cube.

\begin{definition}\label{la:typical}
An orbit is called typical if it satisfies all the conclusions of
Theorem~\ref{la:independence}, the relative count bound
$|N/\bar N-1|\le q^{-\Omega(r)}$ and the preceding bound on
the exceptional presentation probability for $\iota$.
In this definition choose fixed positive exponents as obtained
in the proofs, decreasing them if necessary.
\end{definition}

The exceptional orbit mass is $q^{-\Omega(r)}$, using
Theorem~\ref{thm:markcount} and Chebyshev's inequality for the
count. For a typical orbit $\mathcal O$ write $\Prob_{\mathcal O}$
and $\E_{\mathcal O}$ for probability and expectation on a uniform
presentation together with all other independent choices specified
in each experiment.

\section{Drawing an incidence exactly}
\label{la:drawing}

A pair $(M,[x])$ with $[x]$ a mark of $M$ will be called a marked
incidence. There is a natural experiment which samples the pair
uniformly over all such incidences. Simply drawing a cube at a
prescribed label and rejecting until the label passes would already
incur the cost of a raw rank event of order $q^{-r^2}$. Even if
the rank and normal data are generated conditionally, the remaining
probability of order $1/q$ would leave a field-size factor. We
can instead draw a projective kernel vector as part of the trial.

\begin{theorem}\label{la:incidence}
There is a randomized procedure of expected bit cost polynomial in
$n,\log q$ that samples an exactly uniform marked incidence. Its cube
marginal has density $N/\bar N$ relative to the uniform cube and
total variation distance $q^{-\Omega(r)}$ from that law. On
conditioning on any orbit with positive mark count, the marginal is
uniform on the orbit and the mark conditional on the cube is uniform
among its marks.
\end{theorem}

\begin{proof}
Choose a uniform projective label and a basis beginning with a
representative of the label. Draw the first slice with uniform
rank $m$, using a product of independent full-rank factors as in
Lemma~\ref{la:normaljoint}. In bases adapted to its kernel and
image draw the normal blocks of the other slices as a uniform
surjective map from dimension $n-1$ to dimension $r^2$. Both
procedures have the required conditional laws, since the chance of
the specified rank does not depend on the label and that of
normal surjectivity does not depend on the rank-$m$ slice. On
the kernel $W$ of this surjection, draw the off-diagonal block
arrays from the product law conditioned on the mark tests by the
following trial. All their extensions to complementary coordinates
and all unrestricted entries can then be sampled uniformly and
independently.

Draw independent uniform $m$ by $w$ matrices $V_1,\ldots,V_r$.
Independently draw a uniform projective vector
$[E]$ with $E=(E_j)_{j=1}^r$ in the $rw$-space. Reject the trial
unless the vectors $E_j$ are independent and the map
\[
                u\longmapsto (V_1u,\ldots,V_ru)
\]
is injective. For each $i$ draw a uniform $w$ by $m$ matrix
$U_i$ subject to the linear equations
\begin{equation}\label{la:forcedkernel}
                          \sum_j V_j^{\mathsf T} U_i^{\mathsf T} E_j=0.
\end{equation}
Use independent draws for different $i$. Check the complete list
of mark conditions and, on failure, restart the trial with fresh
$V_j$ and $[E]$.

Each system~\eqref{la:forcedkernel} has rank $w$. Indeed
$U_i^{\mathsf T}$ can send the independent $E_j$ to arbitrary
vectors, and the images of the transposes of the $V_j$ span the
whole target by the injectivity test. Every passing array must
satisfy that test. A nonzero common kernel vector of the $V_j$
would give $r$ independent left kernel vectors of $\mathcal T$
by placing it in each block separately. There is precisely one
projective choice of $E$ for any passing array, and the $E_j$ must
be independent by the mark conditions. Consequently the probability
of proposing any one passing array, divided by its original
unconditioned probability, is the same number
\[
                       \frac{q-1}{q^{rw}-1}\,q^{rw}.
\]
The last factor accounts for the $r$ independent rank-$w$ systems.
This number is $\Theta(q)$, including for $q=2$. Since the original
conditional success probability is $\Theta(q^{-1})$, the trial
succeeds with probability bounded below by an absolute positive
constant. The exact conditional law follows by rejection.

The probability of passing the product tests is independent of the
preceding choices, by Lemma~\ref{lem:products}. Thus the sequential
construction is conditioning a uniform cube and an independent
uniform projective point on the event of incidence. The field
draws use rejection from binary integers of the necessary bit length.
Full-rank rectangular arrays are sampled by rejection with probability
at least $1/4$ of success on each attempt, and projective points
by sampling a nonzero vector and normalizing. Uniform draws subject
to linear equations use any computed basis of the solution space.
These operations and the mark tests have expected bit cost polynomial
in $n,\log q$ in the represented field.

Counting the incidences above each cube gives the asserted density,
and hence
\[
 d_{\mathrm{TV}}(\text{cube marginal},\text{uniform})
       =\tfrac12\E|N/\bar N-1|
       \le \tfrac12\sqrt{\mathrm{Var}(N)/\bar N^2}.
\]
Theorem~\ref{thm:markcount} yields the estimate. The conditional
statements follow since $N$ is constant on each orbit.
\end{proof}

A uniform incidence is a sample from a joint distribution. Even a
small total variation distance for the cube marginal gives no
procedure for drawing the conditional mark above a \emph{supplied}
cube at the same cost.

\subsection{Conditioning on a passing mark}

Suppose the common length of the binary records is $l$. A hash with
$b$ output bits will mean the affine map
\[
                 \mathcal H(s)=As+a,
\]
where $A\in\mathbb F_2^{b\times l}$ and $a\in\mathbb F_2^b$ are
independent and uniform. A point passes if its record maps to zero.
Write $p=2^{-b}$ and call the experiment with independent cube and
hash the ordinary one. The same map is used for all the points.

The incidence sampler has an immediate extension. Draw a uniform
marked incidence, draw $A$ as before and set $a=As_x$. For any
real function $F$ of a cube, a hash and a marked point,
\begin{equation}\label{la:size}
 \E_{\mathrm{inc}} F(M,\mathcal H,[x])
 =\frac{1}{p\bar N}\,
   \E\!\!\!\sum_{\substack{[x]\ \mathrm{marked}\\\mathcal H(s_x)=0}}
       F(M,\mathcal H,[x]).
\end{equation}
Indeed the choice of the incidence gives density $1/\bar N$
for each marked point above an ordinary cube, and forcing one value
of the translation multiplies the hash probability by $1/p$ on
the required event. On any fixed orbit with marks, replace $\bar N$
by $N$ and take the corresponding conditional laws on both sides.
No independence between passing events of different points is
required for~\eqref{la:size}.

Taking $F$ independent of $[x]$ shows that the resulting marginal
on cubes with hashes is biased by the number of passes. In
particular it does not condition on exactly one pass. Below we
give a quantitative formula for the effect of conditioning on one
pass in a coordinate chart, including the effect on observations
made before all the hash rows have been read.

\section{A coordinate chart for the marked incidences}
\label{la:coord}

The marks so far depend only on the tensor and the projective
label. For the next experiment we impose additional conditions
on a presentation. One reason for using these conditions is that
they give an elementary description of the fiber over a set of
frozen tensor entries. Another is that their effect on two
prescribed labels can be estimated on each typical orbit.

\subsection{The rank equation and a one-parameter family}

Use the first two coordinate functionals $\alpha,\tau$ on $X$.
In the other two spaces use a leading block of dimension $m$
and a tail of dimension $r$. We require $\alpha(x)\ne0$ and
normalize the representative by $\alpha(x)=1$. At a mark write
\[
          M(x)=\begin{pmatrix}
                   P(x)&Q(x)\\ R(x)&T(x)
                \end{pmatrix},\qquad \det P(x)\ne0.
\]
Fix a matrix unit $e$ in the lower right $r$ by $r$ block.
Put $\beta=\tau-\tau(x)\alpha$, so $\beta$ induces a nonzero
functional on $X/\F x$. Consider the family
\begin{equation}\label{la:pencil}
           M_t(v)=M(v)+t\beta(v)e .
\end{equation}
All its members have the same slice at $x$. In particular we can
keep the bases of $K,L$ and the inverse $D$ of the induced slice
fixed throughout the family. Denote the normal map at $x$ by
$\mathcal N_t$ and its kernel by $W_t$.

The first extra condition is that $\mathcal N_0$ be onto on
$\ker\beta$ in $X/\F x$. This is independent of the parameter
since $\mathcal N_t$ is fixed on $\ker\beta$. Its kernel there is
a common $(w-1)$-space. Choose a fixed basis of that space and
extend it to a basis of $W_t$ by a vector $v_t$ with
$\beta(v_t)=1$. There is a choice affine in $t$. In fact, for
$\beta(v)=1$ and a right inverse $S_0$ to the restricted normal
map we may take
\[
                    v_t=v-S_0\mathcal N_t(v).
\]
Using a fixed linear system of lifts to $X$, both $v_t$ and
$M_t(v_t)$ are affine in $t$. The possible quadratic term in the
second expression vanishes because $\beta(v_t)=1$ identically.

Compute the transposed product matrix $\mathcal T_t$ in this frame.
In each block only the last row and last column can vary. Its
entries have degree at most the sum of the indicators of the
last row and the last column of that block. In a determinant term
each global row and each global column is used once, so
\begin{equation}\label{la:degree}
              F_x(t)=\det\mathcal T_t,\qquad
              \deg F_x\le 2r .
\end{equation}
The second extra condition is $F_x'(0)\ne0$, using the formal
derivative. Since $F_x(0)=0$ at a mark, this condition is unchanged
by a regular frame change invertible at $0$. Indeed left and right
multiplication by invertible change-of-basis matrices multiplies
the determinant by a local unit.

\begin{definition}\label{la:chartdef}
A mark lies in the chart when normalization and the pivot test
succeed, the normal map is onto on $\ker\beta$, and the derivative
test of~\eqref{la:degree} succeeds. A chart mark is active when it
also passes the full affine hash.
\end{definition}

\subsection{Exact fibers in the chart}

Freeze the cube outside the $r$ by $r$ corner of its first slice
and the entry at $e$ of its second slice. Write $F_0$ for all frozen
data and $z$ for the $r^2+1$ free entries. For a fixed normalized
label $x$ the leading blocks $P(x),Q(x),R(x)$ are already
determined. When the pivot is invertible the rank-$m$ condition is
\begin{equation}\label{la:schur}
                       T(x)=R(x)P(x)^{-1}Q(x).
\end{equation}
For each choice of the free scalar in the second slice there is
exactly one first corner satisfying this equation. Indeed $x$
has first coordinate one. The family of completions is precisely
of the form~\eqref{la:pencil}, based now at the completion for
which the second scalar is zero. This base completion need not
be a mark. The slice is fixed, so both the restricted normal
condition and, when it holds, the polynomial of~\eqref{la:degree}
are available without knowing a mark.

\begin{proposition}\label{la:fiber}
Fix $F_0$ and a binary linear hash part $A$ of $b$ rows. For each
normalized $x$ there are at most $2r$ pairs $(z,a)$ for which $x$
is active on the completed cube with hash $\mathcal H(s)=As+a$.
The whole list $\mathcal L_{F_0,A}(x)$ can be drawn up in expected
time polynomial in $n,\log q,b$. For any scalar function $f$ of
the free entries, the translation and the label, one has exactly
\begin{equation}\label{la:chartidentity}
 \E_{z,a}\sum_{x\ \mathrm{active}} f(z,a,x)
    = 2^{-b} q^{w-1}\,
      \E_{x:\alpha(x)=1}\,
      \sum_{(z,a)\in\mathcal L_{F_0,A}(x)} f(z,a,x),
\end{equation}
where the expectations are uniform on the indicated spaces.
\end{proposition}

\begin{proof}
Use~\eqref{la:schur} and reject a missing pivot or a failure of
the restricted normal condition. Construct the matrix polynomial
in the affine frame and take its determinant. This calculation is
a formal one. For example one may perform Gaussian elimination
over $\F(t)$ with fractions reduced after each operation. Each
entry in a Schur complement is a bordered minor divided by the
current pivot minor, by the block determinant identity. All such
minors have degree at most twice their size, so all reduced degrees
and all intermediate binary costs are polynomial. A missing
full pivot set gives the zero determinant, which has no simple roots.
Otherwise list the simple roots in $\F$ by
Lemma~\ref{lem:roots}, testing the derivative at each root.
For such a root check all the mark conditions and set $a=As_x$.
Recentering~\eqref{la:pencil} at that root gives exactly the
chart variation for the completed cube. This proves both
completeness of the list and its bound by the formal degree.
For~\eqref{la:chartidentity} sum over the same incidences on both
sides. The ratio of the number of normalized labels to the number
of free pairs is
\[
                  \frac{q^{n-1}}{q^{r^2+1}2^b}
                     =2^{-b}q^{w-1}.\qedhere
\]
\end{proof}

Equation~\eqref{la:chartidentity} retains multiplicities of distinct
completions. For instance, conditional on $F_0,A$ and assuming the
incidence set is nonempty, choose a uniform normalized label and a
uniform index from $1$ to $2r$. If this index exceeds the size of
the list, reject and resample both choices. Order the list by any
fixed field encoding for this procedure. Each successful outcome
is an exactly uniform incidence because every incidence occurs
once. The success probability is the mean list size divided by
$2r$. A given choice of frozen entries is not guaranteed to make
this probability large. If the frozen entries are sampled afresh
in every trial, a uniform lower bound will follow from the chart
probabilities below.

\subsection{A differential at an individual mark}

For a fixed marked slice and fixed $x$ we can consider all variations
$\dot M$ of the cube satisfying $\dot M(x)=0$.
The normal map is surjective at the given mark. Selecting an
invertible normal minor gives a rational frame for its kernel in
a neighborhood of this point. With this frame the derivative of
$\det\mathcal T$ is a linear functional on the indicated variation
space. The functional is defined up to a nonzero scalar, independent
of $\dot M$, by frame invariance at a zero. This statement only
uses calculation to first order in an indeterminate with square
zero, so it holds also in characteristic two.

For $\beta(x)=0$, $y\in Y$ and $z^*\in Z^*$ consider the trilinear
function
\[
 \mathcal D_x(\beta,y,z^*)
   =d(\det\mathcal T)_M
        \big[v\longmapsto\beta(v)y z^*\big].
\]
Here and below this differential is evaluated in one fixed local
frame for each marked point, with no dependence of the frame on
the choice of the varying vectors. If $\beta$ vanishes on $W$,
then $W$ itself is still in the deformed kernel, and the product
forms restricted to $W$ do not change. A surjective normal minor
remains invertible to first order, so this fixed frame is valid
and the differential is zero. Conversely a nonzero value of
$\mathcal D_x$ forces $\beta|_W\ne0$. This guarantees surjectivity
on $\ker\beta$, since every normal preimage can be adjusted by
a vector of $W$ to achieve value zero under $\beta$.

\begin{lemma}\label{la:differential}
For $z^*\in K^\perp$ one has, up to a common nonzero scalar,
\begin{equation}\label{la:derivsum}
 \mathcal D_x(\beta,y,z^*)
       =\sum_{a,j=1}^r
          \ell_a(y)\,\beta(E_j)\,z^*(V_j J_a).
\end{equation}
Here the $\ell_a$ form the chosen basis of $L$ and $z^*$ acts on
$Z/K$. At every mark the unrestricted trilinear function on
$(X/\F x)^*\times Y\times Z^*$ is nonzero.
\end{lemma}

\begin{proof}
When $z^*$ annihilates $K$, the normal map is unchanged by the
variation and the right factors of the product forms remain
fixed. Choose the constant tangent frame. The derivative of
$B_{aj}(v,u)$ is
\[
              \ell_a(y)\,\beta(v)\,z^*(V_j u).
\]
The derivative of the determinant in the matrix direction
$\dot{\mathcal T}$ is the trace of the adjugate times this direction,
by multilinearity in the columns. Since the left and right kernels
are lines, the adjugate is a nonzero multiple of $EJ^{\mathsf T}$.
Using the transpose in each block turns
$J^{\mathsf T}\dot{\mathcal T}E$ into the expression
in~\eqref{la:derivsum}.

Some $V_j J_a$ must be nonzero. Otherwise any one nonzero $J_a$
would belong to every $\ker V_j$, contradicting the one-dimensional
left kernel as in Theorem~\ref{la:incidence}. The $\ell_a$ and the
$E_j$ are respectively independent, so $y$ and $\beta$ can be
chosen to select that term only. A functional on $Z/K$ can evaluate
it nontrivially. Thus even the restriction with $z^*\in K^\perp$
is nonzero. This argument certifies a nonzero coefficient of the
trilinear function. The chart itself will use $z^*$ outside that
annihilator.
\end{proof}

\section{Chart probabilities on an individual orbit}
\label{la:chartsection}

Let
\[
       \kappa=(1-q^{-1})^2 c_r^2,\qquad
       c_r=\prod_{a=1}^r(1-q^{-a}).
\]
The two factors $c_r$ come from the two sides of the pivot. The
two factors $1-q^{-1}$ arise in different spaces, one from
normalization of a label, the other from a first-order variation.

\begin{theorem}\label{la:chart}
For any mark of any cube, under a uniform change of the three
bases the probability of lying in the chart is bounded below by
an absolute positive constant. For any typical orbit, choose
$j=1$ or $2$ distinct retained marks in a fixed representative.
The probability that their transports all lie in the chart is
\[
                      \kappa^j+O(q^{2-r})
\]
uniformly in the choice of the marks and the orbit.
\end{theorem}

\subsection{Pulling back a choice of coordinates}

Regard the cube and the chosen labels $[x_i]$ as fixed and pull the
random coordinate functions and vectors back to the original
spaces. The random frames required by the tests are the following.
\begin{itemize}
\item The first two coordinate functionals $\alpha,\tau$ form a
uniform independent pair in the sense of linear independence in
$X^*$.
\item The last $r$ coordinate vectors of the output space form
a uniform ordered $r$-frame in $Y$. Denote by $y$ the member
corresponding to the row of the matrix unit $e$.
\item The last $r$ coordinate functionals of the input space form
a uniform ordered $r$-frame in $Z^*$. Write $z^*$ for the member
corresponding to the column of $e$.
\end{itemize}
The three frames are independent. For a mark with $\alpha(x_i)\ne0$
the relevant covector is
\[
                  \beta_i=\tau-\frac{\tau(x_i)}{\alpha(x_i)}\alpha .
\]
We may work throughout with fixed original representatives for
the slices. Rescaling a representative rescales the induced inverse
and thus scales the determinant and its differential by nonzero
constants in the variations that fix the slice.

For a rank-$m$ slice, the leading block is invertible exactly when
the first $m$ input basis vectors span a complement to $K_i$ and the
last $r$ output vectors span a complement to the image. In fact
the first condition says that the initial restriction maps
isomorphically onto the entire image, and the second says that
projection of this image to the first $m$ output coordinates is
an isomorphism. Equivalently, the input tail covectors on $K_i$
and the output tail vectors against $L_i$ both give invertible
$r$ by $r$ matrices.

\begin{proof}[Proof of the first assertion of Theorem~\ref{la:chart}]
At a given mark, normalization succeeds with probability at least
$1-q^{-1}$. Given success, $\beta$ is uniform nonzero on
$(X/\F x)^*$, because for fixed $\alpha$ each nonzero such covector
has exactly $q$ lifts $\tau$ independent of $\alpha$. Each of the
two pivot events has probability at least $c_r$. Indeed the event
for independent unconstrained vectors or covectors has this
probability and implies the full frame condition.

Conditional on the pivot, $y$ is uniform outside $\im M(x)$ and
$z^*$ is uniform outside $K^\perp$. The two vectors are independent.
For the first assertion one can either count completions of a
prescribed vector to such a frame or use the action of the group
preserving $\im M(x)$, which is transitive on its complement.
The argument for the other frame is the dual one.

If $A_0$ is a subspace of codimension at least two in a space
$A_1$, a nonzero linear functional is nonzero on a fraction at
least $1-q^{-1}-q^{-2}\ge1/4$ of $A_1\setminus A_0$. Count first
in the whole space, remove $A_0$, and divide by the new size.
In the space of choices of $\beta$ the analogous fraction on
nonzero vectors is at least $1-q^{-1}$. Apply these bounds in
turn to the nonzero trilinear functional of
Lemma~\ref{la:differential}. For example, fix a pair of witnesses
for the last two variables to obtain a nonzero linear functional
of the first. Success leaves a nonzero bilinear functional, and
the argument repeats. The excluded subspaces for $y$ and $z^*$
have codimension $r\ge2$. With absolute positive probability
the differential is nonzero. This gives both remaining chart
conditions as proved above.
\end{proof}

\subsection{Two derivatives using the same vector and covector}

For the sharper assertion we require extensive free variation of
the common $z^*$ after pivot data have been fixed. A single
nonzero derivative in each pencil would not suffice for this.

\begin{proof}[Proof of the second assertion of Theorem~\ref{la:chart}]
First replace the uniform frames by independent unconstrained vectors
within each space. The change of any probability is $O(q^{r-n})$,
by exposing the vectors one at a time and summing the chances of
hitting the preceding span. In this experiment the formulas on the
chosen vectors define the tests even if an overall frame is not
complete. A failed normalization or pivot is a rejection.

Since the $j$ labels are independent, normalization has probability
$(1-q^{-1})^j$. By the direct sum properties of the two kernel
families, the restrictions giving the $2j$ pivot matrices are
independent uniform $r$ by $r$ matrices. This contributes the
factor $c_r^{2j}$. Fix bases $\ell_{ia}$ of the left kernels and
write $E_{iu},J_{ia}$ for the two frames attached to the transposed
product matrix at mark $i$. Define
\[
        c_i=(\ell_{ia}(y))_{1\le a\le r},\qquad
        d_i=(\beta_i(E_{iu}))_{1\le u\le r}.
\]
Here $c_i$ denotes a vector, distinct from the numerical product
$c_r$ above. Conditional on passing all pivots, the vectors $c_i$
are independent and uniform nonzero columns. Indeed each is a
specified column of an independent uniform invertible matrix.

Given $\alpha$ with the required normalizations, all entries of
the vectors $d_i$ are independent uniform elements. For a lift
$\widehat E_{iu}$ in $X$, the entry is the evaluation of $\tau$ on
\[
               \widehat E_{iu}-
               \frac{\alpha(\widehat E_{iu})}{\alpha(x_i)}x_i .
\]
The displayed vectors are independent, since they remain so
modulo the span of the labels by
Theorem~\ref{la:independence}(ii). The $d_i$ are also independent
of the $c_i$.

Let $K_\Sigma=\sum_i K_i$. Expose the restrictions of all the
input tail covectors to $K_\Sigma$. This includes the input pivot
information. Freeze the label and output frames, and all input
covectors other than $z^*$. The remaining variation of $z^*$ is
uniform on a translate of $K_\Sigma^\perp$. On that translate
the differential at $x_i$ is an affine function. Its linear part,
up to a nonzero factor for that mark, is pairing with the image in
$Z/K_\Sigma$ of
\begin{equation}\label{la:coeff}
        A_i=\sum_{a,u=1}^r (c_i)_a(d_i)_u\,V_{iu}J_{ia}
                        \quad\text{in }Z/K_i .
\end{equation}
This follows by applying~\eqref{la:derivsum} only to the increments
in $K_\Sigma^\perp$. The constant term may depend on the exposed
data and need not be evaluated.

We estimate the chance that the two linear parts, or the single
one when $j=1$, are independent. Before fixing $c_i,d_i$, the
vectors $A_i$ in their separate quotients are independent images
of the random matrices $c_i d_i^{\mathsf T}$ under injective
linear maps. Injectivity is exactly the retained property (iv).
For this matrix the zero atom has mass $q^{-r}$. A given nonzero
rank-one value has exactly $q-1$ ordered factorizations and hence
mass
\[
                     \frac{q-1}{(q^r-1)q^r}.
\]
Expose the projected vectors in order. The span of those already
chosen has dimension at most one. Its preimage in $Z/K_i$ has
dimension at most $(j-1)r+1\le r+1$. Thus the chance of a
dependence at this step is at most
\[
                  q^{-r}+q^{r+1}\frac{q-1}{(q^r-1)q^r}
                            =O(q^{2-r}).
\]
This bound uses the distribution before the final exposure of
$z^*$, so the free variation throughout its translate is still
available.

On independence, the joint affine map to $\F^j$ is onto.
The $j$ derivatives are then independent uniform scalars and
all are nonzero with probability $(1-q^{-1})^j$. Nonvanishing
already implies the required restricted surjectivity, so no further
conditioning is needed. Multiplying the factors and restoring the
frame condition gives
\[
                (1-q^{-1})^{2j} c_r^{2j}+O(q^{2-r}),
\]
as claimed.
\end{proof}

\begin{corollary}\label{la:countchart}
Let $C$ count the retained chart marks before hashing and
$C_{\mathrm{all}}$ all the chart marks before hashing. On every
typical orbit,
\[
     \E_{\mathcal O}(C/\bar N-\kappa)^2
        +\E_{\mathcal O}(C_{\mathrm{all}}/\bar N-\kappa)^2
                                  =q^{-\Omega(r)} .
\]
\end{corollary}

\begin{proof}
Write $R_0=|\mathcal R|$. The two estimates of
Theorem~\ref{la:chart} give
\[
 \begin{aligned}
 \E_{\mathcal O} C&=R_0(\kappa+O(q^{2-r})),\\
 \E_{\mathcal O} C(C-1)&=R_0(R_0-1)(\kappa^2+O(q^{2-r})).
 \end{aligned}
\]
Since $R_0/\bar N=1+O(q^{-\Omega(r)})$ and
$1/\bar N=O(q^{1-w})$, expansion gives the first bound.
The second follows from $0\le C_{\mathrm{all}}-C\le N-R_0$.
\end{proof}

\begin{corollary}\label{la:activeincidence}
A uniform marked incidence conditional on chart membership can be
sampled in expected polynomial bit time. For
$b=\lceil\log_2(q^{w-1})\rceil+O(1)$ the same holds for a uniform
active incidence including the full hash.
\end{corollary}

\begin{proof}
The law of Theorem~\ref{la:incidence} is invariant under independent
changes of basis. By the first assertion of Theorem~\ref{la:chart},
rejection for chart membership has constant success probability.
For the full hash draw its linear part uniformly and choose the
translation to force the mark to pass. Equation~\eqref{la:size}
applies after restricting to the chart.

Alternatively redraw $F_0,A$ independently uniformly in every
trial of the list procedure following~\eqref{la:chartidentity}.
The unconditional mean of the left side of~\eqref{la:chartidentity}
for $f=1$ is $p\E C_{\mathrm{all}}$, between a positive constant
and $p\bar N=O(1)$ by the same coverage estimate. The coefficient
on the right is also bounded above and below by positive constants.
Thus the expected number of trials is $O(r)$, and every active
incidence is again sampled with equal probability.
\end{proof}

\section{The two kernel graphs in a random presentation}
\label{la:graphs}

On the chart, projection of the right kernel to the last $r$
coordinates is an isomorphism. The same holds for the left kernel
in the dual coordinates. We can therefore write the two subspaces as
graphs of linear maps $\F^r\to\F^m$. With the block notation of
Section~\ref{la:coord}, put
\begin{equation}\label{la:graphdef}
  \mathsf R_x=-P(x)^{-1}Q(x),\qquad
  \mathsf L_x=-P(x)^{-\mathsf T}R(x)^{\mathsf T}.
\end{equation}
In these formulas $\mathsf R_x$ describes the right kernel in $Z$
and $\mathsf L_x$ the left kernel in $Y^*$. The sign comes from
solving the leading $m$ equations in each space. Equation~\eqref{la:schur}
guarantees the other $r$ equations. For example, the unique right
kernel vector with tail the first standard basis vector has first
coordinate
\begin{equation}\label{la:scalar}
                    a_x=(\mathsf R_x)_{11}.
\end{equation}

The pivot event alone suggests uniformity of these graphs. The
derivative condition also involves the coordinates of the ambient
spaces. In order to obtain uniformity after all the cuts, we first
identify changes of basis preserving the entire chart test.

\subsection{Changes preserving the chart}

Write $\mathcal P_0$ for the following group on a space with our
chosen split into $m$ and $r$ coordinates,
\[
              g(h,u)=(Ah+Cu,u),\qquad
       A\in\GL_m(\F),\quad C\in\Mat_{m\times r}(\F).
\]
Use independent elements $g_R,g_L$ of this group on $Z$ and $Y^*$,
respectively, leaving $X$ fixed. The induced action on the tensor is
\begin{equation}\label{la:graphact}
                M(v)\longmapsto
                      g_L^{-\mathsf T} M(v) g_R^{-1}.
\end{equation}
No coordinate of the label changes. At every label, the leading
block transforms by invertible multiplication from both sides. The
rank, the intrinsic marks and their binary records are preserved.
Furthermore,
\[
                         g_L^{-\mathsf T}e g_R^{-1}=e.
\]
Indeed, $e$ is the product of a tail coordinate vector of $Y$
and a tail coordinate covector of $Z$, and the two indicated
actions fix those factors. Thus the entire family~\eqref{la:pencil}
transforms by the original change of basis. Restricted normal
surjectivity and simplicity of the zero of its determinant are
unchanged. This proves that \emph{every} chart decision is preserved,
including rejections.

At a mark in the chart, the change induced on the matrices is
\[
       \mathsf R_x\longmapsto A_R\mathsf R_x+C_R,\qquad
       \mathsf L_x\longmapsto A_L\mathsf L_x+C_L .
\]
The same $A_R,C_R$ are used at all marks and likewise on the
left. Independence of the resulting graphs therefore needs a
geometric argument.

\begin{lemma}\label{la:orbitgraphs}
Let $B_1,\ldots,B_j$ be $m$ by $r$ matrices whose graphs in
$\F^m\oplus\F^r$ are in direct sum. For uniform $g\in\mathcal P_0$,
the ordered list $(AB_i+C)_{i=1}^j$ is uniform among all such
lists. Its distance in total variation from $j$ independent
uniform matrices is
\begin{equation}\label{la:graphdist}
           1-\prod_{a=0}^{(j-1)r-1}(1-q^{a-m}) .
\end{equation}
The product is one for $j=1$.
\end{lemma}

\begin{proof}
A dependence between graph vectors $(B_i u_i,u_i)$ requires
$\sum_i u_i=0$. Eliminating $u_1$ shows that the direct sum
condition is exactly column independence of the concatenation
\[
             [\,B_2-B_1\quad\cdots\quad B_j-B_1\,].
\]
Acting by $g$ multiplies the concatenation on the left by $A$,
uniform in the full linear group. This makes its columns a uniform
ordered frame, by extension of frames to bases. For every fixed $A$
the first transformed matrix $AB_1+C$ is uniform, independently
of that frame. We have obtained the stated uniformity.

For independent uniform matrices, subtracting the first matrix
from all the others gives an unrestricted uniform concatenation
independent of the first matrix. The probability of column
independence is the product in~\eqref{la:graphdist} by exposing
successive columns. Conditioning any discrete law on an event of
probability $\gamma>0$ changes it in total variation by $1-\gamma$,
as is seen by splitting the absolute difference sum into the two
parts of the space. This gives the distance formula.
\end{proof}

\begin{proposition}\label{la:graphconditional}
Fix a typical orbit, with uniform presentation and any independent
random choices. Select and order $j$ distinct chart marks by data
invariant under~\eqref{la:graphact}. The length may be random.
Conditional on those data, whenever $1\le j\le K_*$, the right and
left lists of graph matrices are independent. Each is uniform
subject to the direct sum condition of Lemma~\ref{la:orbitgraphs}.
Their joint distance from $2j$ independent uniform matrices is
\[
       1-\left(\prod_{a=0}^{(j-1)r-1}(1-q^{a-m})\right)^2
                    \le 2q^{(j-1)r-m}=q^{-\Omega(n)} .
\]
\end{proposition}

\begin{proof}
An additional pair of independent uniform changes
as in~\eqref{la:graphact} preserves the uniform presentation on the
orbit and fixes the conditioning data pointwise. Given the initial
presentation and all choices, both kernel families are in direct
sum by Theorem~\ref{la:independence}(i). The preceding lemma gives
the two uniform conditional laws, independently, after the extra
changes. These laws depend only on $j$, so averaging over the
initial presentation gives the assertion. The product of the two
conditioning probabilities gives the exact distance. For the bound,
sum the geometric progression of failure terms and
use~\eqref{la:smallproduct}.
\end{proof}

Here the conditioning data can include all normalized labels, all
invariant records, all chart decisions and all the bits of an
independent hash on the labels or on the records. In particular
the selection can use an ordering by the normalized labels. The
proposition does not assert that a graph remains random conditional
on the entire presented cube, which already determines it.

\begin{example}
For one selected point the scalar~\eqref{la:scalar} is exactly uniform
even conditional on the indicated data. For two points, the two
right scalars need not be exactly independent. Their difference is
the first entry of the first column of a uniform $r$-frame. This
column is uniform nonzero in $\F^m$. The chance that the two
scalars agree is therefore
\[
                       \frac{q^{m-1}-1}{q^m-1}.
\]
The direct sum condition gives the correction even when the
selection has used many other marks. The proof extends to all
entries of both graphs at once, with no additional error per entry.
\end{example}

\section{A joint Poisson law for partial hash values}
\label{la:poisson}

We now use one affine map shared by all the invariant records.
Random linear equations for isolation have a classical precedent
in Valiant and Vazirani~\cite{VV}. We will use both the early and
late rows of the map. The result concerns a random array whose
number of cells may grow much faster than the expected number of
occupied cells.

\subsection{The experiment and the distance}

Fix a constant bound on the difference
$b-\lceil \log_2(q^{w-1})\rceil$ in absolute value. Set
\[
             p=2^{-b},\qquad \eta=p\bar N\kappa .
\]
There are positive constants bounding $\eta$ above and below by
Theorem~\ref{thm:markcount} and $c_r>1/4$. Fix an integer $t$
with $0\le t\le b$. Put
\[
               \Lambda=2^t,\qquad \lambda=\Lambda\eta .
\]
Read only the first $b-t$ rows of the affine hash $\mathcal H$,
including their translations. Call a chart mark a survivor if it
passes these rows. Let $S$ be the number of survivors, and $D_b$
the number of active marks after all $b$ rows have been read.
In particular $S=D_b$ when $t=0$.

The following four entries make up the tag of a survivor.
\begin{enumerate}[label=\textup{(\alph*)}]
\item the $t$-bit suffix $\sigma$ of its hash on the record,
\item a fresh $k$-bit value $\nu$, obtained by applying one independent
uniform affine binary map to the encoding $\iota(x)$ of its
normalized label,
\item the right graph $\mathsf R_x$,
\item the left graph $\mathsf L_x$.
\end{enumerate}
The same fresh map is applied at \emph{all} survivors. Here $k$ is
any nonnegative integer. A string of zero length has one possible
value, called zero. The tag space is
\[
             \mathcal A=\mathbb F_2^t\times\mathbb F_2^k
                       \times\Mat_{m\times r}(\F)^2.
\]
Write $\mathbf Z=(Z_u)_{u\in\mathcal A}$ for the counts at the
individual tags. Thus $S=\sum_u Z_u$ and $D_b$ is the sum over
the cells with $\sigma=0$.

For an array $\mathbf z$ of nonnegative integer counts write
$|\mathbf z|=\sum_u z_u$. For laws $P,Q$ of such arrays define
\begin{equation}\label{la:weighted}
       d_1(P,Q)=\tfrac12\sum_{\mathbf z}
           (1+|\mathbf z|)\,|P(\mathbf z)-Q(\mathbf z)|.
\end{equation}
This dominates ordinary total variation distance
$d_{\mathrm{TV}}$, defined by dropping the weight. It also
bounds the difference of expectations of any functional bounded
in absolute value by $1+|\mathbf z|$, up to a factor of two.
Both distances decrease upon grouping cells by summing within
each part of a partition, by the triangle inequality and
preservation of the total count.

\begin{theorem}[Joint array law]\label{la:array}
For the fixed bound on the hash length difference there exist
absolute positive constants $\varepsilon$ and $c$, depending only
on that bound, with the following property. On every typical orbit,
for all $\Lambda\le\varepsilon K_*$ and all $k$, the law of
$\mathbf Z$ has $d_1$ distance at most $O(e^{-cK_*})$ from the
law of independent Poisson counts of equal means
\begin{equation}\label{la:cellmean}
                  \frac{\lambda}{|\mathcal A|}
                      =\frac{\eta}{2^k q^{2mr}} .
\end{equation}
The constants may be chosen so the error is $o(e^{-2\lambda})$
uniformly in this range.

The corresponding count law without the chart, using just the
record hash and recording only the suffix, holds on the same
orbits with $\eta$ replaced by $p\bar N$ and equal cell means
$p\bar N$. In this version the presentation can be fixed arbitrarily.
\end{theorem}

The weighted estimate allows a later choice of a distinguished
incidence. Merely controlling each individual cell with a small
additive error would give very little information here. For
instance, $\mathcal A$ has at least $q^{2mr}$ elements, even for
$t=k=0$.

\subsection{A finite independence estimate}

We include a short truncation argument for the needed range of
means. This is an application of inclusion--exclusion, a method
studied for partial information in particular by Linial and
Nisan~\cite{LN}. For a nonnegative integer $v$ write
$\binom vi=0$ for $i>v$.

\begin{lemma}\label{la:trunc}
Suppose $Y$ is a sum of $C$ indicators of common probability $\rho$,
every subfamily of size at most $h$ being independent, with $h\ge1$.
Let $\mu=C\rho$. Then
\[
 d_{\mathrm{TV}}\bigl(\mathcal L(Y),\mathrm{Poisson}(\mu)\bigr)
       \le 2\left(\frac{2e\mu}{h}\right)^h + C\rho^2 .
\]
Also $\Prob[Y\ge h]\le (e\mu/h)^h$.
\end{lemma}

\begin{proof}
The binomial moments $\E\binom Yi=\binom Ci\rho^i$ for $i\le h$
agree exactly with those of a binomial variable $Y'$ with
parameters $C,\rho$. The last moment bounds both tail probabilities
above or at $h$ by $\mu^h/h!$.

For each $0\le j<h$ and $v\ge0$, consider
\[
          B_j(v)=\sum_{i=j}^{h-1}(-1)^{i-j}
                                      \binom ij\binom vi .
\]
For $v<h$ this is the indicator of $v=j$, since the product is
$\binom vj\binom{v-j}{i-j}$ when $v\ge j$. For $v\ge h$ its value
has the fixed sign $(-1)^{h-1-j}$ and magnitude
\[
         \binom vj\binom{v-j-1}{h-j-1}
          \le \binom vj\binom{v-j}{h-j}
          = \binom hj\binom vh .
\]
The magnitude formula follows by writing consecutive binomial
coefficients as sums using Pascal's rule and cancelling. Since
$\E B_j(Y)=\E B_j(Y')$, the difference of the two point
probabilities at $j$ is at most $\binom hj\mu^h/h!$. Summing these
bounds and adding the two tails bounds the total variation by
$2(2e\mu/h)^h$, using $h!\ge(h/e)^h$. The factorial inequality
follows by bounding $\sum_{i=1}^h\log i$ below by
$\int_1^h\log v\,dv$.

For completeness the remaining binomial approximation is the
elementary equal-parameter case of the Poisson approximation of
Le Cam~\cite{LeCam}. A single Bernoulli variable of parameter
$\rho$ has distance $\rho(1-e^{-\rho})\le\rho^2$ from a Poisson
variable of mean $\rho$, by comparing the masses at zero, one and
above one. Couple each such pair to disagree with probability equal
to its distance, by first matching the common mass point by point
and then drawing from the two residual parts. Use independent
couplings for the $C$ pairs. The chance of any discrepancy is at
most $C\rho^2$, and the sum of the independent Poisson variables
is Poisson of mean $\mu$, by multiplication of their probability
generating functions. The triangle inequality finishes the proof.
\end{proof}

Two uses of this argument deserve emphasis. If $C$ varies with
the presentation we can first apply the lemma conditionally.
Also the number of rows in the map does not affect the amount of
independence available. For affinely independent binary strings
$s_1,\ldots,s_j$ the vectors $(s_i,1)$ are linearly independent.
One uniform binary row including the translation therefore sends
these strings to $j$ independent uniform bits, by surjectivity of
the evaluation map. Taking independent rows makes the entire
outputs independent uniform strings of any prescribed length.

\subsection{A proof on a fixed orbit}

\begin{proof}[Proof of Theorem~\ref{la:array}]
Set $h=K_*$. All estimates are now conditional on a typical orbit.
Choose $H\ge1$ large enough, depending only on the admitted hash
lengths, that
\[
             pN,\ p\bar N,\ \eta\le H,\qquad \eta\ge H^{-1}.
\]
Such a choice is possible by the relative count guarantee in
Definition~\ref{la:typical}. All subsequent estimates are uniform
in the orbit. We will reduce $\varepsilon$ a fixed number of times.

First count only the members of the retained set $\mathcal R$.
Given a presentation with $C$ retained chart marks, let $S_0$
be the number of those passing the prefix, and
$\mathbf Z_0$ their tag array. By the affine evaluation observation
and Theorem~\ref{la:independence}(iii), the indicators are
$h$-wise independent with common parameter
\[
             \rho=\Lambda p,\qquad \mu=C\rho\le H\Lambda .
\]
Lemma~\ref{la:trunc} applies for this very presentation. To
replace the Poisson mean $\mu$ by $\lambda$ costs at most
$|\mu-\lambda|$ in total variation. Indeed add an independent
Poisson variable of the difference of means to the smaller one,
and bound the chance of adding anything by its expectation.
Corollary~\ref{la:countchart} gives
\[
       \E_{\mathcal O}|\mu-\lambda|
       \le \Lambda p\bar N
          \sqrt{\E_{\mathcal O}(C/\bar N-\kappa)^2}
                              \le \Lambda q^{-\Omega(r)} .
\]
Also $C\rho^2\le H\Lambda^2 p$. By averaging the conditional
bounds we obtain
\begin{equation}\label{la:countapprox}
 \begin{aligned}
 d_{\mathrm{TV}}\bigl(\mathcal L(S_0),\mathrm{Poisson}(\lambda)\bigr)
 &\le 2(2eH\Lambda/h)^h
          + H\Lambda^2p + \Lambda q^{-\Omega(r)},\\
 \Prob_{\mathcal O}[S_0\ge h]&\le(eH\Lambda/h)^h.
 \end{aligned}
\end{equation}

Next consider tags for the retained population. Condition on
the presentation and prefix rows. The list of surviving labels is
specified. Order the list by the normalized labels. On $S_0<h$
the suffix bits on this list are independent uniform strings by
the same affine evaluation argument, since these rows were drawn
independently of the prefix. Outside the exceptional presentations
of Lemma~\ref{la:binarylabels}, the fresh map likewise gives
independent uniform $k$-bit strings on this list. These strings
are independent of the suffix strings, conditional on the list
and the presentation. This argument covers both maps even when
one has no rows.

For the graphs we must now average over presentations. Insert the
additional independent changes~\eqref{la:graphact} after the two
sets of bits have been chosen. This leaves the law of the experiment
unchanged. The retained set used here is defined by the invariant
conditions in the proof of Theorem~\ref{la:independence}.
The ordered survivor list, both sets of bits and the test of
Lemma~\ref{la:binarylabels} are fixed by the additional changes.
Proposition~\ref{la:graphconditional} thus permits replacing the
two graph lists by fresh independent uniform matrices with cost
$q^{-\Omega(n)}$ on $S_0<h$. The conditional law after replacement
depends only on the length of the list.

Consequently $\mathbf Z_0$ is within
\[
                       (eH\Lambda/h)^h+q^{-\Omega(n)}
\]
in total variation of the experiment drawing the actual count
$S_0$ and attaching independent uniform tags. The exceptional
presentation cost is included here. Replacing $S_0$ by an independent
Poisson count of mean $\lambda$ costs at most the first line
of~\eqref{la:countapprox}, since identical counts can be given
identical tags.

The resulting tag counts are independent Poisson variables. This
is the finite marking property of a Poisson process, for which
see also~\cite[Chapter~5]{LP}. Indeed, with formal variables
$z_u$ the joint generating function is
\[
 \sum_{s\ge0}e^{-\lambda}\frac{\lambda^s}{s!}
            \left(\frac1{|\mathcal A|}\sum_u z_u\right)^s
       =\prod_{u\in\mathcal A}
                 \exp\left(\frac{\lambda}{|\mathcal A|}(z_u-1)\right).
\]
Coefficient comparison gives the claimed law, denoted below by
$Q$. In particular the entire error so far is independent of the
number of tag cells.

Choose $\varepsilon\le1/(8eH)$. Since $p=O(q^{1-w})$ and
$h=\lfloor r/100000\rfloor$, all bounds above give
\[
                 d_{\mathrm{TV}}(\mathcal L(\mathbf Z_0),Q)
                                      =O(e^{-c_0 h})
\]
for some $c_0>0$ independent of further decreases in $\varepsilon$.
For a coupling of arrays of these two laws that disagrees with
probability equal to total variation, denote the ideal array by
$\mathbf Z'$ and its total by $S'$. The definition of $d_1$ gives
\[
  d_1(\mathcal L(\mathbf Z_0),Q)
       \le \tfrac12\E\left[(2+S_0+S')
                         \mathbf 1_{\mathbf Z_0\ne\mathbf Z'}\right].
\]
This follows by summing the unmatched probabilities on both sides.
The second moments of $1+S_0$ and $1+S'$ are $O((1+H\Lambda)^2)$.
For $S_0$ use pairwise independence given the presentation and
$\mu\le H\Lambda$, and for $S'$ use the Poisson factorial moments.
Cauchy--Schwarz bounds the last display by
$O((1+H\Lambda)e^{-c_0h/2})$.

Finally let $U=S-S_0$ count survivors discarded in the proof.
Uniformity of a single prefix, regardless of the record, gives
\[
               \E_{\mathcal O}U
                \le \rho(N-|\mathcal R|)\le \Lambda q^{-\Omega(r)}.
\]
A second moment of this discarded count would require controlling
coincidences among the discarded strings. We use the natural coupling
with the retained array and only its second moment. Explicitly,
\[
 \begin{aligned}
 d_1(\mathcal L(\mathbf Z),\mathcal L(\mathbf Z_0))
 &\le \tfrac12\E_{\mathcal O}U
          +\E_{\mathcal O}\big[(1+S_0)\mathbf 1_{U>0}\big]\\
 &\le \tfrac12\E_{\mathcal O}U
        +\sqrt{\E_{\mathcal O}(1+S_0)^2\,\E_{\mathcal O}U}.
 \end{aligned}
\]
The first inequality follows by splitting the total unmatched weight
$2+S+S_0$ on $U>0$ into $U$ and $2(1+S_0)$. This completes the
weighted estimate for all marks, with some positive exponent
$c$ after absorbing polynomial factors in $h$. Shrinking
$\varepsilon$ once more so that $2H\varepsilon<c$ gives the
uniform little-oh assertion.

For the claim without a chart take $C=|\mathcal R|$ and replace
$\kappa$ by $1$. The mean estimate now follows directly from
Definition~\ref{la:typical} and the retained fraction. Only the
suffix strings are used. Their conditional law requires no
exceptional presentation estimate and the graph step is omitted.
The same truncation, weighting and restoration of discarded marks
apply. Decrease the constants to cover both forms of the result.
\end{proof}

In particular, summing out the fresh bits and both graphs gives the
Poisson approximation for $D_b$ of mean $\eta$, and retaining the
single coordinate~\eqref{la:scalar} amounts to a uniform split into
$q$ classes. In the experiment without a chart the corresponding
total after the full hash has mean parameter $p\bar N$. Both parameters
are bounded above and below by positive constants. A Poisson variable
of mean $\theta$ takes value one with probability $\theta e^{-\theta}$,
so both isolation probabilities have uniform positive lower bounds.
This proves the isolation and distribution assertions of
Theorem~\ref{thm:overviewlaw}.

\section{Conditioning on a survivor}
\label{la:conditional}

Above a given cube and hash there are $D_b$ active incidences.
Two natural sampling rules are to choose an incidence uniformly
from the entire experiment or to condition the ordinary experiment
on $D_b=1$. They agree after restricting the first rule to
$D_b=1$. Their effects on the other points are different, and the
joint array estimate permits quantifying that difference.

\subsection{Singletons and distinguished incidences}

Continue with the range of parameters in
Theorem~\ref{la:array}. Write $\mathcal A_0$ for the tag cells
with zero suffix and $\mathcal A_1$ for their complement. For a
tag $u$, let $\mathbf e_u$ be the count array with just one point
at $u$. Let $\mathbf Z'$ be the independent Poisson array of
Theorem~\ref{la:array} and let $\mathbf Z'_1$ be its restriction
to $\mathcal A_1$, extended by zero to the other cells.
Take $\xi$ uniform in $\mathcal A_0$ independently of this array.

\begin{theorem}\label{la:singleton}
On every typical orbit the following approximations hold in
ordinary total variation with error $O(e^{-cK_*})=o(e^{-2\lambda})$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Conditional on $D_b=1$, let $\xi_*$ be the tag of the unique
active point. The joint law of $(\xi_*,\mathbf Z)$ is approximated
by that of $(\xi,\mathbf e_\xi+\mathbf Z'_1)$.
\item Under the uniform active incidence law on the orbit, let
$\xi_*$ be the tag of the distinguished point. The joint law of
$(\xi_*,\mathbf Z)$ is approximated by that of
$(\xi,\mathbf e_\xi+\mathbf Z')$.
\end{enumerate}
In particular the two laws of $S$ are approximated by
$1+\mathrm{Poisson}(\lambda-\eta)$ and
$1+\mathrm{Poisson}(\lambda)$, respectively.
\end{theorem}

\begin{proof}
In the ideal array, the sum over $\mathcal A_0$ is Poisson of
mean $\eta$ and independent of all cells in $\mathcal A_1$.
Conditional on that sum being one, its unique occupied cell is
uniform over $\mathcal A_0$ by equality of the means. The event has
probability $\eta e^{-\eta}$, bounded away from zero. Restricting
the two laws to an event of this kind and dividing by their
probabilities multiplies total variation by at most a bounded
factor. Indeed for any subevent compare the two numerators and
then the two denominators, using that each numerator is at most
its own denominator. The distinguished tag is determined by the
array under this conditioning. This proves (i).

For (ii), let $g$ be any function with values in $[0,1]$ on
the space of the indicated pairs. By counting incidences as
in~\eqref{la:size}, the expectation under the incidence law is
\begin{equation}\label{la:palmsum}
    \frac{\E_{\mathcal O}\sum_{u\in\mathcal A_0}
                               Z_u g(u,\mathbf Z)}
         {\E_{\mathcal O}D_b}.
\end{equation}
Both numerator and denominator are expectations of functions
bounded by the total count. Each therefore changes by at most
twice the weighted error of Theorem~\ref{la:array} on replacing
the array by the ideal one. The ideal denominator is $\eta$.
For a Poisson variable of mean $\theta$, the mass at $j$ times
$j$ is $\theta$ times the mass at $j-1$ for $j\ge1$. Applying
this identity in coordinate $u$ and using independence, the ideal
ratio becomes
\[
    \frac{1}{\eta}
     \sum_{u\in\mathcal A_0}\frac{\lambda}{|\mathcal A|}
                           \E g(u,\mathbf Z'+\mathbf e_u)
          =\E g(\xi,\mathbf Z'+\mathbf e_\xi).
\]
This proves (ii) by taking indicators for $g$. Summing the arrays
gives the two one-dimensional claims.
\end{proof}

For example, in an active incidence the conditional probability of
having no other active mark is $e^{-\eta}+O(e^{-cK_*})$.
On this event the law of the presentation and hashes is
\emph{exactly} the ordinary law conditional on one active mark.
Indeed the weighting in~\eqref{la:palmsum}, applied also to the
full experiment, is constant when $D_b=1$. This identifies a
distributional relation without assuming an efficient test that
the other marks are absent.

\subsection{Empty sets of patterns}

Let $\mathcal B$ be a fixed subset of
$\mathbb F_2^k\times\Mat_{m\times r}(\F)^2$ of relative size
$\gamma$. In particular membership can specify fresh bits alone,
or the value of one scalar of either kernel graph. Let $E_{\mathcal B}$
be the event that none of the $S$ survivors has its last three tag
entries in this subset.

\begin{corollary}\label{la:empty}
On every typical orbit one has
\[
\begin{aligned}
 \Prob_{\mathcal O}(E_{\mathcal B})
       &=e^{-\gamma\lambda}+o(e^{-2\lambda}),\\
 \Prob_{\mathcal O}(E_{\mathcal B}\mid D_b=1)
       &=(1-\gamma)e^{-\gamma(\lambda-\eta)}
                                            +o(e^{-2\lambda}),\\
 \Prob_{\mathrm{inc},\mathcal O}(E_{\mathcal B})
       &=(1-\gamma)e^{-\gamma\lambda}+o(e^{-2\lambda}).
\end{aligned}
\]
The third probability is for a uniform active incidence on
the orbit. The estimates are uniform in the subset.
\end{corollary}

\begin{proof}
For the ordinary experiment the relevant total is approximated by
a Poisson count of mean $\gamma\lambda$, by summing cells in
Theorem~\ref{la:array}. For either of the other experiments,
the distinguished point avoids the subset with probability
$1-\gamma$ in the ideal model. Independently the remaining count
in the subset is Poisson, of respective means
$\gamma(\lambda-\eta)$ and $\gamma\lambda$ by
Theorem~\ref{la:singleton}. Taking its zero probability gives
the remaining formulas.
\end{proof}

Setting $\gamma=1$ recovers
$\Prob_{\mathcal O}(S=0)=e^{-\lambda}+o(e^{-2\lambda})$.
For $t=0$, the second formula reduces to $1-\gamma$ up to the
error, since conditioning on a single active point then fixes the
whole size of the population. As a different specialization, a
prescribed pattern of $k$ fresh bits has $\gamma=2^{-k}$, even
if $k$ varies with the format. At fixed $\gamma<1$ all three
displayed estimates have relative errors tending to zero, also
for growing $\lambda$ in the allowed range.

\subsection{Several nested prefixes}

An individual array also specifies the population at every later
stage of the hash. Write $S_i$ for the number of survivors when
a further $i$ rows of the suffix have been read, so
$S_0=S$ in this subsection and $S_t=D_b$. The following
description keeps the dependence between these counts.

\begin{corollary}\label{la:nested}
The list
\[
             (S_0-S_1,\ldots,S_{t-1}-S_t,S_t)
\]
is approximated within $O(e^{-cK_*})$ in total variation by
independent Poisson variables of means
\[
                  \lambda/2,\ldots,\lambda/2^t,\eta,
\]
where the initial list of means is empty for $t=0$.
Conditional on $D_b=1$, one may replace the last entry of the
ideal list by the constant one and keep the others unchanged.
Under a uniform active incidence one may add one to the last
entry and keep the others unchanged.
\end{corollary}

\begin{proof}
Group the cells by the location of the first one in the suffix,
reserving a last group for the all-zero suffix. The fraction of
tags with first one at index $i$ is $2^{-i}$ for $1\le i\le t$.
Their count is $S_{i-1}-S_i$. For the last group the fraction is
$1/\Lambda$. Apply Theorems~\ref{la:array} and~\ref{la:singleton}
to these disjoint sums.
\end{proof}

For instance, conditional on a final singleton, the ideal
probability that it is already the only survivor after $i$ further
rows is $\exp(-\lambda 2^{-i}+\eta)$. Indeed only the later
differences must vanish. The approximation error in this probability
is again $o(e^{-2\lambda})$ even if it is tested at a format-dependent
index $i$.

\subsection{Events determined before the suffix}

The tag experiment describes specific observations on the surviving
points. Some observations use the entire cube or information about
points that have already been removed by the prefix. There is a
separate estimate valid for all such events, with just one
restriction on when the observation is made.

Let $\mathcal G$ consist of the presentation, the prefix rows with
their translations, and any additional randomness independent of
the entire hash and presentation. It can include the fresh map.
In particular a $\mathcal G$-measurable event may make
arbitrary use of the presentation. Put
\[
      f_\Lambda(0)=0,\qquad
      f_\Lambda(j)=\frac j\Lambda(1-1/\Lambda)^{j-1}
                            \quad(j\ge1)
\]
with $0^0=1$. This is the probability of one success in $j$
independent trials of parameter $1/\Lambda$.

\begin{proposition}\label{la:transfer}
For any $\mathcal G$-measurable event $R$ on a typical orbit,
uniformly over such events,
\begin{equation}\label{la:transition}
       \Prob_{\mathcal O}(R\mid D_b=1)
           =\frac{\E_{\mathcal O}[\mathbf1_R f_\Lambda(S)]}
                       {\eta e^{-\eta}}+o(e^{-2\lambda}).
\end{equation}
Suppose also that $\Lambda\to\infty$, still within the range of
Theorem~\ref{la:array}. Write $\rho_R=\Prob_{\mathcal O}(R)$ and
$v_+=\max(v,0)$. There exist constants $c_1,c_2>0$ depending only
on the hash length bound, and a nonnegative error
$\delta=o(e^{-2\lambda})$ independent of $R$, such that
\begin{align}
 \Prob_{\mathcal O}(R\mid D_b=1)
   &\ge \frac{c_1}{\Lambda}
                 \big(\rho_R-e^{-\lambda}-\delta\big)_+,
                    \label{la:firsttransfer}\\
 \rho_R\ge e^{-\lambda/2}\quad&\Longrightarrow\quad
       \Prob_{\mathcal O}(R\mid D_b=1)\ge c_2\rho_R
                    \label{la:secondtransfer}
\end{align}
for all sufficiently large $n$.
\end{proposition}

\begin{proof}
Except with probability $o(e^{-2\lambda})$ the entire list of
survivors is retained and has length below $K_*$. This is precisely
the sum of the bound on $\Prob_{\mathcal O}[S_0\ge K_*]$ for the
\emph{retained} count in~\eqref{la:countapprox} and the first
moment bound for discarded survivors. On this good event, which
is determined before the suffix, its independent uniform values
on the list give conditional singleton probability
$f_\Lambda(S)$, even given $\mathcal G$. Multiply by $\mathbf 1_R$
and average. The denominator is $\eta e^{-\eta}+o(e^{-2\lambda})$
by Theorem~\ref{la:array}, and is bounded below, proving
\eqref{la:transition}.

For the upper tail use the comparison to a Poisson
variable $P_\lambda$ of mean $\lambda$ directly. Take
$u=\lceil 8H\Lambda\rceil$ with $H$ as in the proof of
Theorem~\ref{la:array}. Then
\[
   \Prob_{\mathcal O}(S\ge u)
     \le \frac{\lambda^u}{u!}+o(e^{-2\lambda})
     \le (e/8)^u+o(e^{-2\lambda})=o(e^{-2\lambda}).
\]
Here $\lambda^u/u!$ is the expectation of
$\binom{P_\lambda}{u}$. The last estimate uses $\lambda\to\infty$
and $u\ge8\lambda$. For $\Lambda\ge2$ one has
$\log(1-1/\Lambda)\ge-2/\Lambda$ by integrating
$1/(1-v)$ up to $1/\Lambda$. Hence on $1\le S<u$,
\[
         f_\Lambda(S)\ge
               (S/\Lambda)\exp(-2u/\Lambda)
                        \ge (S/\Lambda)\exp(-16H-2).
\]
Remove the bad lists, the upper tail and the event $S=0$
from $R$ in the joint probability of $R$ and $D_b=1$.
Corollary~\ref{la:empty} with $\gamma=1$ gives the cost
$e^{-\lambda}+o(e^{-2\lambda})$ for empty lists. The conditional
probability just proved on each remaining list is bounded below
by a constant times $1/\Lambda$. Dividing by a probability at
most one proves~\eqref{la:firsttransfer}.

For the stronger bound use
\[
 \begin{aligned}
 \Prob_{\mathcal O}(S<\lambda/10)
   &\le e^{\lambda/10}\E_{\mathcal O}e^{-S}\\
   &\le e^{-(1-e^{-1}-1/10)\lambda}
                         +o(e^{-1.9\lambda})
     =o(e^{-\lambda/2}).
 \end{aligned}
\]
The second inequality uses the count approximation for a bounded
function and the generating function of $P_\lambda$.
Thus if $\rho_R\ge e^{-\lambda/2}$, at least half its probability
for all sufficiently large $n$ lies on good lists with
$\lambda/10\le S<u$. On those lists $S/\Lambda\ge\eta/10$
is bounded below by a positive constant. Applying the same joint
probability argument yields~\eqref{la:secondtransfer}.
\end{proof}

The subtraction in~\eqref{la:firsttransfer} has a simple source.
An observation made before the remaining rows can already detect
that the population is empty. Such observations never occur after
conditioning on a singleton. For $\Lambda=1$ the exact conditional
factor is the indicator of $S=1$, so the growing-prefix-mean
assumption in the lower bounds also has a role.

As a scale comparison, put $B=n+\lceil\log_2 q\rceil$ and take
the largest power of two no greater than
$\varepsilon\min(K_*,\log B)$ for $\Lambda$. Then $\lambda$
tends to infinity but is $O(\log B)$. All the exponential
probabilities $e^{-a\lambda}$ with fixed $a>0$ are at least
inverse polynomial in $B$. In this regime \eqref{la:transition}
still has an absolute error of smaller order than $e^{-2\lambda}$.
The formulas describe what happens to an event specified before
the suffix. Obtaining such an event with a desired probability
or recognizing an isolated point on a given pencil requires
separate information.

\section{Linear equations for comparison}\label{sec:frames}

We now turn to reconstruction. In the marked problem a comparison is required to carry a specified projective label to another specified label. The promise concerns the two labels themselves. Equality of their records alone need not imply that promise. In the unmarked problem there is no constraint on the image of a label.

Throughout, the field is supplied in a polynomial basis over its prime field, with an irreducible polynomial and the characteristic given. Arithmetic and the equality test cost $\mathrm{poly}(\log q)$ bit operations. Subfields used as ground fields in explicit extensions retain their given coordinates. This specifies the cost model also for the field computations in the preceding sections.

\subsection{Two different linearizations}

A frame is an ordered independent list $v_1,\ldots,v_b$ in $X$. Put $M_i=M(v_i)$ and define the vector space
\[
   \mathcal E(M_1,\ldots,M_b)
     =\{(U,V)\in\End(Y)\times\End(Z): U M_i=M_i V,\ 1\le i\le b\}.
\]
Call the frame scalar if this space consists of pairs $(aI,aI)$ only. The name concerns the simultaneous endomorphisms of the slices. For proposed images $y_i$ the equations
\begin{equation}\label{eq:linearcomparison}
                 P M_i=M'(y_i) Q,\qquad 1\le i\le b,
\end{equation}
are linear in all $2n^2$ entries of $P,Q$.

\begin{lemma}\label{lem:linearity}
If \eqref{eq:linearcomparison} has an invertible solution $(P_0,Q_0)$ then its entire solution space is the image of $\mathcal E(M_1,\ldots,M_b)$ under
\[
                        (U,V)\longmapsto (P_0 U,Q_0 V).
\]
In particular, at the true images of a scalar frame in a comparison the coefficient matrix has rank $2n^2-1$.
\end{lemma}
\begin{proof}
Left multiplication by $P_0^{-1}$ and substitution of $P_0^{-1}M'(y_i)=M_iQ_0^{-1}$ give the assertion in both directions.
\end{proof}

The second linearization concerns the entire comparison equation. Let $\mathfrak s_M$ consist of triples $(A,B,C)$ of endomorphisms of $X,Y,Z$ for which
\begin{equation}\label{eq:lie}
                   M(Av)-B M(v)+M(v) C=0\qquad(v\in X).
\end{equation}
It always contains $(aI,(a+c)I,cI)$. We say $M$ has scalar infinitesimal stabilizer when these triples exhaust the space. Indeed, differentiating \eqref{eq:comparison} at an invertible solution gives exactly \eqref{eq:lie} with
\begin{equation}\label{eq:tangent}
          A=f^{-1}\dot f,\qquad B=P^{-1}\dot P,\qquad C=Q^{-1}\dot Q.
\end{equation}
One may take derivatives throughout over the ring of dual numbers $F[\epsilon]/(\epsilon^2)$. All three inverse operations and the chain rule then have their usual algebraic meaning in every characteristic.

We shall also require that $M$ is injective, referring to this property as injectivity of the label flattening. It is preserved under comparison. For injective $M'$ choose a left inverse $L'$ defined on the whole space of matrices by linear extension. A comparison necessarily has
\begin{equation}\label{eq:recoverf}
                          f(v)=L'(P M(v) Q^{-1}).
\end{equation}
The formula alone will be used to propose $f$. We will still require \eqref{eq:comparison} on a basis of $X$.

\subsection{Counting by geometric eigenspaces}

For a square matrix $A$ of side $n$ let
\[
       j(A)=n-\max_{\lambda\in\overline F}
                      \dim_{\overline F}\ker(A-\lambda I).
\]
This defect is zero exactly for scalars. When $j(A)\le j<n/2$, the eigenvalue with eigenspace of dimension at least $n-j$ is unique. Frobenius preserves its multiplicity as a geometric eigenvalue, so uniqueness places it in $F$. Subtracting this scalar leaves rank at most $j$. A factorization into matrices of sizes $n$ by $j$ and $j$ by $n$ shows that there are at most $q^{1+2nj}$ such matrices. For $j\ge n/2$ the same bound follows from the total $q^{n^2}$.

\begin{lemma}\label{lem:defect}
Fix a pair $(U,V)$ whose maximum defect is $j$. The linear map $D\mapsto UD-DV$ has rank at least $nj$. For a triple $(A,B,C)$ of maximum defect $j$, the operator on pencils on the left of \eqref{eq:lie} has rank at least $n^2j$.
\end{lemma}
\begin{proof}
Passing to the algebraic closure does not change ranks. In the pair problem, if $U$ has maximum defect, triangularize $V$ and solve the equations in successive columns. Each column has at most $n-j$ free entries since the new diagonal operator is $U-\lambda I$ for an eigenvalue of $V$. If $V$ has maximum defect, transpose first.

In the triple problem, on the tensor product $X^*\otimes Y\otimes Z^*$ the operator is the sum of the actions of $A^\trans,-B,C^\trans$ on the respective factors. Choose a maximum-defect factor and triangularize the other two. In triangular block order there are $n^2$ diagonal blocks, each the selected matrix plus a scalar. Each contributes at most $n-j$ free entries in solving the homogeneous system. The kernel dimension bound follows.
\end{proof}

\begin{proposition}\label{prop:scalarbounds}
On a uniform pencil the probability of failure of injectivity is at most $q^{n-n^2}$. The probability of failure of the scalar infinitesimal condition is at most
\begin{equation}\label{eq:lieprob}
                q^{-n^3}+\sum_{j=1}^n q^{3-(n^2-6n)j}.
\end{equation}
For a fixed frame of $b$ labels on a uniform pencil, let $R_b$ be the cardinality of $\mathcal E$ on their slices. Then
\begin{equation}\label{eq:pairmean}
              \E(R_b-q)
               \ \le\ q^{2-bn^2}+\sum_{j=1}^n q^{2-(b-4)nj}.
\end{equation}
\end{proposition}
\begin{proof}
For each nonzero label vector the cost of a zero slice is $q^{-n^2}$, giving the first estimate. For \eqref{eq:lieprob} a triple of positive maximum defect $j$ costs at most $q^{-n^2j}$ by Lemma~\ref{lem:defect}, and the counting bound gives at most $q^{3+6nj}$ choices. A scalar triple outside the required relation forces the entire pencil to vanish. This proves \eqref{eq:lieprob}. Since the solution space in \eqref{eq:lie} is linear over $F$, equality with the scalar space over $F$ also gives equality after any field extension.

For the last claim, the $b$ slices at a fixed frame are independent uniform matrices. A pair of positive maximum defect $j$ costs at most $q^{-bnj}$ and there are at most $q^{2+4nj}$ choices. An unequal scalar pair requires all $b$ slices zero and there are at most $q^2$ such pairs. The sum computes an upper bound on the expectation of the number of pairs outside the common scalars.
\end{proof}

\subsection{All short frames over a transverse point}

A frame recovered from the ordered products is a function of the whole pencil. To apply a linear comparison test to it we need an estimate uniform over choices of lifts. A condition on the slices must now be taken into account. At a transverse point all lifted slices in the tangent kernel have a prescribed zero block.

\begin{lemma}\label{lem:blockrank}
In adapted bases at a rank-$m$ slice, restrict $D$ to the subspace with bottom right $r$ by $r$ block zero. For any pair of positive maximum defect $j$ the rank of $D\mapsto UD-DV$ on this subspace is at least $(n-2r)j$ for all sufficiently large $n$ with \eqref{eq:scales}.
\end{lemma}
\begin{proof}
The rank loss on restriction is at most $r^2$. If $j\ge n/4$, then $r^2\le2rj$ for large $n$, so the bound follows. For $j<n/4$ both dominant eigenvalues belong to $F$. If they coincide, subtract the same scalar from $U$ and $V$. The two resulting matrices have rank at most $j$. On the complementary block of dimension $r^2$, left multiplication has image dimension at most $rj$ because only $r$ columns occur. Right multiplication likewise has image dimension at most $rj$. Hence the rank loss is at most $2rj$.

For distinct dominant eigenvalues $\alpha,\beta$, apply a basis of the left $\alpha$-eigenspace of $U$ to the output on the left, and a basis of the right $\beta$-eigenspace of $V$ on the right. This compression of the output is $\alpha-\beta$ times the corresponding compression of the input. The unrestricted rank is thus at least $(n-j)^2$. After the loss of $r^2$ this is at least $nj$ for $j<n/4$ and $r^2\le n$ when $n$ is sufficiently large.
\end{proof}

\begin{proposition}\label{prop:allframes}
Except with probability $q^{-\Omega(n)}$ over $M$, the following holds at every transverse label of corank $r$. Any eight lifts in $X$ of eight independent elements of $W$ form a scalar frame. On the same probability estimate we may impose injectivity of the label flattening and the scalar infinitesimal condition.
\end{proposition}
\begin{proof}
For a fixed label condition on its rank-$m$ matrix and surjective normal data. For a fixed independent list in $W$ choose lifts by a linear section and then add arbitrary fixed multiples of the marked vector. On this list the eight matrices are independent uniform matrices with the zero block. Indeed the other entries on a complementary basis of $X$ are still independent uniform, and the translations by multiples of the fixed slice preserve the zero block. Lemma~\ref{lem:blockrank} and the counting argument of \eqref{eq:pairmean} give the bound
\[
     q^{2-8(n^2-r^2)}
       +\sum_{j=1}^n q^{\,2+4nj-8(n-2r)j}
                 =q^{-\Omega(n)}
\]
for failure of the scalar frame property. There are at most $q^{8(w+1)}$ choices of the list and all its lifts. Summing the estimates first in this conditional experiment and then over labels costs an additional factor at most $L_n\pi_r=O(T)$. Both losses are absorbed since $w=O(\sqrt n)$. The final conditions follow from Proposition~\ref{prop:scalarbounds}.
\end{proof}

All the conclusions of Proposition~\ref{prop:allframes} are preserved by change of bases. In particular a proof using a uniform presentation gives the assertion for every presentation of a source in the good set. We will not need a bound on the number of connected components of any stabilizer.

\section{Elimination with a bounded number of parameters}\label{sec:elimination}

We give the algebraic algorithms used in both reconstructions. In particular, the cost bound counts field bits even when the number of field elements is exponentially larger than the degree bounds. The two applications have, respectively, nine parameters and $24n-1$ parameters. A cost singly exponential in the number of parameters with polynomial base will distinguish their running times.

\subsection{Fields and scalar roots}

When a calculation requires $B$ distinct elements we use the current field of size $Q$ if $Q\ge B$. Otherwise take the least positive $e$ with $Q^e\ge B$. Then $Q^e<B^2$. A defining polynomial of degree $e$ can be found deterministically by listing monic polynomials and testing all monic trial divisors of degrees up to $e/2$. The cost is polynomial in $B$, including field arithmetic at this size. The existence of irreducibles follows also by considering the roots of $x^{Q^e}-x$ in a splitting field. They form a field of size $Q^e$, and for $e>1$ the union of the roots of $x^{Q^i}-x$ for proper divisors $i$ of $e$ has size at most $\sum_{1\le i\le e/2}Q^i<Q^e$. Thus some element has degree $e$. We only need a bounded number of extensions in any calculation. Testing for membership in a previous field is a coordinate test.

\begin{lemma}\label{lem:roots}
The roots in a represented finite field of a nonzero univariate polynomial of degree $D$ can be listed with their multiplicities in $\mathrm{poly}(D,\log Q)$ bit operations in expectation, where $Q$ is the field size. The procedure is deterministic in characteristic two and always correct in any characteristic.
\end{lemma}
\begin{proof}
Take the greatest common divisor with $T^Q-T$ using modular powering. The result is the product of the distinct linear factors over the field, with no multiplicities. We describe splitting for this special case of finite-field factorization, using the quadratic character idea of Cantor and Zassenhaus \cite{CZ} in odd characteristic.

If $Q=2^h$, for each basis element $a$ over the binary field split each remaining factor by the zero set of
\[
                     \sum_{i=0}^{h-1}(aT)^{2^i}
\]
using a greatest common divisor. The trace polynomial takes values in the binary field since squaring preserves its value. It is nonzero of degree below $Q$, so its associated linear functional is nonzero. For any distinct roots $x,y$ the map $a\mapsto\tr(a(x-y))$ is nonzero as multiplication by $x-y$ permutes the field. Some basis element therefore separates the roots.

In odd characteristic take a fresh uniform shift $c$ in each round. Split by zero and the two signs of $(T+c)^{(Q-1)/2}$. These are computed by greatest common divisors with $T+c$ and the two sign polynomials modulo each remaining factor. For any distinct roots $x,y$, the ratio $(x+c)/(y+c)$ runs through the projective line minus $1$ as $c$ runs through the field. The zero and pole separate the roots, as do all nonsquares. The chance of separation is at least $1/2$. The probability some pair is still together after $t$ rounds is at most $D^2 2^{-t}$, yielding expected $O(1+\log(D+1))$ rounds. Uniform field samples can be obtained by rejection on binary coordinates with bounded expected overhead. Finally divide the original polynomial repeatedly by each recovered linear factor to obtain its multiplicity. All power computations used in splitting require only polynomially many operations.
\end{proof}

\subsection{Compressing linear equations}

\begin{lemma}\label{lem:compression}
Given $a\ge h\ge1$ there is a deterministically constructible list of $\mathrm{poly}(a)$ matrices of size $h$ by $a$ such that for every full-column-rank $a$ by $h$ matrix $L$, some list member $W$ makes $WL$ invertible. The construction permits an extension field and uses $\mathrm{poly}(a,\log q)$ bit operations.
\end{lemma}
\begin{proof}
Use a field with at least $2+a^2+ah$ elements. Find $\alpha\ne0$ whose first $a$ powers starting at power zero are distinct. The forbidden nonzero elements are roots of $x^i-1$ with $1\le i<a$, so trying $2+\sum_{i<a} i$ distinct elements suffices. For $ah+1$ distinct values of $t$ use the folded evaluation matrices
\[
              W_t(i,j)=(\alpha^i t)^j,\qquad
                    0\le i<h,\quad 0\le j<a.
\]
This is the rank-preserving evaluation principle in \cite{FG}. To prove it here regard the columns of $L$ as coefficients of independent polynomials of degree below $a$. By invertible column operations give them distinct leading degrees $e_1,\ldots,e_h$. In the determinant of the evaluated columns the coefficient of $t^{\sum_j e_j}$ is the product of their leading coefficients times the Vandermonde determinant on $\alpha^{e_j}$. It is nonzero. The degree is at most $h(a-1)$, which proves that some evaluation works.
\end{proof}

Suppose a homogeneous linear system in $h+1$ coordinates has rank $h$ at a desired point of a parameter space. Normalize one coordinate nonzero on the solution line to one. After deleting that column the remaining matrix has rank $h$ since a relation would give another kernel vector with the normalized entry zero. For each compression in Lemma~\ref{lem:compression} solve the compressed square inhomogeneous system by determinants. Require the compressed determinant to be nonzero and check the full uncompressed equations. We call each such rational formula, with its nonvanishing condition, a chart. Trying all normalizations and compressions takes only a polynomial number of charts.

If the system sizes and degrees of entries are polynomial in $n$, the resulting rational functions have a common denominator of polynomial degree and numerators of polynomial degree. A bounded succession of matrix inversions, multiplications and linear maps on these data still has common denominators and degrees bounded by $n^{O(1)}$. For example, write a matrix as $U/\delta$ with polynomial entries in $U$. Its inverse, where defined, is $\delta\,\mathrm{adj}(U)/\det U$. A formula for a determinant of a matrix of side $h$ with entries of degree $D$ has degree at most $hD$. These calculations in $d$ parameters can be performed by evaluation on a grid of more than the degree bound in each variable followed by successive univariate interpolation. Vanishing denominators need not be evaluated as fractions, since the determinant and adjugate calculations apply to the cleared matrices. This costs $n^{O(d+1)}$ field operations. In particular the determinant calculations do not require enumerating permutations.

\subsection{Which common roots have to be found?}

\begin{theorem}\label{thm:eliminate}
Given $s=n^{O(1)}$ polynomials of degrees at most $D=n^{O(1)}$ in $d=O(n)$ variables over a represented finite field $K$, all common $K$-roots at which the Jacobian has column rank $d$ can be listed in
\[
                     n^{O(d+1)}\,\mathrm{poly}(\log |K|)
\]
expected bit operations. The algorithm is always correct, and deterministic in characteristic two. Polynomially many nonvanishing conditions of the same degree bound can be checked along with the roots.
\end{theorem}

The hypothesis on the Jacobian is local to the desired roots. For instance a subsystem used in the calculation may have a curve of solutions elsewhere. An algorithm requiring finiteness of its entire zero set would need a separate justification in this application.

\begin{proof}
For $d=0$ test the empty tuple. For positive $d$, try the at most $s^d$ choices of $d$ equations, skipping the calculation entirely if $s<d$. A point of full Jacobian column rank has an invertible square Jacobian in at least one such choice. Denote a selected system by $F_1,\ldots,F_d$ and take $D\ge1$. The following deformation and characteristic determinant implement a version of the generalized characteristic polynomial method \cite{Canny}.

\smallskip
\noindent\emph{A finite algebra.}
With a new indeterminate $u$ use equations
\begin{equation}\label{eq:deformation}
                        F_i(X)+uX_i^{D+1}=0
                                \quad(1\le i\le d).
\end{equation}
Over $K(u)$ the quotient algebra has basis the $H=(D+1)^d$ monomials with every exponent at most $D$. Indeed, replace each factor $X_i^{D+1}$ by $-u^{-1} F_i$. Each replacement lowers total degree. To check uniqueness of reduction, use induction on total degree. Two different first choices at $i,j$ can both be followed by replacing the other original factor, giving the same polynomial with both replacements made. Its terms and all intermediate terms have lower degree, so induction proves equality of the final reductions. Two choices involving the same variable give identical first expressions. Extend reduction linearly. It kills all monomial multiples of the equations and fixes the proposed basis monomials, proving their independence as well as spanning.

Let $M_j$ be the matrix of multiplication by $X_j$ in this basis. The matrices commute. Their entries are polynomials in $u^{-1}$ of degree at most $dD+1$. Store reductions of monomials up to total degree $dD+1$, in increasing degree order. There are $\binom{dD+1+d}{d}$ such monomials, at most $(O(D+1))^d$. A reduction by a predetermined variable uses only earlier reductions. The total cost is polynomial in $n$ and $(O(D+1))^d$.

\smallskip
\noindent\emph{Simple roots persist.}
At a root $x$ of the square subsystem with invertible Jacobian at zero deformation, a solution of \eqref{eq:deformation} in $K[[u]]^d$ with constant term $x$ exists. If it is known modulo $u^j$, the error at order $j$ is corrected by adding $u^j$ times a vector found by the invertible Jacobian of the $F_i$ at $x$. The added deformation term carries an extra factor $u$ and does not affect that correction. Iteration gives the formal solution.

Work temporarily in an algebraic closure $\mathcal L$ of $K((u))$. Simultaneously triangularize all the $M_j$ there. Commutativity gives a common eigenvector by restricting successively to eigenspaces, and induction on the quotient gives a triangular basis. Each diagonal tuple $z_\nu=(z_{\nu1},\ldots,z_{\nu d})$ satisfies \eqref{eq:deformation}, by the identities of the multiplication operators. Conversely, evaluation on any lifted solution gives a nonzero simultaneous row eigenvector. In an upper triangular basis its first nonzero coordinate shows that the entire eigenvalue tuple occurs at one diagonal position. Thus every desired solution at zero deformation occurs as a limit of one of the $H$ tuples.

\smallskip
\noindent\emph{Taking residues.}
We give the ring argument for this limit to avoid any separability hypothesis on the deformed solutions. Choose a valuation ring $\mathcal O$ of $\mathcal L$ dominating $K[[u]]$. Here domination means containment with contraction of the maximal ideal equal to $(u)$. For existence take a maximal local subring with this property, ordered by domination, using unions on chains. If $z,z^{-1}$ both lie outside this ring, with maximal ideal $\mathfrak m$, maximality forces
\[
          \mathfrak m\mathcal O[z]=\mathcal O[z],\qquad
          \mathfrak m\mathcal O[z^{-1}]=\mathcal O[z^{-1}].
\]
Indeed a proper extended ideal would lie in a maximal ideal at which localization gives a larger dominating ring. The second equality writes $1$ as a polynomial in $z^{-1}$ with coefficients in $\mathfrak m$. Clearing the negative powers and dividing by a unit gives a monic equation for $z$ over $\mathcal O$. Thus $\mathcal O[z]$ is finite as a module. The first equality is impossible since a finite list of module generators would equal its product by a matrix over $\mathfrak m$, while the identity minus that matrix has unit determinant. Hence either $z$ or its inverse lies in the ring for every nonzero $z$. This is the valuation property. Its restriction to $K((u))$ is $K[[u]]$ because $u$ lies in the maximal ideal and every unit of $K[[u]]$ remains a unit.

For each tuple divide $(1,z_\nu)$ by a nonzero coordinate $c_\nu$ such that all coordinates of the quotient lie in $\mathcal O$. Such a coordinate exists by the valuation property, by pairwise comparison. Reduction modulo $\mathfrak m$ gives a nonzero vector $\gamma_\nu=(\gamma_{\nu0},\ldots,\gamma_{\nu d})$ over the residue field. A tuple is finite in this calculation if $\gamma_{\nu0}\ne0$ and then its affine residue is $x_\nu=(\gamma_{\nu i}/\gamma_{\nu0})_{i=1}^d$. In particular every lifted solution above has its original constant term as affine residue.

Introduce symbolic coefficients $b_i$. The determinant
\[
       \Delta(T,b)=\det\left(T I+\sum_i b_iM_i\right)
                  =\prod_{\nu=1}^H (T+b\cdot z_\nu)
\]
is a polynomial in $T,b,u^{-1}$. Let $h$ be its lowest exponent of $u$. The coefficient of $u^h$, viewed over the residue field, is a nonzero scalar multiple of
\begin{equation}\label{eq:residuereading}
                \prod_{\nu=1}^H
                   \left(\gamma_{\nu0}T+\sum_i b_i\gamma_{\nu i}\right).
\end{equation}
Indeed dividing by $\prod c_\nu$ gives a polynomial over $\mathcal O$ with this nonzero reduction. Dividing by $u^h$ also gives a polynomial over $\mathcal O$ with nonzero reduction by definition of $h$. The two scalar factors differ by a unit, since in either comparison a nonunit ratio in the ring would kill one reduction. This proves the formula without computing any of the diagonal tuples.

\smallskip
\noindent\emph{Reading coordinates with three indeterminates.}
We avoid expanding $\Delta$ in $d$ symbolic coefficients. Choose more than $d(H^2+H)$ distinct values of $a$ in the ground field or an extension and try
\[
                          b=(1,a,\ldots,a^{d-1}).
\]
The preceding residue argument may be conducted over this extension from the start. Some choice separates all distinct finite affine residues by dot product and has nonzero dot product with the last $d$ entries of each infinite vector. For each pair or infinite point there is a nonzero polynomial of degree at most $d-1$ to avoid, even if its coefficients are in a larger residue field. This proves the claim by the univariate root bound.

For each $j$ form the determinant
\begin{equation}\label{eq:threedet}
                 \det\left(TI+\sum_i b_iM_i+z M_j\right).
\end{equation}
Let $H_j(T,z)$ denote its coefficient at the lowest power of $u$. For a separating choice of $b$, \eqref{eq:residuereading} at $z=0$ is nonzero as a polynomial in $T$, so every lowest exponent here is $h$. All $H_j(T,0)$ coincide. Their roots are $T_0=-b\cdot x_\nu$ for the finite residues, with multiplicity $\ell$ equal to the number of occurrences of that affine point. Every desired point has such a root in the trial field.

List the field roots and multiplicities by Lemma~\ref{lem:roots}. For an individual root, the homogeneous part of least total degree in $H_j(T_0+w,z)$ is a nonzero multiple of
\[
                               (w+x_{\nu j}z)^\ell .
\]
Indeed all the other factors of \eqref{eq:residuereading} after the same substitution have nonzero constant term. If $p$ is the characteristic and $e=p^{v_p(\ell)}$, the displayed power equals $(w^e+x_{\nu j}^e z^e)^{\ell/e}$. Hence
\[
       x_{\nu j}^{\,e}=
         \frac{[w^{\ell-e}z^e]H_j(T_0+w,z)}
              {(\ell/e)[w^\ell]H_j(T_0+w,z)} .
\]
The denominator is nonzero, including when $p$ divides $\ell$. Invert the indicated Frobenius power in the trial field. For the desired points every coordinate obtained this way belongs to $K$.

\smallskip
\noindent\emph{Verification and cost.}
Use every trial, skipping undefined operations or inconsistent specializations. Check membership in $K$, all original equations, the required nonvanishings and the Jacobian column rank. Remove duplicates. The separating choice ensures that every desired root of this square subsystem appears, and at least one subsystem covers each desired root of the original system.

The determinants in \eqref{eq:threedet} involve only $T,z,u^{-1}$ and have degrees at most $H,H,H(dD+1)$ respectively. Grid evaluation and interpolation therefore cost polynomial time in $H,n$ in field operations. Any additional elements needed for interpolation can be obtained in another extension and coefficients returned to the trial field. Trial counts, sizes of all polynomials and costs of constructing the required small extensions are bounded by $n^{O(d+1)}$ times a polynomial in the bit length of $K$. Lemma~\ref{lem:roots} gives the stated randomness convention. This proves the theorem.
\end{proof}

We will apply Theorem~\ref{thm:eliminate} also when compression was over an extension. The genuine normalized comparison has its parameters in the original field, and the entire calculation can require that membership in its final verification. On any chart the defining equations are polynomial after denominators are cleared. At a zero with denominators nonzero, clearing them only multiplies the rows of the Jacobian by nonzero factors. This follows by differentiating the product of each denominator and its residual equation.

\section{From a corresponding pair to a comparison}\label{sec:matched}

We prove the first part of Theorem~\ref{thm:overviewcomparison}. Give the algorithm two pencils $M,M'$ and marks $[x],[x']$ related by some comparison. Choose representatives in $X$ and its target copy. There are two scalar freedoms in \eqref{eq:comparison}, namely
\begin{equation}\label{eq:scalings}
                (f,P,Q)\longmapsto (a f,a b P,b Q),
                             \qquad a,b\in F^\times .
\end{equation}
Thus we may require $f x=x'$ and later normalize a nonzero entry of $Q$ independently. We may test the two labels and discard any branch with invalid input data. The algorithm will use only linear algebra and the field algorithms of Section~\ref{sec:elimination}.

\subsection{Recovering the action on eight directions}

The conjugation equations \eqref{eq:Gchange} contain one unknown scalar $\xi$ in addition to the unknown change of basis $Y_0$. We first explain why it can be listed in time polynomial in $n,\log q$, including when the traces of both generators vanish.

\begin{lemma}\label{lem:traceword}
For a generating pair $G,G_2$ with $r\ge2$ a positive-length word of weight at most $2r^2$ having nonzero trace can be constructed in polynomial time.
\end{lemma}
\begin{proof}
The span of all positive-length words is a two-sided ideal of the unital algebra generated by $G,G_2$. It is nonzero because the pair generates and $r\ge2$. Every nonzero ideal in the full matrix algebra is the whole algebra, as multiplying a matrix with a nonzero entry by matrix units on both sides yields all matrix units up to scale. Construct a basis by the word procedure of Section~\ref{sec:record}, this time beginning with the two generators and retaining independent choices from the start. Right multiplication expands the span until it contains all positive words. A retained word of length $h$ has retained ancestors of each length $1,\ldots,h-1$. Thus $h\le r^2$. The trace is nonzero on the algebra, since it is one on the first diagonal unit. At least one basis word works.
\end{proof}

Let $u$ be such a word, of weight $d$. A true comparison yields
\[
               \tr u(G',G'_2)=\xi^d\tr u(G,G_2).
\]
The right coefficient is nonzero. List all nonzero roots in $F$ of this equation by Lemma~\ref{lem:roots}. For each one solve the two linear equations in $Y_*$,
\[
                G'Y_*=\xi Y_*G,\qquad
                G'_2Y_*=\xi^2Y_*G_2.
\]
If a correct identification $Y_0$ exists, every solution is a scalar multiple of it since $Y_0^{-1}Y_*$ commutes with the generated full algebra. The commutant is scalar by commuting with matrix units. Keep only one-dimensional solution spaces with an invertible representative $Y_*$.

Define vectors of $W'$ by
\[
                       D_i'=\sum_j(Y_*^{-1})_{ij} E'_j.
\]
For a correct trial let $Y_*=\beta Y_0$. Equation \eqref{eq:Echange} then gives $D_i'=(e/\beta) A E_i$ with the same multiplier for all $i$. This common scale is the reason that the number of additional unknowns will stay bounded. Take the first eight $E_i$ and the corresponding $D_i'$ and lift them to $v_i$ and $v_i'$ respectively. They are independent on each side even modulo the marked vector by the marking test. For some $t\ne0$ and $b_1,\ldots,b_8\in F$ a true comparison satisfies
\begin{equation}\label{eq:nine}
                f v_i =t v_i'+b_i x',\qquad 1\le i\le8.
\end{equation}
Indeed reduction modulo the marked vectors gives equality with $t=\beta/e$. There is no need to identify the action on the entire tangent space.

\subsection{The local equations}

Use the nine variables of \eqref{eq:nine} as parameters, and the right sides as the vectors $y_i$ in \eqref{eq:linearcomparison}. On the event of Proposition~\ref{prop:allframes}, the true parameter gives a solution line for $(P,Q)$. Try all entries of $Q$ as normalizations to one and use Lemma~\ref{lem:compression} on the remaining $2n^2-1$ columns. At least one entry and one resulting chart recover the normalized true solution, since $Q$ is invertible. We assume the target flattening injective, as it must be for a comparison when the source flattening is injective. On a chart write $f$ by \eqref{eq:recoverf}.

After clearing denominators, use the following equations and tests.
\begin{enumerate}[label=(\roman*)]
\item Require all of \eqref{eq:linearcomparison}, and \eqref{eq:comparison} on a full label basis.
\item Require $f x=x'$, \eqref{eq:nine}, and the chosen entry of $Q$ equal to one.
\item Require $t\ne0$, the nonvanishing of each denominator used in the chart, and invertibility of $P,Q,f$.
\end{enumerate}
There are polynomially many conditions, of polynomial degrees by the determinant estimates in Section~\ref{sec:elimination}. In particular, solving the compressed equations does not weaken the final comparison test.

\begin{proposition}\label{prop:nine}
On the event of Proposition~\ref{prop:allframes}, at every genuine point of these chart equations the Jacobian of the equations has column rank nine.
\end{proposition}
\begin{proof}
A tangent in the kernel of the Jacobian induces differentials $\dot f,\dot P,\dot Q$ by the rational formulas, since every denominator is invertible there. The full comparison equations imply \eqref{eq:tangent} with \eqref{eq:lie}. The infinitesimal condition gives
\[
              \dot f=a f,\qquad \dot P=(a+c)P,\qquad
              \dot Q=c Q.
\]
This holds also in the chart extension field. Differentiating $f x=x'$ gives $a x'=0$, hence $a=0$. Normalization of the entry of $Q$ gives $c=0$. Consequently $\dot f=0$ and \eqref{eq:nine} gives
\[
                      \dot t\,v_i'+\dot b_i\,x'=0.
\]
Each $v_i'$ is nonzero modulo $x'$. Thus all nine parameter differentials vanish, as required.
\end{proof}

\begin{theorem}\label{thm:matched}
There is an invariant set of sources of probability at least $1-q^{-\Omega(n)}$ such that for every presentation of each source, every target and every supplied pair of corresponding marks a comparison carrying one to the other can be obtained in polynomial expected bit time. There is a polynomial worst-case time procedure with success probability at least $2/3$ on these inputs. Both procedures verify all outputs.
\end{theorem}
\begin{proof}
Take the event of Proposition~\ref{prop:allframes}. The trace-word list, the entry positions and the compressions are polynomial in number. Some branch reaches a chart containing a true normalized point with the nine parameters in $F$. Proposition~\ref{prop:nine} permits application of Theorem~\ref{thm:eliminate} on that chart. The theorem gives a polynomial expected bound on each branch, including branches having no desired roots. Require coordinates in $F$ and check every proposed comparison directly, with the marked constraint. This succeeds on the stated promise. Capping the total time at three times a polynomial upper bound for its expectation and allowing a failure output gives the last assertion by Markov's inequality.
\end{proof}

The statement is simultaneous in the choice of marked pair. One need not know the distribution from which the pair was selected. Conversely the proof receives the two labels explicitly. The incidence law cannot by itself supply them on two specified pencils. A fresh incidence typically changes the whole source, whereas a reconstruction requires the correct labels on the given objects.

\section{Unmarked comparison with a mean cost bound}\label{sec:unmarked}

We retain the same ordered factors and remove the marked data from the input. We try a larger parameter space and use a separate calculation to pay for the pencils on which those parameters might be inadequate.

\subsection{Determinant data and scalar ambiguity}

The direct tensor space in our convention is $X^*\otimes Y\otimes Z^*$. Thus for a comparison in \eqref{eq:comparison} the direct determinants are
\begin{equation}\label{eq:dets}
           (u,v,z)=(\det f^{-1},\det P,\det Q^{-1}).
\end{equation}
Under \eqref{eq:scalings} they change by a factor in the subgroup
\[
            \mathcal Z_n=
       \{(a^{-n},(ab)^n,b^{-n}):a,b\in F^\times\}.
\]
A list of cosets of this group will be one possible representation of the exact answer. We also allow a coset of the subgroup generated by $\mathcal Z_n$ and all $(c,1,1)$, which describes free variation in the first coordinate. Cosets in the list may coincide.

\begin{lemma}\label{lem:detcoset}
Let $g=\gcd(n,q-1)$ and $e=(q-1)/g$. A triple modulo $\mathcal Z_n$ is specified completely by
\begin{equation}\label{eq:dettest}
                          (uvz,u^e,z^e).
\end{equation}
In particular the triple permits a scalar adjustment to three determinant-one factors precisely when \eqref{eq:dettest} is $(1,1,1)$.
\end{lemma}
\begin{proof}
In $F^\times$ the $n$th powers are exactly the kernel of the $e$th power map, by cyclicity. For completeness the exponent of a finite subgroup of a field's multiplicative group is realized by a single element, by combining commuting elements of the largest prime-power orders. Since all elements are roots of the power equation for that exponent, the root bound makes its exponent at least the group size. This proves cyclicity and the claimed description of powers. Now \eqref{eq:dettest} is a homomorphism. In its kernel we may write $u=a^{-n}$ and $z=b^{-n}$, and the product equation forces $v=(ab)^n$. The converse follows by substitution.
\end{proof}

The comparison algorithm reports the union of all attainable cosets. In the free-first-coordinate case a representative $(u,v,z)$ permits special-linear comparison exactly when $v,z$ are both $n$th powers. Indeed one may then take $u=(vz)^{-1}$ before applying Lemma~\ref{lem:detcoset}. These statements concern the equivalence test and the description of the determinant set. They do not require an enumeration of every element of a large coset.

\subsection{Finding a scalar frame in any presentation}

Let $n\ge32$ and fix $b=24$. Use the following fast branch when three conditions hold.
\begin{enumerate}[label=(\arabic*)]
\item The label flattening of $M$ is injective.
\item The infinitesimal stabilizer of $M$ is scalar.
\item There exists a scalar frame of $b$ labels.
\end{enumerate}
Each condition is invariant under the three changes of basis. For the last one a comparison transports frames by $f$ and conjugates their two endomorphism factors by $P,Q$. For the first two tests use linear systems. For the third, a search in arbitrary coordinates has to preserve the dependence on $\log q$.

\begin{lemma}\label{lem:gridframe}
If a scalar frame of $b$ labels exists, one can find such a frame in $n^{O(n)}\mathrm{poly}(\log q)$ bit time. Existence is decidable within the same bound.
\end{lemma}
\begin{proof}
Use $bn$ independent variables for the source vectors. Being a frame requires some nonzero minor of size $b$ of the matrix of columns. The homogeneous equations for $\mathcal E$ in $2n^2$ coordinates always have the identity pair as a solution. Thus being scalar is equivalent to some nonzero minor of size $2n^2-1$ of their coefficient matrix. If there is a scalar frame, some product of two such minors is a nonzero polynomial of degree at most $D_0=2n^2+b$. We need not determine which product. If $q\le D_0$ enumerate all vectors in these coordinates. Otherwise take any $D_0+1$ distinct elements of $F$ in each coordinate. A nonzero polynomial of degree at most $D_0$ cannot vanish on the entire grid, by viewing it as a univariate polynomial at fixed values of the other coordinates and using induction on their number. Test the two ranks at each trial. There are at most $(D_0+1)^{bn}$ trials.
\end{proof}

If the three conditions hold and the target flattening is deficient, report an empty set. Otherwise fix a successful frame $v_1,\ldots,v_b$. Use the $b$ unknown target images $y_i=f v_i$ as coordinate variables. Try each coordinate of $y_1$ as a normalization to one. This leaves $d=bn-1$ parameters. The first scalar in \eqref{eq:scalings} ensures that any genuine comparison has such a normalization.

By Lemma~\ref{lem:linearity} the kernel in \eqref{eq:linearcomparison} is one-dimensional at every true image tuple. As in Section~\ref{sec:matched} normalize an entry of $Q$ to one, try every possible position and use the polynomial list of compressed systems of Lemma~\ref{lem:compression}. Compute $P,Q$ by their rational formulas and $f$ by \eqref{eq:recoverf}. Require the original linear system, the full comparison equations, both normalizations and every identity $f v_i=y_i$, together with the denominator and invertibility conditions.

\begin{proposition}\label{prop:fast}
This procedure, followed by Theorem~\ref{thm:eliminate} on the chart equations, finds a representative of every attainable determinant coset modulo $\mathcal Z_n$. The cost on this branch is at most $n^{O(n)}\mathrm{poly}(\log q)$ in expectation, uniformly in the target and presentation.
\end{proposition}
\begin{proof}
A Jacobian kernel tangent in the parameters induces a tangent in the full comparison equations, which has the scalar form given in the proof of Proposition~\ref{prop:nine}. Since $\dot y_1=\dot f v_1=a y_1$ and one entry of $y_1$ is fixed to one, $a=0$. The normalized entry of $Q$ forces the other scalar to vanish. Every $\dot y_i=\dot f v_i$ is then zero, giving column rank $d$. At least one chart covers each normalized genuine comparison. All conditions have polynomial degrees, all system sizes are polynomial in $n$, and the number of parameters is linear in $n$. Theorem~\ref{thm:eliminate} supplies the estimate, including the cost of unsuccessful trials. Each accepted point is verified in $F$. Normalizing changes the determinant triple by an element of $\mathcal Z_n$, and every such change is realized by \eqref{eq:scalings}. This proves exactness of the list.
\end{proof}

\subsection{The remaining pencils}

The exceptional branch must be valid even when the pencils have very large automorphism groups. For a pencil $M$ let
\[
    R(M)=\min_{v_1,\ldots,v_6\ \mathrm{independent}}
                   |\mathcal E(M(v_1),\ldots,M(v_6))|.
\]
The minimum is over source frames and is independent of presentation. Calculate it by enumeration of all such frames using the linear dimensions, and retain one minimizing frame. For this frame enumerate all independent target six-tuples. At each target tuple solve \eqref{eq:linearcomparison} for $P,Q$. Skip the tuple if the solution space cardinality is different from $R(M)$. Lemma~\ref{lem:linearity} shows that this cannot remove any invertible solution. For each remaining tuple list the $R(M)$ solutions and retain invertible pairs.

For each retained pair test the equality of subspaces
\begin{equation}\label{eq:subspaces}
                       P M(X) Q^{-1}=M'(X).
\end{equation}
Define the label kernels $H=\ker M$ and $H'=\ker M'$. If the subspaces agree, the prescribed relation $M'(fv)=P M(v)Q^{-1}$ specifies an isomorphism
\[
                           X/H\longrightarrow X/H'.
\]
It has invertible lifts to the full label spaces by choosing complements and taking any isomorphism $H\to H'$. If $H=0$ the lift is unique. If $H\ne0$, scaling the image of one kernel basis vector by any element of $F^\times$ realizes every nonzero determinant for a lift. Return the coset of \eqref{eq:dets} in the first case and the coset allowing the free first determinant in the second.

\begin{lemma}\label{lem:slow}
The exceptional procedure gives the full determinant set for every input, at cost at most
\[
                         q^{6n}R(M)\,\mathrm{poly}(n,\log q).
\]
\end{lemma}
\begin{proof}
Every comparison sends the chosen frame to some enumerated tuple and supplies an invertible pair in its linear solution space. It then passes \eqref{eq:subspaces}. Conversely, each reported pair has precisely the lifts just described, each yielding a comparison. The lift need not preserve the trial target tuple, since the trial was only used to obtain candidates for $P,Q$. The final equations involve no marked constraint. All changes generating the reported cosets are available as scalar changes of comparison and, when allowed, changes on the kernel.

The two enumerations are successive. Only one source frame is retained before beginning the target enumeration. Each enumeration has at most $q^{6n}$ terms, and only on the second does one list $R(M)$ linear solutions per retained term. Computing ranks, testing invertibility and subspace equality, and writing each output description cost polynomially many bit operations per solution. This proves the bound, allowing repeated cosets.
\end{proof}

\subsection{Averaging after the maximum}

\begin{theorem}\label{thm:mean}
For $n\ge32$ the combined algorithm returns exactly the set of direct determinant triples in the coset representation above and decides both general and special-linear comparison. Its cost satisfies \eqref{eq:meanbound}. It is deterministic in characteristic two and Las Vegas otherwise.
\end{theorem}
\begin{proof}
Let $\mathcal B$ be the event that at least one fast-branch hypothesis fails. The probability that no scalar $24$-frame exists is bounded by the failure probability for the first $24$ coordinate vectors of a uniform source. On failure $R_{24}-q\ge1$, so \eqref{eq:pairmean} bounds this probability by
\[
                 q^{2-24n^2}+\sum_{j=1}^n q^{2-20nj}
                                      \le O(q^{2-20n}).
\]
The injectivity and infinitesimal failure probabilities are bounded in Proposition~\ref{prop:scalarbounds}. Since $n^2-6n\ge26n$ for $n\ge32$, the union bound yields
\begin{equation}\label{eq:badprob}
                        \Pr(\mathcal B)\le O(q^{3-20n}).
\end{equation}
These estimates concern properties invariant under all presentations. The coordinate frame was used only in bounding the measure of the failure of existence.

Take the first six and the next six coordinate vectors and let $R',R''$ be the endomorphism space cardinalities on these two lists for a uniform source. They depend on disjoint independent slices, and both expectations are $O(q)$ by \eqref{eq:pairmean}. Pointwise $R(M)\le\min(R',R'')$, so
\[
                         \E R(M)^2\le\E (R'R'')=O(q^2).
\]
By Cauchy--Schwarz, \eqref{eq:badprob} and Lemma~\ref{lem:slow}, the exceptional branch contributes at most
\[
 \begin{aligned}
    q^{6n}\,\E[\mathbf1_{\mathcal B}R(M)]\,\mathrm{poly}(n,\log q)
       &\le q^{6n}\big(\Pr(\mathcal B)\E R(M)^2\big)^{1/2}
                       \mathrm{poly}(n,\log q)\\
       &\le O(q^{-4n+5/2})\,\mathrm{poly}(n,\log q).
 \end{aligned}
\]
The bound was pointwise in the target and depends on the source only through invariant quantities. It therefore also covers the maximum in \eqref{eq:meanbound}. The preliminary tests and the work on the fast branch have the required bound for every target by Lemma~\ref{lem:gridframe} and Proposition~\ref{prop:fast}. Lemma~\ref{lem:detcoset} and the free-coordinate test give the two decisions from the exact list. The only possible randomization in the procedure is in the univariate root step. This finishes the proof of Theorem~\ref{thm:overviewcomparison}.
\end{proof}

The mean bound exploits two choices of frame length. The larger frame makes the source exceptional probability small enough for the average. The shorter frame controls the cost on the exceptions through a second moment of a minimum. They serve different purposes, and using the same length in both estimates would lose the displayed saving in $q$.

\section{Open problems}\label{sec:open}

We separate questions about the geometry of a single pencil, questions about conditional prediction and questions about computing a relative invariant by a different route. The individual formulations are unresolved here. They are alternative targets, and we specify the implications between them that follow from the proved results. We do not assume that the tasks are equivalent. In particular an existence probability, an algorithm with a promise and an unconditional mean running time give different guarantees.

\subsection{Locating and matching projective labels}

Use the format \eqref{eq:scales} and $B=n+\lceil\log_2 q\rceil$. In this subsection efficiency means a single randomized polynomial bit time algorithm in $B$ without an oracle unless stated otherwise. Almost every orbit means a set of orbits of total uniform pencil mass $1-o(1)$ as $n$ grows, uniformly in the indicated fields. Within an orbit take a uniform presentation by independent uniform basis changes. A lower bound $B^{-C}$ has one constant $C>0$ independent of the orbit. These conventions let us discuss what is known before supplying the comparison with any labels.

\begin{problem}[Finding a transverse point]\label{prob:rawpoint}
On almost every orbit, can an efficient rule given a presentation produce a projective label of exact corank $r$ with probability at least $B^{-C}$ over presentation and coins? Can it also require transversality? The input supplies no vector of high corank. In particular, can either target be met over fixed fields?
\end{problem}

The expected count of raw labels is $\Theta(q^{n-1-r^2})$. Drawing a label independently has unconditional probability $\pi_r=\Theta(q^{-r^2})$ of giving this rank. Transversality is very common at a prescribed point after conditioning on that rank. A rule that inspects the pencil before choosing a point can have a different conditional probability.

\begin{problem}[Obtaining the two simple kernels]\label{prob:double}
Under the same quantifiers, can a rule find a transverse point at which \eqref{eq:partial} has nullity one and the two frames in \eqref{eq:kernels} together have rank $2r$? Can one additionally require generation, obtaining a mark in the sense of Definition~\ref{def:mark}? Can one produce a mark having a unique record in its pencil with this probability, even without certifying uniqueness?
\end{problem}

The last requirement follows from an approximately uniform conditional sampler of the marks of a prescribed pencil, by Theorem~\ref{thm:markcount}. Finding some mark gives no immediate uniformity. Even two independent uniform draws from corresponding marked sets of size $N$ agree under a fixed identification with probability only $1/N$. A shared random constraint offers a more precise objective.

\begin{problem}[Locating an intrinsic singleton]\label{prob:intrinsic}
Let $\mathcal H$ be the supplied affine hash of Theorem~\ref{thm:overviewlaw}. Use all passing records before imposing any chart, and let $D^0$ count them. Can an efficient algorithm on the presented pencil and $\mathcal H$ output a passing label with conditional probability at least $B^{-C}$ given $D^0=1$, on almost every orbit? The conditioning is for evaluating success. The procedure must run within the same bound on all inputs. What if one permits ordinary tensor isomorphism decision queries of polynomial total bit length?
\end{problem}

The distinction between the intrinsic and chart versions allows a useful elementary implication. For an intrinsic singleton the identity of the surviving projective point is fixed by the hash on the abstract pencil. Randomizing the presentation cannot change this event.

\begin{proposition}\label{prop:pairfromone}
A positive answer to Problem~\ref{prob:intrinsic} would give a randomized polynomial time comparison search, with the same choice of query access, on every presentation of almost every source orbit against every isomorphic target. The success probability can be made at least $2/3$, and incorrect comparisons need never be returned.
\end{proposition}
\begin{proof}
For a fixed good orbit and hash with $D^0=1$ let $s(\mathcal H)$ be the success probability of the rule on a uniform presentation. Apply the rule independently on uniform re-presentations of the two inputs with this same hash. Given $\mathcal H$ and the singleton event the two successes have probability $s(\mathcal H)^2$. The two labels necessarily correspond, since any comparison identifies the passing sets. Undo the presentation changes. Jensen's inequality gives
\[
 \Pr[\text{corresponding pair obtained}]
    \ge \Pr[D^0=1]\,
          \big(\E[s(\mathcal H)\mid D^0=1]\big)^2 .
\]
The first factor is bounded below on the typical orbits by Theorem~\ref{thm:overviewlaw}. The second is at least $B^{-2C}$. Intersect with the good orbits of Theorem~\ref{thm:matched}, apply that theorem with fresh coins and repeat independently polynomially many times. Verification ensures the asserted one-sided guarantee. This argument neither counts failed trials by querying their singleton status nor gives an always-correct negative decision with the same running time.
\end{proof}

\subsection{Eliminating the supplied correspondence}

\begin{problem}[Short lists for a common frame]\label{prob:framelist}
For every presentation of almost every source orbit and every isomorphic target, can one give a polynomial list of pairs of eight-frames $(v_i),(y_i)$ with probability at least $B^{-C}$ of including a scalar source frame and its actual images under one comparison? What if only the eight image lines are requested, or a single pair of corresponding marks? Which versions admit a polynomial bound using ordinary isomorphism decision queries?
\end{problem}

The eight-line version already suffices for obtaining a comparison on the typical sources. To see this, choose representatives $z_i$ and use $y_i=t_i z_i$ with $t_1=1$, $t_i\ne0$. The normalization uses the first scalar of \eqref{eq:scalings}. On a scalar source frame, solve in $P,Q$ as for Proposition~\ref{prop:fast} and impose all comparison equations and $fv_i=t_i z_i$. The seven free scalars replace the $24n-1$ parameters. The tangent at a genuine solution has $\dot f=a f$ and the fixed first vector forces $a=0$. Thus $\dot t_i=0$ for each of the other seven vectors. The normalized entry of $Q$ removes the remaining scalar. Theorem~\ref{thm:eliminate} now gives the polynomial bound, with full verification. The reduction applies only when the proposed pairs refer to the same comparison.

\begin{problem}[A small parameter space without marks]
On almost every source orbit, uniformly in presentations and isomorphic targets, can an efficient rule give polynomially many systems of the form used in Proposition~\ref{prop:fast}, with the $y_i$ polynomial functions of a bounded number of parameters of degrees $\mathrm{poly}(B)$, covering a true image tuple with probability at least $B^{-C}$? Require that the full comparison equations on some covering chart have injective Jacobian in those parameters. Can one meet this requirement without first identifying eight corresponding lines?
\end{problem}

\begin{problem}[Determinant classes using decisions]\label{prob:classes}
Given decision access to ordinary three-tensor isomorphism, can one recover the set of classes \eqref{eq:dettest} in polynomial bit time with probability at least $2/3$ on every presentation of almost every source orbit against \emph{every} target? A permitted output is an empty set or one coset described by a representative and a list of subgroup generators. Can one decide just membership of $(1,1,1)$ in the same model? Can either task be accomplished with an always-correct polynomial mean bound in the order of quantifiers of \eqref{eq:meanbound}?
\end{problem}

The coset formulation is exact. If one comparison exists, composition with source automorphisms gives the whole set of comparisons, since composing any other comparison with the inverse of the first gives a source automorphism. Determinants and the map \eqref{eq:dettest} multiply under composition. Thus the set of classes is a translate of a subgroup of a group of order at most $(q-1)^3$. Any such subgroup has a generating set of size at most $3\log_2 q$, by successively adjoining elements outside the subgroup generated so far, at least doubling its order each time. This size estimate gives no method for finding generators.

\begin{problem}[The tails in a polynomial mean bound]\label{prob:meantail}
Can one replace $n^{O(n)}$ in \eqref{eq:meanbound} by a polynomial in $n$ without an oracle? A separate sufficient target is an always-correct, polynomial expected time procedure on each input pair which can instead report abstention within the same cost, with probability of abstention at most $q^{-13n}$ averaged over uniform sources after maximizing over presentations and targets. Can this be achieved even when only ordinary comparison is requested?
\end{problem}

For this sufficient target, use Lemma~\ref{lem:slow} on abstention. If $a(M)$ is the supremum abstention probability, then $0\le a\le1$, and the exceptional contribution apart from polynomial factors is at most
\[
     q^{6n}\E [a(M)R(M)]
         \le q^{6n}\sqrt{\E a(M)\,\E R(M)^2}
         =O(q^{1-n/2}).
\]
An unflagged error of the same small probability could still invalidate an always-correct procedure. These different average guarantees are one reason to separate existence of informative labels from the algorithmic cost of recovering them.

\subsection{From an incidence to a prediction on the given pencil}
\label{la:open}

Here are intermediate questions about the probability space of
Sections~\ref{la:drawing}--\ref{la:conditional}.
Use $B=n+\lceil\log_2 q\rceil$ and the hash length of
Theorem~\ref{la:array}. The input consists of the full pencil and
the full supplied hash. There is no promise of uniqueness or
additional flag. In these questions an efficient rule has
randomized polynomial bit cost in $B$. It may use ordinary tensor
isomorphism decision queries, with all query lengths charged.
It receives no labels, kernel vectors or orbit information. Each
rule is to work uniformly in the field and the format. A positive
result without any decision queries would be stronger.

\begin{problem}[Conditional sampling on a prescribed input]
\label{la:opensample}
In the uniform active incidence experiment, given just the resulting
$(M,\mathcal H)$, can an efficient procedure draw a label with average
total variation error $o(1)$ from the conditional law, separately
on each orbit in a set of uniform cube mass $1-o(1)$?
Can it at least output a verified active label with inverse-polynomial
probability under the ordinary presentation and hash law on each
of these orbits?
\end{problem}

The conditional law in the first question is uniform over the $D_b$
active labels. Failure to output a label can be treated as a separate
atom. Under the active incidence law, $D_b=1$ with probability
bounded below on typical orbits by Theorem~\ref{la:singleton}.
Conditional on this event, the ordinary and incidence laws agree.
Thus the stronger sampling guarantee would already work on most
ordinary inputs conditional on $D_b=1$ on those orbits. Theorem
\ref{la:incidence} gives a way to generate the underlying pencil
together with a label. Theorem~\ref{la:singleton} describes which
other points accompany a distinguished one. Neither result gives
the conditional draw in Problem~\ref{la:opensample}.

There is an observable version of the second question. Suppose a
procedure outputs only verified active marks or reports failure.
Let $u(\mathcal O)$ be its probability of output on a random
presentation and ordinary hash on the orbit $\mathcal O$.
Is there such a procedure and a polynomial repetition count $l$
for which
\begin{equation}\label{la:allfail}
                \E_{\mathcal O\ \mathrm{drawn}}
                    (1-u(\mathcal O))^l=o(1)?
\end{equation}
Here draw the orbit by uniform cube mass. The left side is the
chance that all trials fail on independent changes of basis,
ordinary hashes and tapes of the same uniform pencil. It uses no
information about missing labels. A lower bound $u\ge B^{-a}$
on almost every orbit implies~\eqref{la:allfail} with
$l=\lceil B^{a+1}\rceil$. Conversely one may take $l\ge2$, and
if $u\le 1/l$ then $(1-u)^l\ge(1-1/l)^l\ge1/4$. The last inequality
follows from monotonicity in $l$ of $(1-1/l)^l$, by differentiating
its logarithm for $l\ge2$. Hence~\eqref{la:allfail} is equivalent
to the inverse-polynomial guarantee for this question.

\begin{problem}[One bit at an intrinsic singleton]\label{la:openmask}
Use the passing marks before the chart test. Fix a polynomial-length
injective binary code of the projective labels, using the representative
with first nonzero coordinate one. Conditional on exactly one mark
passing the supplied hash, let $z$ be its code. Given also an
independent uniform binary vector $u$ of the same length, can an
efficient rule predict $(-1)^{u\cdot z}$ with probability at least
$1/2+B^{-a}$ for some fixed $a>0$, on each orbit in a set of uniform
cube mass $1-o(1)$? The average within each orbit is over the
presentation, hash, mask and rule coins with the indicated
conditioning.
\end{problem}

The next problem dispenses with the external mask. Return to
\emph{all} active chart marks including those on presentations with
more than one. Fix a nontrivial additive character $\psi$ of $\F$,
for instance the character obtained by reading the first coordinate
in a fixed prime-field basis and applying the standard additive
character of that prime field. Put
\[
      \phi(v)=\mathrm{Re}\,\psi(v),\qquad
      V(M,\mathcal H)=\sum_{x\ \mathrm{active}}\phi(a_x)
\]
with $a_x$ as in~\eqref{la:scalar}. For a union $\mathcal U$ of
orbits write
\[
 \mu(\mathcal U)=\E[\mathbf1_{\mathcal U} D_b],\qquad
 L_J(\mathcal U)=\E[\mathbf1_{\mathcal U}J(M,\mathcal H)V(M,\mathcal H)].
\]
The expectations use the unrestricted uniform cube, an independent
ordinary hash and the coins of the sign rule $J$. The ratio
$L_J(\mathcal U)/\mu(\mathcal U)$ for positive denominator is
the expectation of the sign times the character's real part on
a distinguished active incidence conditioned on membership of
the cube in $\mathcal U$, by incidence counting.

\begin{problem}[Signed response at one kernel coordinate]
\label{la:opensigned}
Is there one efficient sign rule $J\in\{-1,1\}$ and positive
$\beta,\delta\ge B^{-a}$ for a fixed $a$, with $\delta=o(1)$,
such that simultaneously for every union of orbits
\[
              \mu(\mathcal U)\ge\delta
        \quad\Longrightarrow\quad
              L_J(\mathcal U)\ge\beta\mu(\mathcal U)?
\]
Can one also obtain inverse-polynomial signed response to the
unique active scalar conditional on $D_b=1$ on almost every orbit?
\end{problem}

The two conditionings in the last paragraph and problem have
different laws by Theorem~\ref{la:singleton}. In the first question,
$\mathcal U$ is used only in the evaluation. If the claimed
inequalities hold, let $\mathcal U$ collect the typical orbits on
which the individual ratio is below $\beta/2$. Its active mass is
less than $\delta$, since otherwise summing the individual
inequalities contradicts the claimed bound. On typical orbits
$\E_{\mathcal O}D_b=\eta+o(1)$ is bounded below, so the uniform
mass of this union is $O(\delta)$. A single positive average over
all orbits would not justify this conclusion.

The scale of the optimum in the absence of a time bound can be
computed. For independent uniform $U_i$ in $\F$ and an independent
$P_\eta$ of Poisson law with mean $\eta$, put
\[
                  G(\eta)=\E\left|
                       \sum_{i=1}^{P_\eta}\phi(U_i)\right|.
\]
On each typical orbit the supremum of the signed ratio over
unrestricted sign functions is $G(\eta)/\eta+o(1)$, bounded below
by a positive constant. Indeed the pointwise sign of $V$ attains
$\E_{\mathcal O}|V|/\E_{\mathcal O}D_b$, with either choice on a tie.
The weighted bound of Theorem~\ref{la:array} at $t=0$ applies to
both expectations because $|V|\le D_b$. The one-point term alone
in $G(\eta)$ is at least $\eta e^{-\eta}/2$, since
\[
     \E|\phi(U_1)|\ge\E\phi(U_1)^2
       =\tfrac12(1+\mathrm{Re}\,\E\psi(2U_1))\ge\tfrac12 .
\]
In odd characteristic the character average vanishes by translation
and in characteristic two it equals one. In contrast, any sign
invariant under~\eqref{la:graphact} has zero signed numerator.
Averaging the translation of the right graph over $C_R$ makes
each single scalar uniform while the sign and all active labels
stay fixed. This explains why a useful statistic must retain some
presentation information.

\subsection{Intermediate correlation estimates}

One way to separate obtaining a positive mean from obtaining a
uniform guarantee is to take two independent measurements on the
same orbit. Write $\Omega$ for all pencils. Choose an orbit with
mass proportional to its ordinary mass times $\E_{\mathcal O}D_b$,
equivalently by drawing a uniform active incidence and keeping only
its orbit. On that orbit take two independent active incidences with
independent rule tapes. Write $Y_1,Y_2$ for the two products of $J$
and $\phi$ at the respective distinguished scalars. Put
$a_1=\E Y_1$ and $a_2=\E(Y_1Y_2)$.

\begin{problem}[The mean and the covariance on an orbit]
\label{la:openmoment}
Can one find an efficient $J$ with $a_1\ge B^{-a}$ for a fixed
$a$? Can one do so while keeping $a_2-a_1^2=o(a_1^2)$?
\end{problem}

The second estimate together with the first would suffice for
Problem~\ref{la:opensigned} concerning all incidences. Indeed the
orbitwise signed ratio is a random variable $R$ of mean $a_1$ and
second moment $a_2$ under this orbit law, by conditional independence.
Thus
\[
      L_J(\mathcal U)\ge
         a_1\mu(\mathcal U)-\mu(\Omega)\sqrt{a_2-a_1^2}
\]
by Cauchy--Schwarz. Here $\mu(\Omega)\le p\bar N=O(1)$.
One can take $\beta=a_1/2$ and
$\delta=\max(B^{-1},2\mu(\Omega)\sqrt{a_2-a_1^2}/a_1)$.
These are population identities. Reusing a single presentation
or a single hash in both measurements would change the covariance.

A different intermediate question allows a statistic with a
polynomial number of possible outputs and measures how much
information remains conditional on the exterior entries of the
chart. Take $d=(F_0,A)$ in Proposition~\ref{la:fiber} and write
$y=(z,a)$ for the free corner and scalar entries together with the
hash translation. There are $Q=q^{r^2+1}2^b$ possible $y$, uniform
conditional on $d$. A statistic $J$ may see the whole pair
$(d,y)$. For a fixed independent random tape $\omega$ define
\[
 m_j(d,\omega,\mathcal U)=
       \E_y\big[\mathbf1_{\mathcal U} V(d,y)
                        \mathbf1_{\{J(d,y,\omega)=j\}}\big].
\]

\begin{problem}[Small output alphabets on the full input]
\label{la:openkey}
Can an efficient statistic with at most $J_0=\mathrm{poly}(B)$
values satisfy
\[
       \E_{d,\omega}\sum_j |m_j(d,\omega,\mathcal U)|
                              \ge\beta\mu(\mathcal U)
\]
for all the unions of Problem~\ref{la:opensigned}, with the same
type of polynomial parameters? If so, can the signs of the
conditional contributions be used efficiently on the actual input,
without access to $\mathcal U$?
\end{problem}

There is a precise version involving different completions.
If $Z_1=\E_{d,\omega}\sum_j|m_j|$ and
$Z_2=\E_{d,\omega}\sum_j m_j^2$, then
\[
       Z_1^2/J_0\le Z_2\le 2r p q^{w-1} Z_1 .
\]
The first inequality follows from Cauchy--Schwarz applied to
the sum and then to the expectation. For the second use
$|m_j|\le\E_y D_b\le2r p q^{w-1}$ at fixed $d$ by
\eqref{la:chartidentity}. Expanding the square in $Z_2$ gives
\[
 \E_{d,\omega,y,y'}\!
       \left[
          \mathbf1_{\mathcal U}(d,y)\mathbf1_{\mathcal U}(d,y')
          V(d,y)V(d,y')\,
          \mathbf1_{\{J(d,y,\omega)=J(d,y',\omega)\}}\right],
\]
with independent completions $y,y'$ at the same $d$. The part
with $y=y'$ is at most $\E D_b^2/Q$. Given the pencil, the
probability that any prescribed pair of marks both passes the
hash is at most $p$, even for equal records. Thus
\[
       \frac{\E D_b^2}{Q}\le \frac{p\E N^2}{Q}
                =O(q^{-r^2-1})
\]
by Theorem~\ref{thm:markcount}. This is smaller than every inverse
power of $B$ uniformly in the field. The displayed inequalities
show that the first question of Problem~\ref{la:openkey} is
equivalent, allowing changes of polynomial exponents, to an
inverse-polynomial lower bound on the contribution from distinct
completions on every such union. They do not construct a statistic
with that property.

\begin{problem}[Certifying absence before the final hash rows]
\label{la:openprefix}
Take $\Lambda$ on the logarithmic scale at the end of
Section~\ref{la:conditional} and fix one fresh pattern of $k\ge2$
bits for fixed $k$. On inputs with no survivor carrying this
pattern, can an efficient procedure using only the presentation,
prefix and fresh map certify that absence with conditional
probability at least $2e^{-(1/2-2^{-k})\lambda}$ on almost every
orbit? Require that any certificate returned imply absence on
every input on which it is accepted.
\end{problem}

Indeed the empty event has ordinary probability
$e^{-2^{-k}\lambda}+o(e^{-2\lambda})$ by Corollary~\ref{la:empty}.
The requested rate would make the unconditional probability
of returning a certificate at least $e^{-\lambda/2}$ for large
$n$. Proposition~\ref{la:transfer} would then keep at least a
constant times that probability under the true singleton law.
The count estimate proves the frequency of absence. The additional
requirement is to recognize enough such absences with a valid
certificate using only the data available before the suffix.

\subsection{A different route through the determinant of a pencil}
\label{sec:openparity}

A relative invariant could supply information about a change of bases without choosing a label. Take $K=\mathbb F_q$, $q=2^s$, and $T=(T_1,\ldots,T_n)$ uniform in $\Mat_n(K)^n$. Put
\[
   H(T)=[u_1\cdots u_n]\det\left(\sum_i u_iT_i\right).
\]
Left and right multiplication scale $H$ by the corresponding determinants. It is linear in each slice and alternating in the slices. Indeed, with two equal slices their variables occur only through their sum, whose square has zero mixed coefficient. Thus a linear change of the slice list scales $H$ by its determinant as well. For the convention of multiplying all three tensor factors, the multiplier is the product of the three determinants. If $H$ is nonzero, the ratio of its values on an isomorphic pair specifies this product. It does not by itself specify all three determinants.

In this subsection efficiency means uniform randomized polynomial bit time in $n+s$, allowing polynomial total query length to ordinary general linear three-tensor isomorphism decision. An answer without queries is of particular interest. Use a prescribed nonzero binary linear functional $\ell$ on $K$. No special symmetry, sparseness, rank profile or marked slice is promised. We distinguish two ranges. In the first, $n\le s\le 2n$. In the second, $n^4\le q<4n^4$. All polynomial exponents are absolute constants.

\begin{problem}[A relative invariant on the given cube]\label{prob:mixed}
In the first range, can one predict $\ell(H(T))$ with success at least $1/2+(n+s)^{-C}$ for some constant $C>0$? Can one compute $H$ exactly on a recognizable set of inverse-polynomial probability, returning an erasure on the complement?
\end{problem}

An erasure rule as above suffices for the bit question by guessing fairly on erasure. To specify a second formulation precisely we give a construction, since a uniform matrix subspace would pose a different question.

\begin{proposition}\label{prop:parity-pencil}
There is a linear matrix space of dimension $2n+2s+1$ and matrix side $2n+3s+3$ in which the parity of the number of invertible elements is $\ell(H(T))$. Its ordered basis can be formed in polynomial time and determines $T$.
\end{proposition}

\begin{proof}
For $R$ homogeneous of degree $d$ in $d$ variables the parity of the number of inputs with nonzero value, viewed in $K$, is
\[
 \sum_{u\in K^d} R(u)^{q-1}
            =([u_1\cdots u_d]R)^{q-1}.
\]
Summing a monomial kills it unless every exponent is a positive multiple of $q-1$. The degree forces each exponent to be $q-1$. In $\prod_{j=0}^{s-1}R^{2^j}$ the first selected monomial must then have every exponent odd, hence all equal to one. Subtracting one and halving repeats the argument for the remaining factors.

Write $\ell(z)=\mathrm{Tr}_{K/\mathbb F_2}(cz)$ and choose $\beta$ of absolute trace one. Both choices follow by binary linear algebra since the trace is a nonzero linear functional (its polynomial has degree $2^{s-1}<q$) and multiplication by any nonzero scalar is bijective. Let $\alpha=\beta$ for $s>1$ and $\alpha=0$ otherwise. Write $T_{ijk}=(T_i)_{jk}$. Use rows in column coordinates $z_1,\ldots,z_n,w_1,\ldots,w_{n+3}$. For $1\le i\le n$ take
\[
 p_iw_i+\sum_{j,k} T_{ijk}y_jz_k,\qquad
 p_iw_{i+1}+y_i z_i.
\]
Append the three rows
\[
 w_{n+1}+cw_{n+2},\quad vw_{n+2}+w_{n+3},\quad
 (1+v)w_{n+3}+\alpha w_{n+2}+w_1 .
\]
At fixed $v$ the determinant is homogeneous of degree $2n$ in $(p,y)$. Its square-free coefficient is
\[
                      v^2+v+\alpha+cH(T).
\]
Indeed selecting each $p_i$ once leaves a choice between using $w_i$ and using $w_{i+1}$ in that pair. A change from successor to current repeats a column. A change from current to successor omits an interior column unavailable in the last three rows. Taking every current column gives $v(1+v)+\alpha$. Taking every successor column gives $c$ times the sum of products using each $y_j$ and each $z_k$ once. This sum is $H(T)$ by the determinant expansion in characteristic two.

Temporarily sum only over $v$ with $\mathrm{Tr}(\beta v)=0$, writing $\mathrm{Tr}$ for the absolute trace. The map $v\mapsto v^2+v$ takes this hyperplane bijectively to the trace-zero subspace, since its full kernel is $\{0,1\}$. By the parity formula above the resulting count modulo two is
\[
           (q/2\bmod 2)+1+\mathrm{Tr}(\alpha)+\ell(H(T))
           =\ell(H(T)).
\]
We can implement the hyperplane in the parity count. Put $b_0=\beta v$ and use free parameters $b_1,\ldots,b_{s-1},a_1,\ldots,a_s$. For each $1\le i<s$ adjoin two diagonal blocks
\[
    [a_i],\qquad\begin{pmatrix}b_{i-1}&a_i+b_i\\1&b_{i-1}\end{pmatrix}.
\]
Finally adjoin $[a_s]$ and $[a_s+\sum_{i=0}^{s-1}b_i]$. The number of $a$ with $a(a+d)\ne0$ is odd precisely for $d=0$. Hence summing over the $a_i$ enforces $b_i=b_{i-1}^2$ and $\sum_i b_i=0$ in parity, leaving exactly the required trace constraint.

Homogenize constant entries by a parameter $t$ and add $[t]$. Normalization to $t=1$ counts every invertible element of the affine family $q-1$ times. Reading off $t$, the $a_i$, the $b_i$ for $i\ge1$, and $v,p_i,y_i$ recovers every parameter. The coefficients of the $y_j$ in the first rows of the pairs recover all entries of $T$. Counting the parameters and rows gives the stated dimensions.
\end{proof}

\begin{problem}[Parity on the induced distribution]
For the ordered bases just constructed from uniform $T$ in the first field range, can one predict the parity of the full-rank count with inverse-polynomial advantage? Is there an efficient test that certifies one of the two parities without error on an inverse-polynomial fraction, with recognized erasures otherwise?
\end{problem}

The bit version and the parity version are equivalent by the two explicit maps of Proposition~\ref{prop:parity-pencil}. Testing for existence of a full-rank member would lose the distinction between a positive even count and an odd count.

\subsection{Open correlation problems for one varying slice}

Continue with the same computation model and field ranges. Write $T=(X,Y)$ with $Y$ the last slice and $L_X(Y)=H(X,Y)$. For a bit procedure $b$ and random tape $\omega$, set
\[
 f_X(Y)=(-1)^{b(X,Y;\omega)+\ell(L_X(Y))},\qquad
 A(U)=\E_{X,Y,\omega}\left(\E_{Z\in U}f_X(Y+Z)\right)^2
\]
for a binary subspace $U$ of the matrix space. The tape stays fixed inside the square. Bisect the row and column sets as evenly as possible. Take the four resulting rectangles in row-major order, and let $U_j$ consist of matrices supported on the first $j$ rectangles. Set $A_j=A(U_j)$. Nested conditional expectation gives
\[
           1=A_0\ge A_1\ge A_2\ge A_3\ge A_4
                  \ge (\E_{X,Y,\omega}f_X(Y))^2.
\]
Thus a positive answer to the bit part of Problem~\ref{prob:mixed} gives all four bounds below. Unbounded computation gives equality at one throughout.

\begin{problem}[Initial quadrant correlation]
In the first field range, can an efficient rule achieve $A_1\ge(n+s)^{-C}$ for a fixed $C>0$?
\end{problem}

\begin{problem}[Retention by a common efficient rule]
For each $j=2,3,4$, can one construct a rule satisfying the initial bound and each of $A_i\ge A_{i-1}/(n+s)^C$ for $2\le i\le j$? The three successive targets average a second rectangle, a third rectangle and finally the whole slice. At each target the rule must be the same across all averages. In particular, a bound for a new rule at step $i$ alone does not compare the energies of the original rule.
\end{problem}

These are nested construction questions. Retention for an arbitrary given rule is quite different. For instance, an unrestricted rule can add a nontrivial character bit of the second rectangle to the true bit. Then $A_1=1$ and $A_2=0$.

\begin{problem}[One entry and one translation]
In the first range can one obtain inverse-polynomial $A(K E_{11})$? Can one instead find an efficiently specified fixed nonzero $P$ with
\[
        |\E_{X,Y,\omega} f_X(Y)f_X(Y+P)|\ge(n+s)^{-C}?
\]
\end{problem}

For any $U$, expanding the square gives the average of the displayed autocorrelation without absolute values over $P\in U$. Thus the two-point space $\{0,P\}$ has baseline $1/2$ because the zero shift has autocorrelation one. The corresponding baseline for one field entry is $1/q$. This distinction matters when measuring a small signal.

For the remaining questions take the second range and a fixed margin $0<\kappa<1$. We pose them as quantitative targets in their own right. We make no assumption that any one of them follows from successful sampling of high-corank slices.

\begin{problem}[Seven field parameters]
Choose a basis $d_1,\ldots,d_7$ of $\mathbb F_{q^7}$ over $K$. Let $U$ be the matrices supported on the leading seven by seven block with entries $\lambda(d_i d_j)$ there, as $\lambda$ runs over the $K$-linear functionals on the extension. Can one obtain $A(U)\ge q^{-3+\kappa}$? Can one meet the same target for the entire block?
\end{problem}

Each nonzero $\lambda$ gives a nonsingular pairing, since multiplication by any nonzero element is bijective. Thus $U$ has dimension seven and the contribution from the zero shift is only $q^{-7}$. Passing to the entire block can only decrease the energy.

\begin{problem}[A bit of six complementary minors]
Take $P$ diagonal with six initial ones and other entries zero. Can one find an efficient sign $h(X;\omega)$ with
\[
     |\E_{X,\omega} h(X;\omega)(-1)^{\ell(L_X(P))}|
                        \ge q^{-3+\kappa}?
\]
\end{problem}

Expansion in the last slice gives a sum of six square-free coefficients of complementary minors. The product of two proposed signs at $Y$ and $Y+P$ is a possible $h$ after including a fresh $Y$ in the tape, since the two true values sum to $L_X(P)$.

\begin{problem}[A projective cofactor]
Given only $X$, can one output the line spanned by $L_X$ in the dual matrix space with probability at least $q^{-3+\kappa}$? Zero functionals count as failures. No correctness flag is required on a proposal.
\end{problem}

\begin{problem}[Rare zero certificates]
Is there an efficient test on $(X,Y)$ which accepts with probability at least $n^{-C}$ for some constant $C$ and accepts only if $L_X(Y)=0$? The guarantee is with respect to the full distribution.
\end{problem}

\begin{problem}[Separating two multiplicative classes]
Take $q=2^{2\lceil2\log_2 n\rceil}$ and independent uniform completions $Y,Z$ at the same prefix $X$. Condition on $L_X(Y)L_X(Z)\ne0$. Partition the event according as $L_X(Y)/L_X(Z)$ is a cube in $K^\times$ or is not. Is there an efficient Boolean test on $(X,Y,Z)$ whose two conditional acceptance probabilities differ by $\Delta$ with
\[
          \mu>0,\qquad \Delta^2/\mu\ge n^{-12+\varepsilon}
\]
for some $\varepsilon>0$, where $\mu$ is the smaller of its two \emph{unconditional} output probabilities?
\end{problem}

Here $3$ divides $q-1$, so the conditional masses are $1/3$ and $2/3$ by uniformity on $K^\times$ at every nonzero functional. Looking only at prediction success could reward a constant answer. The gap in the problem excludes that possibility.

\subsection{Additional open problems on the information available to a predictor}

We return to arbitrary finite fields and the active chart count $D_b$. For the next problems success on singletons means probability at least $B^{-C}$, conditional on $D_b=1$ on each orbit in a set of uniform cube mass $1-o(1)$. The probability uses a uniform presentation, the independent supplied hash and any internal tape, as in Section~\ref{la:open}. The rule does not receive the singleton event. Let $x$ denote the unique normalized label on this event. Let $K_x$ and $L_x$ be the right and left kernels of its slice. Both have dimension $r$. We distinguish several ways to obtain information before a label can be tested.

\begin{problem}[One kernel direction]
Can an efficient rule return a nonzero vector of $K_x$ with success on singletons? Can it instead return a subspace of dimension at most $C\log_q B$ containing such a vector? One can allow dimension $\max(1,\lfloor C\log_q B\rfloor)$ if the output is a projective list.
\end{problem}

The small-space formulation permits enumeration. A one-dimensional space gives a single projective direction even for a very large field. For a nonzero candidate $p$ a direct test constructs $\{v:M(v)p=0\}$ by linear algebra. If this space is a line and $p\in K_x$, the line is the desired label. A proof of the success rate for this joint event must account for how $p$ was chosen.

\begin{problem}[Two-sided information]
Can one obtain polynomial lists of projective vectors meeting $K_x$ and $L_x$ simultaneously with success on singletons? Is this possible with the additional requirement that some correct pair $(p,\ell)$ have
\[
                \{v:M(v)p=0,\ \ell M(v)=0\}=Fx?
\]
\end{problem}

The added condition gives an immediate recovery procedure by testing all pairs. Another useful type of information is a restriction of the label itself. For a fixed subset of candidate labels, a small intersection count would be useful only if the hidden point is among those retained.

\begin{problem}[Adaptive restrictions of the label]
Can one choose from the given data polynomially many affine subspaces of the normalized label space, of dimension at most $r^2+1$, containing $x$ in their union with success on singletons? Can one in addition find all the surviving chart labels in that union in polynomial bit time, with a polynomial cap on arbitrary inputs?
\end{problem}

For a single uniform translate of a fixed direction of dimension $r^2+1$, the probability of containing a specified point is $q^{1-w}$. Polynomially many such independent translates would still be insufficient. Even containment leaves a separate issue of solving the restricted equations.

\begin{problem}[Using the supplied binary hash algebraically]
Can one replace a positive fraction of the supplied binary conditions on the record by polynomially many polynomial equations over the original field, of polynomial degree and with a bounded number of extra variables, on a cover by polynomially many charts? Require equivalence on each chart for the selected conditions, retention of $x$ with success on singletons, and only polynomially many candidate projective labels after the equations and rank conditions are imposed. Can one obtain this with the retained labels isolated over the algebraic closure?
\end{problem}

Here an algebraic chart may use nonvanishing conditions, represented by inverse variables if desired. The reason to bound the auxiliary dimension is that a simulation by a circuit with a variable for every wire imposes no such dimensional control. The isolated-point requirement excludes a positive-dimensional component passing through a retained label.

\begin{problem}[Paired examples from the given input]
Can one generate, in polynomial time from the supplied presentation and hash, labelled active incidences for nearby presentations or for maps differing in a single row, and an efficient rule using those examples whose correlation with $\phi(a_x)$ conditional on the original singleton is at least $B^{-C}$ on almost every orbit? Can one prove such a bound when the examples and the input share the same random change of bases?
\end{problem}

An exact sampler of independent labelled examples is available in the incidence setting of this paper. The issue in the question is the correlation with the value on the fixed input. It is useful to state a version in which the score itself is specified.

\begin{problem}[A full-input statistic with a signed training score]
Under the singleton law on a fixed orbit let $I$ be the visible input and $V_*=\phi(a_x)$. Can one construct a single efficient statistic $K(I)$ and an efficient way of drawing a labelled pair $(I',V_*')$ with the same conditional law given $K(I)$ on that orbit, independently of $(I,V_*)$ given the statistic, such that
\[
                  \E\big[\E[V_*\mid K(I)]^2\big]\ge B^{-C}
\]
on almost every orbit? Can one at least construct a draw with mean total variation error at most $B^{-C}/4$ and this same lower bound?
\end{problem}

The requested draw must be made from $I$ without the orbit as extra input. For an exact draw, conditional independence gives $\E[V_*V_*']=\E[\E[V_*\mid K(I)]^2]$. The indicated approximation changes this by at most $B^{-C}/2$. A bounded real response can be rounded randomly to a sign with the same mean, up to any specified inverse-polynomial rounding error using polynomially many bits. Thus the challenge is to construct the statistic together with the sampler. Making the statistic injective would already demand essentially the desired label.

One might also ask whether two successes on chart singletons could concern different labels. The following observation resolves the matching issue at the level of inverse-polynomial probability. In particular it is enough to address the original chart prediction problem if one can subsequently turn that prediction into verified recovery at the same polynomial scale.

\begin{proposition}[Matching after chart recovery]\label{prop:chartmatch}
Suppose an efficient rule returns the active label with success on chart singletons in the sense above. On almost every orbit, independent applications to two uniform presentations using a common hash give a corresponding pair with inverse-polynomial probability.
\end{proposition}

\begin{proof}
Fix a typical abstract pencil and for each hash let $d$ count the intrinsic passing marks. Write $p_i$ for the probability of verified output of the $i$-th such mark, transported back after a uniform change of presentation. Set absent probabilities to zero. For fixed hash the probability of equality of the transported outputs is $\sum_{i=1}^d p_i^2$ by independence. The two labels then correspond. Cauchy--Schwarz on hashes and indices gives
\[
       \left(\E_{\mathcal H}\sum_i p_i\right)^2
        \le \E_{\mathcal H} d\ \cdot\
              \E_{\mathcal H}\sum_i p_i^2 .
\]
The expected $d$ is $2^{-b}$ times the number of intrinsic marks, bounded above by an absolute constant on typical orbits by Theorem~\ref{thm:overview} and the choice of hash length in the isolation window. The first moment of verified success is inverse polynomial by the singleton probability in Theorem~\ref{thm:overviewlaw} and the hypothesis. This proves the result, also when the original presentations to be randomized are chosen adversarially.
\end{proof}

\end{document}